\documentclass[11pt,letterpaper]{article}
\usepackage[left=24mm,right=24mm,top=24mm,bottom=24mm,headheight=15pt,headsep=11pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,tikz,fancyhdr,lmodern,xcolor}
\definecolor{teal}{HTML}{006660}
\definecolor{ink}{HTML}{132938}
\definecolor{soft}{HTML}{425A6C}
\definecolor{pale}{HTML}{EDF6F4}
\definecolor{rust}{HTML}{A34320}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdftitle={One extra variance: Sharp setting counts for pure Gaussian tomography},pdfauthor={Manny Villegas}]{hyperref}
\newcommand{\sect}[2]{\clearpage\pdfbookmark[0]{#2}{sec.\thepage}{\sffamily\bfseries\color{rust}\small #1\par}{\sffamily\bfseries\LARGE\color{ink}#2\par}\vspace{3pt}}
\newcommand{\subt}[1]{\par\vspace{3pt}{\sffamily\bfseries\large\color{teal}#1\par}\nopagebreak}
\newcommand{\boxnote}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\par\endgroup}
\newtheoremstyle{ours}{5pt}{4pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{ours}\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert#1\rVert}\newcommand{\F}[1]{\lVert#1\rVert_F}
\newcommand{\op}[1]{\lVert#1\rVert_{\rm op}}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\PP}{\mathcal P_n}\newcommand{\K}{\mathcal K}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\Ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[2]{\hyperref[#1]{#2\hfill\textcolor{soft}{\pageref*{#1}}}}
\begin{document}\raggedbottom\color{ink}
\thispagestyle{empty}\pdfbookmark[0]{One extra variance}{title}
{\sffamily\bfseries\small\color{teal}QUANTUM INFORMATION\quad / \quad RESEARCH ARTICLE\hfill DECEMBER 2026\par}
\vspace{10pt}
{\sffamily\bfseries\fontsize{29}{32}\selectfont One extra variance\par}
{\sffamily\bfseries\fontsize{17}{20}\selectfont Sharp setting counts for pure Gaussian tomography\par}
\vspace{5pt}
{\large Manny Villegas}\hspace{8pt}{\small\color{soft}Independent Researcher}
\vspace{7pt}

\boxnote{\textbf{Abstract.} A centered pure Gaussian state of $n$ modes has $d=n(n+1)$ parameters. Global identification requires exactly $d+1$ scalar quadrature variances even with adaptive choices, or $d$ under a known operator norm bound $M>1$. We construct the probes and a decoder. For a nonresonant two-mode orbit, choosing only the last time adaptively gives the minimum of seven. The worst fixed count is eight with free timing and nine in a short window. We locate both transitions for four frequency ratios. In a fixed short window just above the transition to $k=7$ or $8$ times, optimal inverse amplification grows as $\Delta^{-k/2}$ in the excess squared amplitude ratio $\Delta$. At equality it has order $M^k$ on the capped class. For $n\ge2$ with positive frequencies, distinct pairwise sums including doubles and nonzero amplitudes, almost every $d$-tuple of times leaves an odd number of entangled alternatives to vacuum. For $n\ge2$ the high-precision minimax root Frobenius error with $N$ scalar homodyne outcomes scales as $n^2M/\sqrt N$ for free directions and $n^3 M^3/\sqrt N$ on our $d+1$ list.}

\subt{1\quad What can one detector learn?}
Can one oscillator's momentum reveal the joint state of two coupled oscillators? For the pair in Section 9, seven times suffice. No strategy using six works for all centered pure Gaussian inputs, even with exact variances and perfect timing.

In Section 9.1 exactly two centered pure Gaussian states give the first six vacuum distributions. The vacuum gives variance one at the seventh time. Its entangled alternative gives about $1.583$.

The obstruction is already visible for one mode. In vacuum units the matrices
\[
 \begin{pmatrix}2&\sqrt3\\ \sqrt3&2\end{pmatrix}
 \qquad\text{and}\qquad
 \begin{pmatrix}2&-\sqrt3\\ -\sqrt3&2\end{pmatrix}
\]
are pure. Each has position and momentum variance two. A third direction reveals the sign. In more modes this ambiguity persists for \emph{every} strategy at the parameter count. With freely chosen directions one additional scalar suffices.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Number of modes $n$&1&2&3&4&8\\\midrule
Unrestricted covariance entries&3&10&21&36&136\\
Pure covariance parameters $d$&2&6&12&20&72\\
\textbf{Minimum fixed variances for all pure inputs}&\textbf{3}&\textbf{7}&\textbf{13}&\textbf{21}&\textbf{73}\\\bottomrule
\end{tabular}
\end{center}
\vspace{4pt}
Each scalar setting gives one population variance. Estimating it generally takes many fresh preparations. Section 12 treats that sampling cost separately.

\sect{02\quad MODEL AND CONTEXT}{The distinction between parameters and data}
Let $R=(q_1,\ldots,q_n,p_1,\ldots,p_n)\T$, $[R_i,R_j]=2\mathrm iJ_{ij}$ and
\[
 J=\begin{pmatrix}0&I\\-I&0\end{pmatrix},\qquad
 \PP=\{P\in\Sym_{2n}(\R):P\succ0,\ PJP=J\}.
\]
The covariance is the expectation of the symmetrized product of centered quadratures. Vacuum has covariance $I$. The set $\PP$ describes the centered pure Gaussian states \cite{weed}. In units with vacuum $I/2$ simply use $P=2V$. A setting $v$ gives $\ell_v(P)=v\T Pv$. We specify directions using unnormalized vectors and divide by their squared lengths for unit-probe data. Every real unit vector can be completed to a passive mode basis by identifying $\R^{2n}$ with $\C^n$ and completing a unit vector to a unitary matrix.

\subt{A global chart}
For symmetric $n\times n$ matrices $A\succ0$ and $B$ put
\begin{equation}\label{chart}
 P(A,B)=\begin{pmatrix}A&AB\\BA&A^{-1}+BAB\end{pmatrix}.
\end{equation}
This is a positive symplectic matrix by triangular factorization. Conversely, if the upper right block is $C$, the symplectic equation gives $AC\T=CA$ and thus $B=A^{-1}C$ is symmetric. The same equation gives the lower right block in \eqref{chart}. This analytic chart has dimension $d=n(n+1)$. We use Lebesgue null sets in this chart, equivalently null sets for any smooth positive volume density.

\subt{Previous results and the quantifiers}
Algebraic compressed sensing distinguishes the identification of a typical point from identification of every point \cite{breiding}. Gesmundo, Grosdos and Uschmajew \cite[Theorem 1.1]{ggu} imply that \emph{for each fixed input}, $d+1$ generic rank-one settings identify it. Indeed the complex closure of \eqref{chart} has dimension $d$ and the cone $vv\T$ is irreducible and spans the symmetric matrices. Real vectors are Zariski dense. Here a single explicit design works simultaneously for \emph{all} inputs.

Rall \cite[Theorem 4, v1]{rall} claims that $d$ consecutive settings under generic Gaussian dynamics identify every pure covariance. Our lower bound contradicts this statement. After known channel noise is subtracted, each reading is a rank-one form on the initial covariance. The passage from (30) to (32) there retains selected coordinates of an expansion. Functional dependence does not remove the contributions of the omitted terms to the measured sum. Separately, $AB$ in \eqref{chart} need not be symmetric. Take $A=\diag(1,2)$ and let $B$ swap the coordinates. This symmetry error alone is not decisive. Given $A$, the upper triangle of $AB$ still determines $B$ by solving columns in reverse order using the positive leading principal blocks of $A$. The truncation of the observed sum is the substantive issue. Sections 8 and 11 give replacement guarantees.

\subt{A direct check for arbitrary one-mode probes}
If two probe rows form an invertible matrix $W$, choose $a,b>0$ with $ab>(\det W)^2$. In measurement coordinates, take the two matrices with diagonal $(a,b)$ and off-diagonal entries $\pm\sqrt{ab-(\det W)^2}$. Congruence by $W^{-1}$ gives positive matrices of determinant one, hence pure one-mode covariances. Both give the same two readings. Dependent probes already miss a direction.

\sect{02.1\quad WHAT COUNTS AS A SETTING?}{Simultaneous quadratures change the answer}
The sign ambiguity in Section 1 is a Gaussian Pauli-partner example \cite{silva}. A further oblique quadrature recovers the missing cross covariance \cite[Eq.~(22)]{radon}. In any dimension $P(A,B)$ and $P(A,-B)$ in \eqref{chart} have the same two canonical joint marginals. They differ whenever $B\ne0$. The position and momentum planes form a transverse Lagrangian pair, so the uniqueness assertion of \cite[Theorem 12, v2]{polar} fails as stated. Section 3.1 of that work already exhibits the sign ambiguity.

D'Auria et al.\ \cite{dauria} proposed a single-detector scheme for two modes. For general covariances Roh et al.\ \cite[Section II.B, Eqs.~(6)--(9)]{roh} use $n(2n+1)$ scalar directions in their fixed-phase scheme and $\lfloor\log_2 n\rfloor+3$ configurations in their joint scheme. In a joint setting one measures $n$ commuting quadratures simultaneously, obtaining an $n$-component vector whose covariance includes all cross correlations. Here are exact minima when settings are freely designed.

\begin{center}\small
\begin{tabular}{@{}lcc@{}}\toprule
Promise, $n\ge2$ & Scalar settings & Joint settings\\\midrule
Arbitrary Gaussian covariance & $n(2n+1)$ & 4\\
Pure & $n(n+1)+1$ & 3\\
Pure, known $\op P\le M$, $M>1$ & $n(n+1)$ & 2\\\bottomrule
\end{tabular}
\end{center}

\subt{Lower bounds including adaptive choices}
Each joint covariance can be simulated by $d/2$ scalar variances using its coordinate directions and their pair sums. The pure lower bounds in Sections 3 and 5 therefore imply the joint lower bounds. A general Gaussian covariance ranges over a set with interior in the symmetric matrices, for example near $2I$. Freezing the measurements along an interior input leaves a linear kernel whenever the total number of entries is below $n(2n+1)$. In particular $3d/2<n(2n+1)$ for $n\ge2$.

\subt{Constructions}
For general covariances polarization suffices with scalar settings. For joint data use $q,p,q+p,q+D p$ with $D$ diagonal with distinct entries, normalizing each row and restoring its scale. For cross block $C$ the last two determine $C+C\T$ and $CD+DC\T$. These determine every entry by two-by-two linear systems. For pure inputs omit the last setting. With $C=AB$ the equation for $AB+BA$ determines $B$ since the eigenvalues of $A$ are positive.

Under the cap take $q$ and $p+kq$ with $k>M$. Since $BAB\preceq MI$ and $A\succeq I/M$, $\op B\le M$. The second covariance minus $A^{-1}$ gives $(B+kI)A(B+kI)$. Congruence by $A^{1/2}$ and the positive square root recover $A^{1/2}(B+kI)A^{1/2}$, hence $B$. For one mode scalar and joint settings coincide. The general and pure counts are both three, dropping to two for capped pure inputs.

\subt{Guide to the proofs}
\begingroup\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{}p{.465\linewidth}@{\extracolsep{\fill}}p{.465\linewidth}@{}}
\topic{lower}{Adaptive lower bound} & \topic{gap}{Seven versus eight fixed times}\\
\topic{upper}{Explicit scalar probes} & \topic{windows}{When nine times are necessary}\\
\topic{decode}{Covariance reconstruction} & \topic{concentration}{Sensitivity near a transition}\\
\topic{last}{One adaptive time} & \topic{capgain}{Bounded states and short windows}\\
\topic{vac}{Entangled alternatives to vacuum} & \topic{rates}{Finite-sample accuracy}\\
\topic{two}{Two states with six identical laws} & \topic{modulus}{Noise at the $1:3$ resonance}
\end{tabular*}
\endgroup

\sect{03\quad LOWER BOUND}{Why adaptation cannot save the last setting}
Permit a query $\tr(DP)$ for any $D\succeq0$ selected using earlier answers. Known affine offsets may be removed recursively. A transcript fiber consists of all states producing the same ordered answers. Along that fiber all the matrices $D_i$ are fixed. Conversely, any state solving the corresponding frozen equations produces the transcript, by induction.

\begin{theorem}[Adaptive parity]\label{lower}
For any deterministic policy using at most $d$ queries, the transcript map is noninjective on every full-measure subset of $\PP$. For a Borel policy, almost every input has either a positive even number of compatible states or infinitely many.
\end{theorem}
\begin{proof}
Pad short transcripts with zero queries. First freeze $D_1,\ldots,D_d$ and let $F:\PP\to\R^d$ be their joint map. If $\sum D_i\succeq cI$ with $c>0$, bounded data bound $\tr P$. Since $P^{-1}=JPJ\T$, this also bounds the inverse. Thus $F$ is proper. Its image misses a half-space, so its degree is zero. Here we orient the domain by the chart. A nonempty regular fiber is finite and has equally many positive and negative Jacobian signs \cite[Theorems 3.6.3, 3.6.4 and 3.6.6]{degree}. Related parity arguments in finite-dimensional tomography appear in \cite{fsc}.

If the sum is singular, take $0\ne u$ in its kernel. Every $D_i u=0$. The symplectic shear $S_t=I+tuu\T J$ satisfies $S_t\T D_i S_t=D_i$. The curve $S_t P S_t\T$ is unbounded and gives constant answers. In particular a nonempty regular fiber of the frozen map of equal dimensions must be in the first case.

Start on $\PP$ with a conull Borel subset of the given full-measure set. Each fixed prefix gives an analytic next query. If it is constant on any connected component, keep that component. Otherwise choose a nonempty regular level on which the set stays conull in induced volume. Indeed the critical locus is null on each nonconstant component by analyticity \cite{null}. Sard's theorem excludes a null set of critical values. Fubini in countably many submersion charts gives conull sections for almost every value in any interval of attained regular-patch values. The analytic implicit function theorem allows iteration.

Any constant step leaves positive final dimension. If all steps are regular we retain \emph{all} components at every step, so the result is the whole frozen fiber. Its successive differentials are independent, hence it has even cardinality. A conull subset in dimension zero contains every point.

For the parity assertion, suppose the finite-odd inputs have positive measure. Repeat the argument retaining positive induced measure at each step. Use a constant component only when it carries positive measure of these inputs. Otherwise choose a level regular on the whole current manifold, avoiding the at most countably many constant-component values. Either outcome contradicts finite odd cardinality. Measurability follows since existence of at least $k$ frozen solutions is Borel. Take the union over integers $m$ of existence in $\op P\le m$ with pairwise distances at least $1/m$. Projection onto the frozen matrices and answer vector is closed by compactness. Compose with the Borel transcript.
\end{proof}

\subt{Randomization and exceptional states}
Almost-sure success at every input by a randomized Borel procedure of length $d$ would, by Fubini with a positive smooth probability density, give a seed correct on a conull set. Individual exceptions exist. Both canonical variances equal to one identify the one-mode vacuum.

\sect{04\quad THE OPTIMAL FIXED DESIGN}{A family of quadratures for every mode count}
Write $e_i,f_i$ for position and momentum coordinate vectors. For each $j$ let $\sigma_i(r)=-1$ for $i\le r$ and $+1$ otherwise. Use the following list, normalizing each row to unit length.
\begin{equation}\label{design}
 v_0=\sum_{i=1}^n e_i,\qquad
 v_{jrs}=\sqrt2\sum_{i<j}\sigma_i(r)e_i+e_j+s f_j,
 \quad
 \begin{matrix}1\le j\le n,\\0\le r<j,\quad s=\pm1.\end{matrix}
\end{equation}
For example, the seven directions for two modes are $e_1+e_2$, $e_1\pm f_1$ and $\pm\sqrt2 e_1+e_2\pm f_2$, with independent signs. Let $L$ be the linear map on symmetric matrices giving all the unit-probe readings in \eqref{design}.

\begin{theorem}[Sharp fixed count]\label{upper}
The map $L$ is injective on $\PP$. Thus $1+\sum_{j=1}^n 2j=d+1$ is the minimum for global identification, even compared with adaptive positive semidefinite queries.
\end{theorem}
\begin{proof}
Define the orthogonal self-adjoint involution $\Theta H=JHJ\T$ and the form
\begin{equation}\label{quad}
 Q(H)=\ip H{\Theta H}_F=2\tr(AC-B^2),
 \qquad H=\begin{pmatrix}A&B\\ B\T&C\end{pmatrix}.
\end{equation}
For $P,P'\in\PP$, set $H=P-P'$. Purity implies $\Theta P=P^{-1}$, whence
\begin{equation}\label{sec}
 Q(H)=\tr[H(P^{-1}-P'^{-1})]=-\F{P^{-1/2}H P'^{-1/2}}^2.
\end{equation}
In particular every nonzero difference of pure covariances has strictly negative $Q$.

Now take $H\in\ker L$. We show that $A$ is diagonal and $B$ strictly lower triangular. Proceed by increasing $j$. The earlier position block is diagonal by induction. Subtracting unnormalized readings with prefixes $i-1$ and $i$, $i<j$, therefore gives
\[
 0=4\sqrt2(A_{ij}+sB_{ij}).
\]
Both signs are available, so $A_{ij}=B_{ij}=0$. The sign difference at fixed prefix then gives $B_{jj}=0$. This includes $j=1$. Writing $a_j=A_{jj}$, the base and remaining equations become
\[
 \sum_j a_j=0,\qquad C_{jj}=-a_j-2\sum_{i<j}a_i .
\]
Consequently $\tr B^2=0$ and $\tr AC=-(\sum_j a_j)^2=0$. Thus $Q$ vanishes on the entire kernel. Equation \eqref{sec} proves injectivity. Apply Theorem \ref{lower} for optimality.
\end{proof}
\boxnote{\textbf{Geometric content.} The $n^2-1$ invisible directions form a totally isotropic subspace for $Q$. No line joining two different pure covariances has such a direction. The argument uses the full positivity and purity assumptions.}

\sect{05\quad A PRIOR BOUND AND STABILITY}{When one fewer variance suffices}
Write $\mathcal P_n(M)=\{P\in\PP:\op P\le M\}$. A known total energy bound in standard oscillator units gives a norm bound through $\op P\le\tr P$. For $P,P'\in\mathcal P_n(M)$, \eqref{sec} implies
\begin{equation}\label{energy}
 Q(P-P')\le -M^{-2}\F{P-P'}^2.
\end{equation}

\begin{theorem}[Known bound]\label{bounded}
For each fixed $M>1$ the minimum on $\mathcal P_n(M)$ is $d$. Omit the base row of \eqref{design} and multiply every position coefficient by $\lambda>\sqrt{2n}\,M$ before normalizing.
\end{theorem}
\begin{proof}
The same sign contrasts give $A$ diagonal, $B$ strictly lower triangular and
\[
 C_{jj}=-\lambda^2\bigg(a_j+2\sum_{i<j}a_i\bigg),\qquad
 \sum_j(-1)^{n-j} C_{jj}=-\lambda^2\sum_j a_j.
\]
Thus on this kernel $Q(H)=-2\lambda^2(\sum a_j)^2\ge-2n\F H^2/\lambda^2$, excluding a nonzero difference in \eqref{energy}. For the lower bound, start in the open norm ball around the vacuum in the chart. With fewer than $d$ adaptive readings, at each step keep a connected patch where the frozen function is constant, or a smooth patch of a regular level where it is nonconstant. Each step loses at most one dimension. A positive-dimensional patch remains.
\end{proof}
When $M=1$ the class consists of the vacuum alone. For $M>1$ the design depends on the bound. No fixed $d$-query policy can cover the union over all finite bounds.

\subt{Sensitivity of the universal design}
Use Frobenius norm in the domain and Euclidean norm on data. Write $\sigma$ for the least positive singular value of $L$. For $H=P-P'$ split $H=K+E$ orthogonally with $K\in\ker L$. Since $Q(K)=0$,
\[
 M^{-2}\F H^2\le |Q(H)-Q(K)|=|\ip E{\Theta(H+K)}_F|
 \le 2\F E\F H .
\]
Section 7 proves $\sigma\ge1/(6n)$. Hence on $\mathcal P_n(M)$
\begin{equation}\label{inverse}
 \F{P-P'}\le 2M^2\sigma^{-1}\norm{L(P)-L(P')}_2
 \le 12nM^2\norm{L(P)-L(P')}_2.
\end{equation}
For $n\ge2$, Section 10 shows that this order in $n$ and $M$ is sharp for this list of unit directions. For $n=1$ the linear map is invertible on all symmetric matrices.

\subt{The cost of tailoring the probes}
For the shortened list let $L_\lambda$ denote its unit-row map and $\epsilon=2n/\lambda^2$. Repeat the orthogonal splitting with $\ker L_\lambda$. Now $Q(K)\ge-\epsilon\F K^2$, so
\[
 (M^{-2}-\epsilon)\F H^2\le 2\F E\F H.
\]
For the full design, Theorem \ref{decode} below improves the coefficient $2M^2/\sigma$ in \eqref{inverse} to $\sqrt{M^4+1}/\sigma$ by treating the difference of two exact data vectors as noise. For the shorter design, the margin is positive, but large $\lambda$ suppresses the momentum component of each normalized direction. The smaller count alone does not guarantee better accuracy.

\sect{06\quad RECONSTRUCTION}{A convergent inverse from scalar data}
Split symmetric matrices into the $-1$ and $+1$ eigenspaces of $\Theta$, denoting components by $X$ and $Y$. A positive matrix $P$ is pure precisely when
\begin{equation}\label{graph}
 P=X+f(X),\qquad f(X)=(I+X^2)^{1/2},\qquad \Theta X=-X.
\end{equation}
Indeed $Y\pm X=P,P^{-1}$ commute and multiply to $I$. Conversely $f(X)$ is fixed by $\Theta$ and $f(X)\pm X$ are positive inverses.

This is the real-coordinate form of the pure bosonic pairing relation \cite[Proposition 5.3]{bach}. Pan et al. \cite[Algorithm 4]{pan} use the same odd projection for heterodyne data. Here the odd component itself must be inferred from scalar readings.

\subt{From a linear kernel to an iteration}
The following decoder works whenever $Q\ge0$ on $\K=\ker L$. Then $\F{X_K}\le\F{Y_K}$ for every $K\in\K$. The rule $T(Y_K)=X_K$ is well defined, linear and nonexpansive. Extend it by zero on the orthogonal complement of the $Y_K$ space. For measured data $z$ compute the least-norm least-squares lift $H_0=L^\dagger z=X_0+Y_0$. Use the following iteration with $X^{(0)}=0$.
\begin{equation}\label{iterate}
 X^{(k+1)}=\Pi_R\!\left(X_0+T\big(f(X^{(k)})-Y_0\big)\right),
 \qquad \widehat P^{(k)}=X^{(k)}+f(X^{(k)}).
\end{equation}
Here $\Pi_R$ clips eigenvalues to $[-R,R]$, the Frobenius projection onto the operator-norm ball. The odd clipping function preserves the minus space. For exact unbounded recovery omit clipping.

\begin{theorem}[Decoder]\label{decode}
For exact data \eqref{iterate} converges to the true covariance without a norm bound. For $P\in\mathcal P_n(M)$ and $z=L(P)+\eta$, use $R=(M-M^{-1})/2$. The iteration converges to a pure estimate satisfying
\[
 \F{\widehat P-P}\le \sqrt{M^4+1}\,\norm{\eta}_2/\sigma .
\]
\end{theorem}
\begin{proof}
On the clipping ball $f$ is Frobenius Lipschitz with constant $\rho=R/\sqrt{1+R^2}=(M^2-1)/(M^2+1)$. In eigenbases $u_i,v_j$ of two inputs the squared distance between outputs is $\sum_{ij}|u_i\T v_j|^2|f(\lambda_i)-f(\mu_j)|^2$. Apply the scalar derivative bound. The iteration is a contraction. For exact data $P-H_0\in\K$, so its minus component $X_P$ is a fixed point, with $\op{X_P}\le R$. Without clipping, distances to $X_P$ never increase. All iterates thus lie in a finite ball where the contraction factor is strictly below one.

Noise perturbs the map by at most $\sqrt2\norm\eta_2/\sigma$ by orthogonality of the two components of $L^\dagger\eta$. Fixed-point error is at most this divided by $1-\rho$. Passing back to \eqref{graph} costs at most $\sqrt{1+\rho^2}$, giving the bound.
\end{proof}

\subt{Two useful variants}
For Section 5's shortened list the same construction yields $\op T\le\sqrt{(1+\epsilon)/(1-\epsilon)}$ in Frobenius geometry. This follows from $\F{Y_K}^2-\F{X_K}^2\ge-\epsilon\F K^2$. Since $\epsilon<M^{-2}$, we have $\rho\op T<1$, so the clipped iteration again gives exact recovery on the promised class.

For exact data from \eqref{design} there is also a convex inverse. Minimize
$\ip{\Theta H_0}G_F-\log\det G$ over $G\succ0$ with $L(G)=z$. At the true solution $P$ the gradient is $\Theta(H_0-P)$. This is orthogonal to the kernel by polarization of $Q|_{\K}=0$. Strict convexity makes $P$ the unique minimizer.

\sect{07\quad CONDITIONING}{Why the prefix order matters}
\begin{prop}\label{conditioning}
The unit-row map $L$ in \eqref{design} is onto and $1/(6n)\le\sigma\le2/n$.
\end{prop}
\begin{proof}
We explicitly lift arbitrary \emph{unnormalized} data $b$ and $e_{jr}+s o_{jr}$ to a symmetric matrix $H$ as in \eqref{quad}. Put $E=\norm e_2$, $O=\norm o_2$, and use $\Delta_i e_j=e_{j,i-1}-e_{j,i}$ for $i<j$. The odd part of the measurement is $2B_{jj}+2\sqrt2\sum_{i<j}\sigma_i(r)B_{ij}$, so choose
\[
 B_{ij}=\frac{\Delta_i o_j}{4\sqrt2}\ (i<j),\qquad
 B_{jj}=\frac{o_{j0}+o_{j,j-1}}4,\qquad B_{ji}=0\ (i<j).
\]
Define the strict upper entries of $A$ in increasing column order, symmetrically completing each column. Write
\[
 T_i=\sum_{\ell<i}A_{\ell i},\quad
 d_{ij}=\frac{\Delta_i e_j}{4\sqrt2},\quad
 r_{ij}=T_i-\sum_{i<k<j}A_{ik},\quad
 A_{ij}=d_{ij}+\sqrt2\,r_{ij}\quad(i<j).
\]
Indeed the even difference is $4\sqrt2 A_{ij}-8r_{ij}$, since the first $i-1$ signs are negative as sign $i$ changes. For each $j$, $\sum_{i<j}r_{ij}=0$ by counting each earlier pair twice with opposite signs. Consequently
\[
 T_j=(e_{j0}-e_{j,j-1})/(4\sqrt2),\quad
 A_{jj}=-2T_j+b\,\mathbf1_{\{j=n\}},\quad
 C_{jj}=(e_{j0}+e_{j,j-1})/2-A_{jj},
\]
where the last two expressions prescribe diagonals. Set other entries of $C$ to zero. The base equation holds. The two endpoint even readings average to $A_{jj}+C_{jj}$ since $2\sum_{i<j}A_{ii}+4\sum_{i<j}T_i=0$. This verifies the lift.

We have $\norm T_2\le E/4$, $\norm d_2\le E/(2\sqrt2)$ and $\F B\le O$. The recursion $r_{i,j+1}=(1-\sqrt2)r_{ij}-d_{ij}$ starts at $r_{i,i+1}=T_i$. Stacking all rows and bounding the row shift by one yields
\[
 \norm r_2\le\frac{\norm T_2+\norm d_2}{2-\sqrt2},
 \qquad \norm{(A_{ij})_{i<j}}_2\le\norm d_2+\sqrt2\norm r_2<2E
\]
for $E>0$, with zero entries if $E=0$. The diagonal norms are at most $E/2+|b|$ and $3E/2+|b|$. Thus $\F H^2\le13E^2+4b^2+2O^2\le9(b^2+2E^2+2O^2)$. Undoing normalization costs at most $2n$.

For $n\ge2$, take half the difference of sign differences at prefixes $0,1$ of group $n$. This unit contrast on normalized data equals $(2\sqrt2/n)B_{1n}$, whose dual Frobenius norm is $2/n$. For $n=1$ any one unit row suffices for the upper bound.
\end{proof}

\subt{A small example of the ordering}
For $j=4$ the earlier position signs run through $(+++),(-++),(--+),(---)$ for each choice of momentum sign. Consecutive differences isolate one column entry together with its known earlier interactions. The alternating coefficient $1-\sqrt2$ has magnitude below one. This prevents the correction from growing geometrically along a row.

\sect{08\quad ONE DETECTOR}{Only the final time need depend on the data}
Consider a known passive evolution in normal coordinates. Write each mode together as a pair for this section. A single detector follows
\begin{equation}\label{orbit}
 v(t)=\bigoplus_{i=1}^n a_i(\cos\omega_i t,\sin\omega_i t)\T,\quad a_i\ne0,\quad \omega_i>0 .
\end{equation}
A fixed phase in each mode is absorbed into the basis. Assume the $n^2$ frequencies $2\omega_i$, $\omega_i+\omega_j$ and $|\omega_i-\omega_j|$ for $i<j$ are positive and pairwise distinct, counting each double once.

\begin{theorem}[One final choice]\label{last}
Almost every increasing $d$-tuple of times in a prescribed open interval gives finite fibers on $\PP$ for \eqref{orbit}. One more time in any later open interval, chosen after seeing those $d$ answers, identifies every input. Almost every fixed $(d+1)$-tuple identifies almost every input.
\end{theorem}
\begin{proof}
For real or complex symmetric $H$, the function $v(t)\T H v(t)$ is a trigonometric sum. Each double frequency reads the traceless part of a diagonal block. Each pair of sum and difference frequencies reads four independent entries of a cross block, by the product-to-sum identities. Thus its identically zero solutions are precisely
\[
 H=\bigoplus_i h_i I_2,\qquad \sum_i a_i^2 h_i=0 .
\]
For real $H$ this gives $Q(H)\ge0$, so the full trace separates pure states. Over $\C$, $HJH=0$ on this kernel implies $h_i^2=0$ for every $i$.

In projective coordinates $[H:z]$ take the complex closure $\mathcal X$ of \eqref{chart} with invertible symmetric $A$ and symmetric $B$ over $\C$. It is irreducible of dimension $d$ by the rational inverse. It satisfies $HJH=z^2J$, so its part at infinity has dimension at most $d-1$ and no point there annihilates all the probe forms.

Intersect the part at infinity successively with $v(t)\T H v(t)=0$. Choose one point of each remaining irreducible component. Avoiding the discrete zero sets of these finitely many nonzero analytic functions cuts every component properly. After $d$ choices nothing remains. Bad tuples of linear forms constitute a closed algebraic set by projective incidence projection \cite[Theorem 1.5.7]{sottile}. A defining polynomial nonzero at the constructed tuple pulls back to a nonzero analytic function of times, so the exceptional tuples are null. Projection by $[z:\ell_1(H):\cdots:\ell_d(H)]$ has disjoint center and hence is finite \cite[Theorem 1.5.10]{sottile}.

For any given answers the real candidates are now finite. Exclude the discrete sets of ties for each distinct pair. A later time remains. The first working rational in an enumeration gives a Borel choice by compact pair exhaustion as in Section 3. For each input almost every later time works. The collision event is Borel by the same compact exhaustion. Fubini gives the fixed-tuple statement, using a countable cover by ordered time windows.
\end{proof}

Sontag \cite[Theorem 2]{sontag} gives $2d+1$ generic fixed experiments separating all distinguishable pairs in analytic models. Here $2n^2+1$ generic times already interpolate all Fourier coefficients by the rank argument of Section 8.1.

For the adaptive construction solve $PJP=J$, $\ell_i(P)=z_i$ for positive symmetric candidates and test times until their readings differ pairwise. Solver cost and robustness of this choice remain open.

\sect{08.1\quad ENTANGLEMENT}{How many states reproduce the vacuum?}
Fix a decomposition into $n\ge2$ modes. It can be the normal-mode basis or any fixed passive mixing, including the detector port and its orthogonal complements. A pure state is genuinely multipartite entangled if it factors across no nontrivial bipartition of these modes.

\begin{theorem}[Vacuum ambiguity]\label{vac}
For \eqref{orbit} assume only that the sums $\omega_i+\omega_j$, $i\le j$, are distinct, with positive frequencies and nonzero amplitudes. On the full class $\PP$ the following hold for almost every schedule of $m$ times.
\begin{itemize}\setlength{\itemsep}{2pt}
\item If $m<d$, genuinely multipartite entangled states arbitrarily close to vacuum reproduce its scalar distributions at those $m$ times.
\item If $m=d$, the vacuum is isolated. There are finitely many other solutions, their number is odd, and all are genuinely multipartite entangled.
\item If $m>d$, the vacuum is the sole solution.
\end{itemize}
\end{theorem}
The competitors and exceptional schedules may depend on the chosen mode decomposition. Centered Gaussian laws are determined by their variances. Even infinitely many fresh copies at the selected times cannot resolve exact ties.

\subt{Tangent rank and full-trace separation}
At $I$ the tangent space consists of symmetric $H$ with $HJ+JH=0$ by \eqref{graph}. Its mode blocks are exactly the traceless symmetric blocks $X_{ij}$ of Section 9. Their $d$ coefficients multiply sines and cosines at the $d/2$ distinct sums with nonzero factors. These functions are independent on every interval. Thus evaluation rows span $\R^d$. Some maximal minor is analytic and nonzero somewhere, giving rank $\min(m,d)$ almost everywhere.

The full trace separates the vacuum even if differences coincide with sums. Indeed, the frequencies are distinct and positive. In mode-pair order the time average of $g(P,t)=v(t)\T(P-I)v(t)$ is
\[
 \tfrac14\sum_i a_i^2\tr[(P+P^{-1}-2I)_{ii}].
\]
Here $P^{-1}=JPJ\T$ preserves the traces of the diagonal blocks. Since $P+P^{-1}-2I\succeq0$, the average vanishes only at $I$.

\subt{Lower-dimensional alternatives}
The exclusion argument is an instance of the finite witness principle \cite[Theorem A.2]{amir}. Consider a smooth $k$-dimensional family of competitors excluding the target. At coincidences $g(P,t_i)=0$, group the solutions by the positive finite multiplicities $s_i$ of the zeros. For each group the equations
\[
 \partial_t^{s_i-1}g(P,t_i)=0,\qquad 1\le i\le m,
\]
have invertible diagonal time Jacobian. Locally the group lies in a smooth graph of times over the $k$ parameters. Countably many such neighborhoods suffice. If $k<m$ their projections to time space are null.

\sect{08.2\quad REGULAR FIBERS}{Why the number of alternatives is odd}
For a split of $j$ modes against $n-j$ modes the pure product family has dimension $d-2j(n-j)\le d-2$ by \eqref{chart}. Remove the target and apply Section 8.1 to the finitely many splits. For $m\ge d-1$ almost every schedule excludes every product competitor. For $m>d$ the argument excludes all competitors by taking the entire $d$-dimensional family without the target.

At $m=d-1$ the implicit function theorem gives a smooth local curve of solutions through the vacuum by tangent rank. Every nearby point on this curve except the vacuum is genuinely multipartite entangled for almost every schedule. The same existence conclusion for $m<d-1$ follows by appending times and applying Fubini. These nearby alternatives persist under every norm promise $M>1$.

\subt{The borderline case}
Let $m=d$. Tangent rank isolates the vacuum locally. We show that almost surely every other solution at this same output is regular as well. Use the countable graphs of Section 8.1 for all nonvacuum competitors. If some multiplicity $s_i$ exceeds one, the graph must also satisfy
\[
 g(P,t_i(P))=0.
\]
At such a point its differential is $\partial_P g$, because $\partial_t g=0$. This covector is nonzero. A symplectic squeeze scaling the nonzero probe and reciprocally scaling its conjugate changes its positive variance to first order. To construct it, complete the normalized probe to a passive basis and use a one-mode diagonal squeeze in that basis. The additional equation therefore places the group locally in a hypersurface. Its image in $\R^d$ is null.

For simple roots, differentiating the graph equations gives
\[
 D_P(t_1,\ldots,t_d)=-\diag(\partial_t g(P,t_i))^{-1}
                 D_P(g(P,t_i))_{i=1}^d ,
\]
where the rightmost derivative holds the times fixed. A singular reading Jacobian thus gives a critical value of the map from candidates to times. Sard's theorem excludes all such schedules up to a null set. The entire fiber is now regular. By the frozen-map argument in Theorem \ref{lower} it is finite and even. Removing the vacuum leaves an odd number of alternatives. \hfill$\square$

\subt{Any prescribed target}
Under the stronger nonresonance hypothesis of Section 8 the same conclusions hold with any given $P_0\in\PP$ as the target, excluding $P_0$ from the competitor families. The full trace separates it. A nonzero tangent $H$ there satisfies $\Theta H=-P_0^{-1}HP_0^{-1}$ by differentiation, so $Q(H)<0$. The full trace thus separates tangent directions as well, giving the required rank. The exceptional schedules may depend on $P_0$. For $m<d$ the nearby alternatives remain in a capped class whenever $M>\op{P_0}$.

\subt{Certifying one known target}
When the directions can be tailored to $P_0$, exactly $2n$ rank-one settings suffice to test equality on $\PP$. Probe $P_0^{-1/2}e_i$ for each of the $2n$ coordinate vectors, restoring row lengths after normalization. Agreement forces $P_0^{-1/2}PP_0^{-1/2}$ to have trace $2n$ and determinant one. Equality in the arithmetic--geometric mean inequality gives $P=P_0$. Fewer probes leave a common blind direction on the target branch, so the shear of Section 3 gives alternatives even under adaptation. For a related finite-data fidelity test see Aolita et al.\ \cite[Theorem 2 and Eq.~(S6)]{aolita}.

\sect{09\quad EXPLICIT TIME GRIDS}{Seven times for a pair, thirteen for a triple}
Here sum and difference frequencies deliberately coincide. The following examples have fixed times for every input and use a separate argument from Section 8. To check the kernel, write $H=X+Y$ in minus and plus blocks as in Section 6. In mode-pair order,
\[
 X_{ij}=\begin{pmatrix}r&s\\s&-r\end{pmatrix},\qquad
 Y_{ij}=\begin{pmatrix}k&l\\-l&k\end{pmatrix},\qquad
 x_{ij}=(r,s),\quad y_{ij}=(k,l).
\]
The diagonal $Y$ blocks have $l=0$. Here $Q(H)=\F Y^2-\F X^2$. The $X$ terms contribute cosine and sine coefficients $a_i^2 x_{ii}$ at double frequencies and $2a_i a_j x_{ij}$ at sums. The $Y$ terms give a constant and $2a_i a_j y_{ij}$ at differences $\omega_j-\omega_i$, $i<j$.

\begin{prop}[Fixed schedules]\label{fixed}
For the following rows of \eqref{orbit}, take the indicated times $t_j=jh$. Each schedule is globally injective on $\PP$ and has the minimum number of times.
\end{prop}
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Frequencies&Weights up to scale&Spacing $h$&Indices\\\midrule
$(1,3)$&$(2,1)$&$\pi/7$&$0,\ldots,6$\\
$(1,3,7)$&$(8,4,1)$&$\pi/13$&$0,\ldots,12$\\\bottomrule
\end{tabular}
\end{center}
\begin{proof}
The first row uses frequency indices $1,2,3$ after division by two. The second uses $1,2,3,4,5,7$, distinct up to sign modulo 13. Fourier inversion separates these coefficient pairs and the constant. In the second row the differences of pairs $12,13,23$ coincide with the sums $11,22,12$ respectively. For zero data, the only possibly nonzero $X$ blocks satisfy
\[
 x_{11}=-2(a_2/a_1)y_{12},\quad
 x_{22}=-2(a_1a_3/a_2^2)y_{13},\quad
 x_{12}=-(a_3/a_1)y_{23}.
\]
In the first row only the first relation remains. Diagonal blocks contribute twice the squared coefficient norm to the Frobenius norm squared, off-diagonal pairs four times. The resulting norm factors are $1/\sqrt2,1/\sqrt2,1/8$ in the triple and $1/\sqrt2$ in the pair. Thus $\F X\le\F Y/\sqrt2$ and $Q(H)\ge0$. Use \eqref{sec} and Theorem \ref{lower}.
\end{proof}

\subt{The coupled oscillator that motivated the problem}
Take $\mathcal H=(p\T p+q\T Dq)/2$ in conventional Hamilton equations, $D_{11}=1$, $D_{22}=2.25$, $D_{12}=D_{21}=0.3$. Rescale the normal coordinates to unit circles. With $Q=O\T q$ and $P_{\rm m}=O\T p$, the scaled pair is $(\sqrt{\omega_i}Q_i,P_{{\rm m},i}/\sqrt{\omega_i})$. With $\dot R=(\mathrm i/2)[\mathcal H,R]$, measuring $p_1$ gives coefficient pairs $a_i(-\sin\omega_i t,\cos\omega_i t)$, a common quarter turn. Divide the variances by $\sum_i a_i^2$ for unit rows. The weights are $a_i=O_{1i}\sqrt{\omega_i}$ for $D=O\diag(u^2,v^2)O\T$, with $u^2,v^2=(65\mp\sqrt{769})/40$. Choose $h=2\pi/(3u-v)\simeq4.575593$. Then $vjh\equiv3ujh\bmod 2\pi$. The seven points $\exp(2\mathrm iujh)$ are distinct since $v/u$ is irrational. Degree-three trigonometric interpolation replaces Fourier inversion, and $\sqrt2|a_2/a_1|\simeq0.404204<1$ gives the same proof. Indeed seven zeros force a trigonometric polynomial of degree at most three to vanish after multiplication by the third power of the circle coordinate.

The grid measures the variance at $0,h,\ldots,6h$ on fresh copies. Subtracting the initial value leaves six differences. The initial calibration is itself one of the seven settings.

\sect{09.1\quad WORKED EXAMPLE}{Six identical distributions and a seventh that differs}
Take frequencies $1,3$ and weights $(1,r)$ with $r>0$. This is a separate example from the coupled pair above. The grid consists of $t_j=j\pi/7$ modulo $\pi$, since advancing by $\pi$ negates the probe.

\begin{prop}[Exact two-state fiber]\label{two}
Omit any one of these seven times. Exactly two centered pure Gaussian states give vacuum distributions at the remaining six. The second is entangled in the normal modes. In the detector basis it is entangled except at one ratio $r_*>1$ with slot zero omitted. Its omitted variance exceeds one.
\end{prop}

First omit time zero. Put $b=r^2$. The unnormalized trace difference is a trigonometric polynomial of degree three in $2t$, supported on a single slot of the grid. The seven-point Fourier transform gives the unit-row variance
\[
 p(t)=1+\frac{a}{1+b}\big[1+2\cos(2t)+2\cos(4t)+2\cos(6t)\big],
\]
where $a>0$ off vacuum by the time average in Section 8.1. For $r=1/2$ the seventh variance is $1.58285$ to five decimal places.

\begin{center}
\begin{tikzpicture}[x=1.98cm,y=3.2cm,font=\footnotesize\sffamily]
\draw[soft!28] (.65,.75) -- (7.38,.75);
\foreach \x in {1,...,7}{
 \draw[soft!20] (\x,.75)--(\x,1.65);
 \node[below,soft] at (\x,.745) {$\x$};
}
\draw[rust,thick,dashed] (.65,1)--(7.38,1);
\draw[teal,very thick,domain=.65:7.38,samples=160,smooth] plot (\x,{1+.083263605*(1+2*cos(360*\x/7)+2*cos(720*\x/7)+2*cos(1080*\x/7))});
\foreach \x in {1,...,6}{\fill[teal] (\x,1) circle (1.9pt);}
\fill[teal] (7,1.582845) circle (2.3pt);
\fill[rust] (7,1) circle (2.3pt);
\node[anchor=east,teal] at (6.86,1.63) {1.58285};
\node[anchor=east,rust] at (.64,1) {1};
\node[anchor=west,teal] at (.72,1.57) {Entangled input};
\node[anchor=west,rust] at (.72,1.43) {Vacuum (dashed)};
\end{tikzpicture}

{\small\color{soft}Variance versus time index $7t/\pi$ for $r=1/2$. Slot 7 is equivalent to slot 0.}
\end{center}

\subt{Why the covariance is real in complex coordinates}
Use the block notation $H,Z$ introduced in Section 9.2 below. Comparing coefficients gives
\[
 A+bB=1+b+a,\quad z+2r\bar y=2a,\quad w=a/r,\quad g=2a/b .
\]
Since $Ty=w(z+g)$ with $T=A+B$, we have $(T-2a)\Im y=0$. If $r\le1$, then $T>2r|w|=2a$ by positivity. Thus $y,z$ are real.

If $r>1$ and $\Im y\ne0$, then $T=2a$. Write $\ell=1/b$, $m=B/a$ and $v=\Im y/a$. Taking real parts and using the constant term gives
\[
 y/a=\sqrt\ell(1+\ell)/2+\mathrm i v,\qquad z/a=1-\ell+2\mathrm i r v,
 \qquad a^{-1}=\frac{\ell+(1-\ell)m}{1+\ell}.
\]

\sect{09.1\quad WORKED EXAMPLE, CONTINUED}{The unique alternative}
The identity $HZ=Z\bar H$ follows from $H^2=I+Z\bar Z$ by positive square roots. Its off-diagonal equation $w(A-B)+g y-z\bar y=0$ gives
$v^2=\ell(m_0-m)$ with $m_0=(3+2\ell+3\ell^2)/4$. Thus $0<m<m_0$. Substituting into $B^2+|y|^2=1+w^2+g^2$ gives
\[
 F(m)=4m^2-(3+\ell^2)m+\ell^4-\ell^3-5\ell^2-4\ell=0.
\]
But $F(0)<0$ and $F(m_0)=\ell(5\ell^3+3\ell^2-5\ell-5)/2<0$ for $0<\ell<1$. Convexity excludes this branch. Thus $H,Z$ are real for every $r>0$.

\subt{A scalar equation with exactly one positive root}
Set $U=H+Z$, $V=H-Z=U^{-1}$, $d_*=\det U$. In grouped order $P=\diag(U,V)$. Since $V_{12}=-U_{12}/d_*$, we have $y/w=(d_*-1)/(d_*+1)$ and $z=4a/(d_*+1)>0$. Then $0<2\tr Z=(1-d_*^{-1})\tr U$, so $u=(d_*-1)/2>0$.

Use $U_{12}=2d_*w/(d_*+1)$ and solve $U_{11}-U_{22}/d_*=2z$, $U_{22}-U_{11}/d_*=2g$. The constant term fixes $a$, giving
\begin{align*}
 D&=bu^3+(4b+2)u^2+(2b^2+4b+3)u+(1+b)^2,\qquad
 a=\frac{b(1+b)u(1+u)^2}{D},\\
 U&=\frac{(1+b)d_*}{D}
 \begin{pmatrix}bd_*+1+u & ru(1+u)\\ru(1+u)&b+(1+u)d_*\end{pmatrix}.
\end{align*}
Expansion gives $\det U/d_*=1-bu\,p_b(u)/D^2$ with
\begin{align*}
 p_b(u)={}&bu^5+(2b^2+12b+6)u^4+(b^2+14b+11)u^3\\
           &+(2b^2+2)u^2-(3b^2+7b+5)u-2(1+b)^2 .
\end{align*}
The function $p_b(u)/u$ increases strictly from $-\infty$ to $+\infty$ on $u>0$. Its sole zero lies below one since $p_b(1)=16b+12$. Conversely this root gives $U_{11}>0$ and $\det U=d_*>0$, hence a positive solution to all equations.

\subt{The two mode decompositions}
We have $w\ne0$. In the detector basis $e=(1,r)\T$, $f=(-r,1)\T$ up to normalization,
\[
 e\T Zf=\frac a r\left[3(1-b)+\frac{2bu}{1+u}\right]>0\qquad (r\le1).
\]
For any $r$, zero cross term in $Z$ also diagonalizes $H=(I+Z^2)^{1/2}$ in this basis and is equivalent to a product. It requires $b=3(1+u)/(3+u)$. Substitution into $p_b(u)$ gives $(1+u)^2/(3+u)^2$ times
\[
 3u^5+66u^4+152u^3+82u^2-87u-72 .
\]
Again division by $u$ proves uniqueness of the positive root. It gives $r_*\simeq1.18554146$. Omitting index $k\ne0$ instead rotates the normal modes locally by the time shift $k\pi/7$. The new $H_{12}$ has imaginary part $\pm y\sin(2k\pi/7)\ne0$. This skew part survives real orthogonal detector mixing. \hfill$\square$

For $r=1/2$, $s=4a\simeq0.4163180251$ and $x=z\simeq0.1231490306$ in the companion code. The detector's reduced symplectic eigenvalue is $\sqrt{(e\T Ue)(e\T Ve)}/(1+b)\simeq1.06732$.

\sect{09.2\quad A SHARP RESONANCE THRESHOLD}{When an entire time trace loses information}
Consider two positive frequencies $u,v$, with nonzero detector amplitudes.
Absorb their signs in the choice of phases, divide the probe by its first
amplitude, and denote the resulting weights by $(1,r)$, $r>0$.

\begin{theorem}[Sharp threshold for the $1:3$ orbit]\label{threshold}
If $v=3u$, seven times with distinct $\exp(2\mathrm iut_j)$ identify every
centered pure two-mode Gaussian state if $r\le1$. For $r>1$ even the entire
continuous time trace fails to identify every state. For any irrational
frequency ratio and arbitrary nonzero weights, seven fixed equally spaced
times suffice after labeling the larger amplitude first.
\end{theorem}
\begin{proof}
In the coordinate $\xi=q+\mathrm ip$ the real covariance acts as
$H\xi+Z\overline{\xi}$ with
\[
 H=\begin{pmatrix}A&y\\\bar y&B\end{pmatrix},\qquad
 Z=\begin{pmatrix}z&w\\w&g\end{pmatrix},\qquad
 H^2=I+Z\overline Z .
\]
Here $H$ and $Z$ represent the plus and minus parts of Section 6. The unitary
$2^{-1/2}\left(\begin{smallmatrix}I&\mathrm iI\\ I&-\mathrm iI\end{smallmatrix}\right)$
conjugates $P$ to the positive matrix with block rows
$(H,Z)$ and $(\overline Z,\overline H)$. For $\xi=(e^{\mathrm iut},r e^{3\mathrm iut})^\mathsf T$
the variance is $\xi^*H\xi+\Re(\xi^* Z\overline{\xi})$. Interpolation at the seven times gives
\[
 A+r^2B,\quad z+2r\bar y,\quad 2rw,\quad r^2g ,
\]
using the constant and the real parts against $e^{-2\mathrm i k ut}$ for $k=1,2,3$.

For two candidates let $\Delta$ denote their difference and use subscript $m$
for arithmetic means. Write $T=A+B$. We have common $w,g$,
$\Delta z=-2r\overline{\Delta y}$ and $\Delta T=(1-r^2)\Delta B$.
Purity gives $Ty=z\bar w+w\bar g$ and $B^2+|y|^2=1+|w|^2+|g|^2$.
Thus $B_m\Delta B=-\Re(\overline{y_m}\Delta y)$. Taking differences in the
first identity yields, for $r\le1$,
\[
 \left(T_m-(1-r^2)|y_m|^2/B_m\right)|\Delta y|
 \le 2r|w|\,|\Delta y| .
\]
Principal minors of the positive doubled midpoint give
$A_mB_m>|y_m|^2$ and $A_mB_m>|w|^2$.
The bracket is at least $r^2 A_m+B_m>2r|w|$, forcing $\Delta y=0$.
All entries agree.

For $r>1$ fix $w=-a$ with $a>1/\sqrt{r^2-1}$. Put $g=0$,
$z=\pm x$ real, and $H=(I+Z^2)^{1/2}$. The trace $T$ is even in $x$,
starts at $2\sqrt{1+a^2}<2ra$, and grows without bound. Choose $x>0$
with $T=2ra$. Then $y=-az/T$ so $z+2r\bar y=0$ for both signs.
The diagonal of $H$ is unchanged by the sign flip, since the two $Z$
matrices are negatives of each other up to diagonal sign conjugation.
The distinct pure states thus agree for every time.

Finally if $v/u$ is irrational set $h=2\pi/|3u-v|$ after relabeling.
At $t_j=jh$ for $j=0,\ldots,6$ the phases obey the same $1:3$ relation
modulo $2\pi$, and the seven circle points are distinct. The first argument
applies. Optimality follows from Theorem \ref{lower}.
\end{proof}

\subt{An exact pair}
For $r=2$, take $w=-3$, $g=0$, $z=\pm4\sqrt6$,
$A=10$, $B=2$, $y=\mp\sqrt6$. Direct multiplication gives
$(H+Z)(H-Z)=I$, with $H$ positive definite and commuting with $Z$.
Both states give the same normalized variance at every time,
$(18-12\cos(4ut))/5$.

\sect{09.3\quad RECONSTRUCTION AT RESONANCE}{A scalar inverse throughout the sharp range}
The quadratic-form certificate in Section 6 is not required for the full
weight range of Section 9.2. The following procedure uses exact data and
applies when $0<r\le1$. Interpolation gives $c=A+r^2B$, $h=z+2r\bar y$,
$w$ and $g$. Define
\[
 q=h\bar w+w\bar g,\qquad T(b)=c+(1-r^2)b,\qquad
 K(b)\eta=T(b)\eta+2r\bar w\bar\eta .
\]
Regard the complex plane as a two-dimensional real space with its usual
inner product. The operator $K(b)$ is real symmetric with eigenvalues
$T(b)\pm 2r|w|$. On the interval $b>0$, $T(b)>2r|w|$ put
\[
 \phi(b)=b^2+\norm{K(b)^{-1}q}^2,\qquad L_0=1+|w|^2+|g|^2 .
\]
At the true $B$ we have $K(B)y=q$ and $\phi(B)=L_0$. In a fixed eigenbasis
the second term of $\phi$ is a sum of two nonnegative multiples of
$(T(b)\pm2r|w|)^{-2}$. Hence $\phi$ is strictly convex. Further,
\[
 \phi'(B)=2B-2(1-r^2)\ip{y}{K(B)^{-1}y}
 \ \ge\ 2B-\frac{2(1-r^2)|y|^2}{T(B)-2r|w|}>0
\]
by the same principal-minor bound as in the uniqueness proof. In particular
$B$ is the largest admissible root. Starting at $b_0=\sqrt{L_0}\ge B$,
iterate
\[
 b_{k+1}=b_k-\frac{\phi(b_k)-L_0}{\phi'(b_k)}.
\]
The tangent inequality for convex functions gives $B\le b_{k+1}\le b_k$.
The limit is $B$ by continuity and positivity of the derivative on this interval.
Recover $y=K(B)^{-1}q$, $A=c-r^2B$, $z=h-2r\bar y$, and then the real covariance.

\subt{Numerical check}
The accompanying implementation tests ratios $0.2,0.75,0.99,1$ at frequency
pairs $(1,3)$, $(1,\sqrt2)$ and $(\sqrt5,1)$. For each combination it tests
the vacuum and 99 draws from the real chart in Section 2. Across 1,200 trials
the largest relative Frobenius error was below $4.5\times10^{-14}$ in double
precision. This procedure assumes exact, consistent moments. No convergence
claim for perturbed data follows from the scalar iteration.

\sect{09.4\quad THE VALUE OF ADAPTATION}{When seven fixed times cannot work}
Can the last adaptive choice in Section 8 always be made in advance? Already in two modes it can be essential. Times are unrestricted, covering a full period when one exists. The guarantee holds simultaneously over the unbounded pure class.

\begin{theorem}[Fixed versus adaptive time selection]\label{gap}
On every two-mode orbit satisfying Section 8, seven adaptive times are optimal. The minimum fixed count is seven or eight. With amplitudes $(1,r)$ let $T=r^2$ and take $\alpha,\beta$ to be the smaller roots, respectively, of
\[
 188T-196T^2=1,\qquad 3515T-4900T^2=1.
\]
At frequencies $(1,2)$ exactly eight are needed for $T\le\alpha$ and seven for $T>\alpha$. At $(1,5)$ exactly eight are needed for $T\le\beta$ and seven for $T>\beta$ except possibly at $T=4/5$.
\end{theorem}

Section 9.5 proves the lower bounds. Sections 9.6--9.10 construct the schedules. Sections 9.11--9.13 treat short windows and stability near the transitions.

\subt{Which matrices can hide a pair?}
Put $q(L)=Q(L)/2$ for real symmetric $4\times4$ matrices. If $L=P-P'$ for two pure covariances, then
\begin{equation}\label{hyper}
 \det L\ge0,\qquad q(L)\le-2\sqrt{\det L}.
\end{equation}
Indeed $R={P'}^{-1/2}P{P'}^{-1/2}$ is positive and similar to the symplectic matrix $P{P'}^{-1}$. Its eigenvalues form two reciprocal pairs $\lambda_i,\lambda_i^{-1}$. With $b_i=\lambda_i+\lambda_i^{-1}-2$, \eqref{sec} gives $q(L)=-(b_1+b_2)$ and $\det L=\det(R-I)=b_1 b_2$.

Conversely, $L$ is such a difference whenever
\[
 \det L\ge0,\qquad q(L)<-2\sqrt{\det L},\qquad
 \text{and either }\det L>0\text{ or }\operatorname{rank} L=2 .
\]
The Hamiltonian matrix $JL$ is similar to its negative transpose. Its characteristic polynomial is $x^4+q(L)x^2+\det L$, since $\tr((JL)^2)=-Q(L)$. The roots form two distinct real opposite pairs, counting a possible double zero. A double zero is semisimple by the rank condition. Real eigenvectors pair to zero under the symplectic form unless their eigenvalues sum to zero. By nondegeneracy one may normalize each opposite pair to pairing one and use a symplectic basis on the zero plane if present. Thus a symplectic eigenbasis $W$ makes $J W\T L W=W^{-1}JLW$ diagonal with opposite entries in each mode. Then $X=W\T L W/2$ anticommutes with $J$, so $\sqrt{I+X^2}\pm X$ are pure by \eqref{graph}. Undoing the congruence realizes $L$ as their transformed difference.

\subt{Frequency notation}
The lower bound of seven and the adaptive upper bound follow from Theorems \ref{lower} and \ref{last}. It remains to consider coprime positive frequencies $u,v$ after rescaling time. Write
\[
 g=\gcd(2,v-u),\quad \phi=gt,\quad D=(v-u)/g,\quad S=(v+u)/g.
\]
Then $\gcd(S,D)=1$. The full trace has a constant and the four distinct harmonics $|D|,S,S-D,S+D$. The map onto these nine real coefficients is surjective by Section 8.

\sect{09.5\quad SEVEN FIXED TIMES}{A collision on every proposed schedule}
For $(u,v)=(1,2)$ or $(1,5)$ we have $S=3$, $D=1$ or $2$, respectively. Write $m=S+D$ and $T=r^2$. The harmonics are $1,2,3,m$. Extend any shorter or repeated list to seven distinct phases modulo $2\pi$ in $\phi$. The two critical amplitudes are
\[
 \sqrt\alpha\simeq0.07313671,\qquad
 \sqrt\beta\simeq0.01687033 .
\]

\subt{An invisible trace with a free top coefficient}
For every $|\lambda|=1$ there is a unique trace vanishing at the seven phases of the form
\[
 f(\phi)=c+\Re\sum_{j\in\{1,2,3,m\}} f_j e^{\mathrm i j\phi},\qquad f_m=\lambda,
\]
by degree-three interpolation. It is continuous and odd in $\lambda$. Let $z=e^{\mathrm i\phi}$. Write the monic polynomial of the seven nodes as $B(z)=\prod_i(z+z_i)$ with elementary symmetric coefficients $e_j$ in the $z_i$ and $\delta=e_7$. With $\mu=\bar\delta\bar\lambda$,
\[
 \frac{2z^m f}{B(z)}=
 \begin{cases}
 \lambda z+\mu,&m=4,\\
 \lambda(z^3-e_1z^2)+\mu(1-\bar e_1z),&m=5 .
 \end{cases}
\]
The extreme coefficients and, for $m=5$, the missing fourth harmonic give the formula.

Put $a=|f_{S-D}|$, $d=|f_D|$, $w=|f_S|$ and $M_0=|c|+a$. In mode-pair order use the lift
\[
 L=\begin{pmatrix}A&C/r\\C\T/r&G/r^2\end{pmatrix},\quad
 A=cI+R(f_{S-D}),\quad G=R(\lambda),\quad
 R(b)=\begin{pmatrix}\Re b&-\Im b\\-\Im b&-\Re b\end{pmatrix}.
\]
Matching the cross term gives
\[
 C=\tfrac12\begin{pmatrix}\Re(f_D+f_S)&-\Im(f_D+f_S)\\
 \Im(f_D-f_S)&\Re(f_D-f_S)\end{pmatrix}.
\]
As $G^2=I$ and $\det G=-1$, the Schur complement $U=A-CGC\T$ satisfies
\[
 T^2\det L=-\det U,\qquad
 T^2q(L)=-1+\tfrac T2(d^2-w^2)+T^2(c^2-a^2).
\]
Our aim is to make $q(L)<-2\sqrt{\det L}$ with $\det L>0$ or rank two.

\sect{09.5\quad CONTINUED}{The boundary of the determinant test}
The traceless part of $CGC\T$ equals $R(b)$ for
\[
 b=\tfrac14(\lambda\bar f_D^{\,2}+\bar\lambda f_S^2).
\]
If $\det U<0$, then $\sqrt{-\det U}\le |f_{S-D}-b|$ by splitting off the trace. Hence
\begin{equation}\label{boundA}
 \begin{aligned}
 T(q+2\sqrt{\det L})&\le-1/T+\tfrac12(d^2-w^2)+2|f_{S-D}-b|+T(c^2-a^2)\\
 &\le-1/T+d^2+2a+T(c^2-a^2).
 \end{aligned}
\end{equation}
If $\det U=0$, then $\sigma_{\min}(CGC\T)\le\op A=M_0$. Since $G$ is orthogonal, this singular value is at least $\sigma_{\min}(C)^2=(d-w)^2/4$. Thus
\begin{equation}\label{boundB}
 Tq\le-1/T+2M_0+2w\sqrt{M_0}+T(c^2-a^2).
\end{equation}

Choose $\lambda$ minimizing $d$. It suffices to show strict negativity in \eqref{boundA} there when $\det U<0$, and in \eqref{boundB} at every zero of $\det U$. Indeed, if the minimizer has $\det U\ge0$ but the open set $\det U<0$ is nonempty, take a boundary point by connectedness. Nearby points inside the open set then satisfy the desired strict inequality by continuity. If the open set is empty, oddness gives $\tr U=0$ somewhere, hence $U=0$ since $\det U\ge0$. This gives rank two. Section 9.4 realizes a collision in all cases.

\subt{A sampling identity for the ratio one to two}
For $m=4$ we use the following observation twice. From $n$ unit complex numbers of mean $b$ take a uniform subset of size $k$. Its sample mean $Z$ satisfies
\[
 \mathbb E Z=b,\qquad
 \mathbb E|Z-b|^2=\frac{n-k}{k(n-1)}(1-|b|^2)
\]
by expanding the square and counting ordered pairs. Thus, for any random product $Y$ of unit numbers, Cauchy--Schwarz bounds the modulus of $\mathbb E[YZ]-\mathbb E Y\, b$ by
\[
 \sqrt{(1-|\mathbb E Y|^2)\,\frac{n-k}{k(n-1)}(1-|b|^2)} .
\]
The same estimate applies to $\bar Z$. No independence is required.

\sect{09.5\quad CONTINUED}{The sharp obstruction at one to two}
Suppose $T\le\alpha<1/186$. In \eqref{boundB} augment the seven $z_i$ by $\mu/\lambda$. The quotient formula makes $(w,a,d,|c|)$ the moduli of the first four elementary sums on these eight numbers, with the last divided by two. Take a uniform triple with product $Y$, mean $Z$ and complementary mean $Z'$. Then
\[
 |\mathbb EY|=d/56,\qquad |\mathbb E[Y\bar Z]|=a/28,\qquad
 |\mathbb E[YZ']|=|c|/35.
\]
Write $s=w/8$. As $d\le w+2\sqrt{M_0}\le8+2\sqrt{63}<24$, the sampling estimate gives
\[
 M_0\le63s\,d/56+(28\sqrt{5/21}+35\sqrt{3/35})\sqrt{1-s^2}
 \le27s+24\sqrt{1-s^2}<37 .
\]
Thus the positive terms of \eqref{boundB} are at most $74+16\sqrt{37}+35^2/186<186$.

\subt{The minimizing direction}
Return to seven numbers, rotate to $e_1=x\ge0$, set $X=x/7$, $Y_0=|e_2|/21$. Choose the minimizing $\lambda$, so $d=\big||e_3|-|e_2|\big|$. Pair a uniform two-element product with the complementary mean on five elements. The expectation of their product is $e_3/35$. Thus
\[
 d\le |35X-21|Y_0+35\sqrt{(1-X^2)(1-Y_0^2)/15}.
\]
For $x\le21/5$, if $|e_3|\ge|e_2|$ the first term may be dropped, using the signed difference before the triangle inequality. Otherwise $d,|c|\le|e_2|\le(x^2+7)/2\le12.32$ and $a\le16.52$. Both cases make \eqref{boundA} negative since $35^2/15+56+35^2/186<186$ and $12.32^2+33.04+12.32^2/186<186$.

For $21/5\le x\le7$ write $\eta=7-x$. Cauchy--Schwarz yields
\[
 d^2\le(35X-21)^2+35^2(1-X^2)/15
 =196-\tfrac{350}3\eta+\tfrac{70}3\eta^2 .
\]
For $1\le\eta\le14/5$ the bound is below $103$ by convexity, which suffices in \eqref{boundA}.

\sect{09.5\quad CONTINUED}{The correction from the second harmonic}
Consider $0<\eta\le1$. Two estimates used also at the next ratio are
\[
 |p_j-7|\le j^2\eta,\quad p_j=\sum_i z_i^j,\qquad |\delta-1|\le\eta .
\]
Indeed, sum $|z_i^j-1-j(z_i-1)|\le\binom j2|z_i-1|^2$ and use $\sum_i |z_i-1|^2=2\eta$. For the second estimate write $z_i=e^{\mathrm i\theta_i}$ with $|\theta_i|\le\pi/2$, possible since $\sum(1-\cos\theta_i)=\eta\le1$. Now $\sum\sin\theta_i=0$ and $|\theta_i-\sin\theta_i|\le1-\cos\theta_i$ give $|\sum\theta_i|\le\eta$. By $2e_2=x^2-p_2$ and $6e_3=x^3-3xp_2+2p_3$,
\[
 |e_2-21|\le9\eta,\qquad |e_3-35|\le45\eta .
\]

Write $e_2=u|e_2|$, $e_3=v|e_3|$ with unit phases, arbitrary at zero. Put $\omega=v\bar u$. Choose $\mu=-\lambda\omega$ to minimize $d$. The inequality $|z/|z|-1|\le2|z-b|/b$ for $b>0$ and $z\ne0$ gives $|\omega-1|\le2(9/21+45/35)\eta=24\eta/7$. Consequently
\[
 \begin{aligned}
 V&=f_2/\lambda=e_2-x\omega,& |V-14|&\le34\eta,\\
 W&=f_3/\lambda=x-\omega,& w&\ge6-\eta,\\
 2|c|&=|\delta\bar e_3-\omega e_3|,& 2|c|&\le245\eta .
 \end{aligned}
\]
In the last bound insert $35$ in place of $e_3$ in both terms at cost $90\eta$.

The first line of \eqref{boundA} after $-1/T$ is at most
\[
 d^2-w^2/2+2|V-W^2/4|+T(c^2-a^2).
\]
The cancellation $V-W^2/4=e_2-(x+\omega)^2/4$ gives
\[
 |V-W^2/4|\le5+(9+4\cdot31/7)\eta.
\]
Use $d^2\le196-280\eta/3$, $c^2\le35\cdot245\eta/2$ and $196-a^2\le28\cdot34\eta$. The excess over $188-196T$ is at most
\[
 \eta\left[-\tfrac{280}3+6+2(9+4\cdot31/7)
 +\frac{35\cdot245/2+28\cdot34}{186}\right]<-5\eta .
\]
As $188-196T\le1/T$, this proves the obstruction, strictly even at $T=\alpha$.

\sect{09.5\quad CONTINUED}{The sharp weak-amplitude obstruction at one to five}
Take $m=5$, $T\le\beta<1/3500$. A common phase shift makes $e_1=x\in[0,7]$. For $p_j=\sum_i z_i^j$ define
\[
 J_0=xe_2-e_3,\qquad K_0=xe_3-e_4,\qquad H_0=xe_2-x .
\]
The quotient gives
\[
 \begin{aligned}
 f_2&=-\lambda J_0-\mu(x^2-1),& f_1&=-\lambda K_0-\mu H_0,\\
 f_3&=\lambda(e_2-x^2)-\mu x,& c&=\Re\{\lambda(e_5-xe_4)\}.
 \end{aligned}
\]
Counting monomials gives $|K_0|\le210$, $|c|\le224$, $|e_2-x^2|\le28$. Indeed $xe_j-e_{j+1}$ consists of $j e_{j+1}$ and $j\binom7j$ terms with a repeated index. Also $|H_0|\le140$ by expanding $\bar e_1e_2-e_1$ as $5e_1$ plus 105 unit terms. Thus $a\le350$, $w\le35$. The positive contributions in \eqref{boundB} are bounded by $1148+70\sqrt{574}+224^2/3500<3500$.

\subt{Minimizing the difference harmonic}
At a minimizer $d=\big||J_0|-|x^2-1|\big|$. Newton's identities give
\[
 J_0=(x^3-p_3)/3,\qquad K_0=(x^4-2x^2p_2-p_2^2+2p_4)/8 .
\]
For $x\le6$, $d\le40$ by $|J_0|-|x^2-1|\le x^3/3-x^2+10/3$ and $|x^2-1|\le35$. Then \eqref{boundA} suffices by $40^2+700+224^2/3500<3500$.

Take $x\ge6$ and set $\eta=7-x$. Distinct nodes force $\eta>0$. Use $|p_j-7|\le j^2\eta$ as before. Here $|J_0|\ge(6^3-7)/3>48$. With $\omega=J_0/|J_0|$ choose $\mu=-\lambda\omega$, obtaining
\[
 d=|J_0|-x^2+1\le64-32\eta+6\eta^2-\eta^3/3\le64-26\eta .
\]
For the first bound use $3|J_0|\le x^3-7+9\eta$. The power sums also give
\[
 |e_2-21|\le9\eta,\quad |e_3-35|\le45\eta,\quad
 |J_0-112|\le52\eta,\quad |K_0-210|\le256\eta,\quad |H_0-140|\le85\eta .
\]
For example, the bound on $8K_0$ uses $(1372+196+392+56+32)\eta$ by expanding the differences from $x=p_j=7$ one factor at a time.

\sect{09.5\quad CONTINUED}{Retaining the phase in the Schur complement}
Put $V=f_1/\lambda=-K_0+\omega H_0$ and $W=f_3/\lambda=e_2-x^2+x\omega$. Since $|\omega-1|\le2|J_0-112|/112\le13\eta/14$, the preceding bounds imply
\[
 |V+70|\le471\eta,\qquad |W+21|\le31\eta .
\]
For $2/5\le\eta\le1$ use the second line of \eqref{boundA}. The terms following $-1/T$ are at most
\[
 (64-26\eta)^2+140+942\eta+224^2/3500<3500
\]
by convexity and evaluation at the two endpoints.

\subt{Nearly coincident nodes}
Now $0<\eta\le2/5$. We have $40<d\le64-29\eta$ by the bounds on $J_0$ and $x\ge33/5$. Again $|\delta-1|\le\eta$. Put $\gamma=\delta\bar\omega=-(\lambda\delta)^2$, so $|\gamma-1|\le2\eta$ and $|\Re(\lambda\delta)|\le\eta$. Since $e_5-xe_4=\delta(\bar e_2-x\bar e_3)$, we obtain
\[
 |c|\le (224+9+35+7\cdot45)\eta=583\eta .
\]
In particular the estimate keeps the constant coefficient small even when the seven nodes nearly merge.

Because $f_2=-\lambda\omega d$, the traceless coefficient satisfies $4b/\lambda=W^2-\gamma d^2$. Retain the first line of \eqref{boundA}. Estimate
\[
 \left|V-W^2/4+\tfrac{721}{4}\gamma\right|
 \le\eta\left(471+\tfrac{31}{4}(42+31\eta)+\tfrac{721}{2}\right).
\]
Here $721/4=70+21^2/4$ and $d^2>721$. Thus the terms after $-1/T$ in that line exceed $3515-4900T$ by at most
\[
 \eta\left[-29(128-29\eta)+651+
 2\left(471+\tfrac{31}{4}(42+31\eta)+\tfrac{721}{2}\right)
 +\frac{583^2\eta+140\cdot471}{3500}\right]<0 .
\]
Indeed $-|W|^2/2\le-21^2/2+651\eta$, $-|V|^2\le-4900+140\cdot471\eta$, and the bracket increases to less than $-160$ at $2/5$. Since $3515-4900T\le1/T$, this proves the obstruction even at equality. Section 9.10 shows that seven fixed times suffice immediately above $\beta$.

\sect{09.6\quad EIGHT FIXED TIMES}{Choosing the zeros of a trace}
We first treat $S\ge4$. Set $d_0=|D|$ and let $\mathcal T$ be the nine-dimensional real space of traces with harmonics $d_0,S,S\pm d_0$. Take
\[
 f_\tau(\phi)=\cos(S\phi+\psi)+\tau\cos(d_0\phi).
\]
At $\tau=1$ the product-to-sum identity gives two strings of $S+d_0$ and $S-d_0$ zeros, simple and disjoint for generic $\psi$. For $\tau>1$ close enough to one, all $2S$ simple zeros persist. Every lift of $f_\tau$ has $q>0$. Indeed the two diagonal mode blocks are scalar, and twice the cross-block determinant is $(\tau^2-1)/(2r^2)>0$ for amplitudes $(1,r)$.

\subt{Why eight independent zero evaluations exist}
A trace vanishing on all these roots must be $f_\tau U$ with $U$ a real trigonometric polynomial of degree at most $d_0$. To see this multiply the trace by $z^{S+d_0}$ and divide by $z^S f_\tau$ at $z=e^{\mathrm i\phi}$. All $2S$ roots are accounted for. We show that for all but finitely many $\tau$ the only such multipliers with $f_\tau U\in\mathcal T$ are constants.

Subtract the constant term of $U$. This is a finite homogeneous linear system on the remaining coefficients with entries affine in $\tau$. It suffices to find one parameter of full column rank. Otherwise there would be solutions $U_\tau$ of unit coefficient norm for a sequence of nonzero $\tau$ tending to zero. Pass to a limit $U_0$. Comparing harmonics $S+k$, $1\le k<d_0$, in $U_0\cos(S\phi+\psi)$ leaves only the pair $\pm d_0$ in $U_0$.

On the $2S$ equally spaced zeros of $\cos(S\phi+\psi)$ the evaluations of $U_\tau\cos(d_0\phi)$ lie in the evaluation space of $\mathcal T$ by division by $\tau$. So do those of $U_0\cos(d_0\phi)$. This is impossible. Its nonzero frequencies $\pm 2d_0$ are distinct modulo $2S$ and absent from $0,\pm d_0,\pm S,\pm(S\pm d_0)$ modulo $2S$. Indeed any such coincidence would force $S$ to divide one of $d_0,2d_0,3d_0$, contrary to coprimality and $S\ge4$. Use independence of discrete Fourier characters.

A nonzero maximal minor therefore rules out only finitely many parameters. Choose a good $\tau$ just above one. The evaluation rank on the zeros is eight. Select eight independent rows. Every invisible trace is a multiple of $f_\tau$, and zero trace itself requires scalar diagonal blocks and no cross block. Thus the kernel has $q>0$ away from zero. Equation \eqref{sec} proves injectivity.

\subt{The remaining frequencies}
After excluding equal or triple frequencies, $S<4$ leaves exactly the unordered ratios $1:2$ and $1:5$. In the next two sections we construct the eight times directly. Their kernels can contain nonzero matrices with $q=0$, and sometimes $q<0$, requiring the extra determinant test.

\sect{09.7\quad THE RATIO ONE TO TWO}{A product of two quadratures}
Take frequencies $(1,2)$ with amplitudes $(1,r)$. First let $0<r<1$. In grouped order let $B=\diag(-1,r^{-2})$ and
\[
 u=(1,a)\T,\quad w=(-a,1)\T,\qquad
 L_x=\diag(uu\T+xB,-h^2 ww\T+xB).
\]
Choose $1<a<1/r$ and $0<h<r$ sufficiently close to $1/r$ and $r$ respectively. The trace of $L_x$ is independent of $x$ and factors into
\[
 \cos t+ar\cos(2t)\ \pm\ h(a\sin t-r\sin(2t)).
\]
At the limiting parameters the plus factor vanishes at $\pi$ with derivative $-1-2r^2$. Fix $t_*\in(\pi/2,\pi)$ sufficiently close to $\pi$ to make that factor positive there. For nearby parameters satisfying the strict inequalities its signs at
$0,\pi/2,t_*,\pi,2\pi$ are $+,-,+,-,+$. This gives four distinct zeros. Reflection gives four for the minus factor. Common zeros would require either $\sin t=0$, impossible since $ar<1$, or $\cos t=a/(2r)$, where the cosine part is $a(1+a^2-2r^2)/(2r)>0$.

On these eight zeros, any vanishing trace is proportional to the product, by multiplying by $e^{4\mathrm it}$ and counting polynomial roots. Thus each kernel element with nonzero trace function can be rescaled to $L_x$, since the full-trace kernel is spanned by $\diag(B,B)$. Direct expansion gives
\begin{align*}
 \det L_x&=\frac{x^2}{r^4}(x-1+a^2r^2)(x+h^2(a^2-r^2)),\\
 q(L_x)&=x[c+(1+r^{-4})x],\qquad
 c=a^2/r^2-1-h^2(1/r^2-a^2)>0 .
\end{align*}
We may impose $h^2>r^2(a^2-r^2)/(a^2-r^6)$, strict at $h=r$. Then $c/(1+r^{-4})<h^2(a^2-r^2)$. Everywhere $q(L_x)<0$ we have $\det L_x<0$. Equations \eqref{sec} and \eqref{hyper} exclude any nonzero pure difference.

\subt{When the faster mode has at least as much weight}
Relabel the frequencies $(2,1)$ and the amplitudes $(1,r)$ with $0<r\le1$. Use the zeros of
\[
 2r[\cos(-t+\alpha)-\cos(4t+\alpha)],\qquad \alpha/\pi\ \text{irrational}.
\]
The product identity gives disjoint strings of five and three zeros. Again every invisible trace is proportional to this one. In the complex notation of Section 9.2 its lifts obey $A+r^2 B=0$, $w=g=0$, $z=-2r\bar y$. Thus the kernel is contained in the $1:3$ kernel for the same amplitudes. Section 9.2 proves injectivity.

\sect{09.8\quad THE RATIO ONE TO FIVE}{Eight zeros with a missing harmonic}
For frequencies $(1,5)$ and amplitudes $(1,r)$ with $0<r<1$, choose
\[
 4/5<\alpha<1,\quad \sin(\pi/5)<\beta<1,\quad
 \alpha\beta>r^2,\qquad \alpha^2+\beta^2<1+r^4.
\]
Start at $(0.801,0.595)$, with sum of squares below one. If needed move along the segment to $(1,1)$ until $\alpha\beta=r^2$. At equality the last inequality is still strict since $(1-\alpha^2)(1-\beta^2)>0$, so move slightly farther. Put $-\pi/2<\delta<0$ with $\sin\delta=-r^2/(\alpha\beta)$. Use the zeros modulo $\pi$ of
\[
 \ell_1(t)=\cos t+\alpha\cos(5t),\qquad
 \ell_2(t)=\sin t+\beta\cos(5t-\delta).
\]
The first factor has five simple zeros. After factoring out $\cos t$, the polynomial $1+\alpha(16x^2-20x+5)$ in $x=\cos^2 t$ has two roots in $(0,1)$. The second factor alternates signs at $0,(\pi+\delta)/5,\pi/2,\pi$. Pick three of its zeros. Varying $\beta$ slightly avoids common zeros since the coefficient of $\cos(5t)$ in $\ell_2$ varies strictly and that of $\sin(5t)$ is fixed. The only possible shared zero with $\cos(5t)=0$ is $\pi/2$, where $\ell_2>0$.

\subt{The rank of the eight evaluations}
In $z=e^{2\mathrm it}$ the first five nodes sum to zero by $\alpha(z^5+1)+z^3+z^2=0$. The other three cannot sum to zero. They would form an equilateral triple, forcing $\ell_2$ to vanish at $t,t+\pi/3$ modulo $\pi$. The two equations give $\sin t=-\beta\cos(5t-\delta)$ and $\cos t=-\beta\sin(5t-\delta)$, impossible for $\beta<1$.

Let $R\ne0$ be the eight-node sum. Multiply an invisible trace by $z^5$ and divide out the eight monic linear factors. The quotient $az^2+bz+c$ satisfies $b=aR=c\bar R$ because the coefficients at powers nine and one are missing. Thus all invisible traces are proportional to $\ell_1\ell_2$.

\subt{Excluding pure differences}
In mode-pair order set $u=(1,0,\alpha/r,0)\T$, $v=(0,1,\beta\cos\delta/r,\beta\sin\delta/r)\T$ and $B=\diag(-I_2,r^{-2}I_2)$. The lifts up to scale of a nonzero invisible trace are $L_x=(uv\T+vu\T)/2+xB$. Since $u\T Jv=0$, putting $k=\alpha\beta\cos\delta$ gives
\[
 q(L_x)=x[k+(1+r^4)x]/r^4,\quad
 \det L_x=\frac{x^2}{4r^4}[(2x+k)^2-(1-\alpha^2)(1-\beta^2)].
\]
If $q<0$, then $|2x+k|\le k$ and $k^2=\alpha^2\beta^2-r^4<(1-\alpha^2)(1-\beta^2)$. This excludes a collision. If the faster amplitude is at least as large, relabel $(5,1)$ and take spacing $2\pi/14$ as in Section 9.2, giving seven distinct doubled phases. This proves the uniform upper bound of eight in Theorem \ref{gap}. \hfill$\square$

\sect{09.9\quad SEVEN WITHOUT ADAPTATION}{Choosing the two phases together}
Order the two amplitudes as $(1,r)$ with $0<r\le1$, and keep the notation of Section 9.4. The next results greatly restrict where adaptation can help.
\begin{prop}[Seven fixed times]\label{circle}
Equal amplitudes always admit seven fixed times under the nonresonance hypothesis of Section 8. For $r<1$ this holds for irrational frequency ratios and for every ordered coprime pair except possibly $(1,2),(1,5),(1,7),(1,9)$. Even for these four pairs, sufficient conditions are respectively
\[
 r^2>1/2,\qquad r^2>4/5,\qquad r\ge1/15,\qquad r\ge1/18 .
\]
Sections 9.10 and 9.11 extend these ranges.
\end{prop}

\subt{A curve on the phase torus}
Section 9.2 handles irrational ratios. For rational ratios put $s=e^{\mathrm i S\phi}$ and $z=e^{\mathrm i(D\phi+\psi)}$. The phase offset amounts to rotating the probe angles by $-\psi/2,+\psi/2$ in a passive coordinate change. Seek seven solutions modulo $2\pi$ of
\begin{equation}\label{circleeq}
 p(s)+z q_0(s)=0,\qquad
 p=s^2+as+b,\quad q_0=1+as+bs^2,
\end{equation}
where
\[
 0<b<1,\qquad a>\sqrt{(1+r^2)(1+b^2/r^2)}\ge1+b.
\]
The polynomials are coprime by subtraction and evaluation at $\pm1$. By reversal neither has a unit root. Distinct solutions have distinct $s$, since $s$ determines $z$ and $\gcd(S,D)=1$.

Use the complex blocks of Section 9.2 for a real symmetric difference $L$. With $H$ entries $A,y,B$ and $Z$ entries $\zeta,w,\xi$, the reading is
\[
 A+r^2B+2r\Re(yz)+\Re\{s(\bar\zeta/z+2r\bar w+r^2\bar\xi z)\}.
\]
On any such seven solutions the seven real columns of $c+\Re\{s(\alpha/z+\nu+\gamma z)\}$ are independent. Indeed, vanishing and multiplication by $2s p q_0$ give
\[
 2cspq_0-(s^2\alpha+\bar\gamma)q_0^2
 +(s^2\nu+\bar\nu)pq_0-(s^2\gamma+\bar\alpha)p^2=0 .
\]
This is an identity by degree at most six. Thus $p$ divides $s^2\alpha+\bar\gamma$. Its nonzero linear coefficient forces $\alpha=\gamma=0$, then $\nu=c=0$.

\sect{09.9\quad CONTINUED}{Excluding collisions and counting solutions}
Write $\lambda=x+\mathrm ih=2ry/a$. By \eqref{circleeq},
$az=-a-s-\bar s z-b(\bar s+s z)$. Substituting in the reading and using independence gives the exact kernel
\[
 A+r^2B=ax,\qquad y=\frac{a\lambda}{2r},\qquad
 \zeta=\lambda,\quad w=\frac{\bar\lambda+b\lambda}{2r},\quad \xi=\frac{b\bar\lambda}{r^2}.
\]
Put
\[
 U=AB-\frac{(a^2-(1-b)^2)x^2+(a^2-(1+b)^2)h^2}{4r^2}.
\]
Direct expansion gives
\[
 \det L=U^2,\qquad
 q(L)-2U=(A-B)^2+
     \frac{a^2-(1+r^2)(1+b^2/r^2)}{r^2}|\lambda|^2 .
\]
The latter is positive off zero, including at $\lambda=0$ since then $A=-r^2B$. Hence $q(L)>-2\sqrt{\det L}$, excluding \eqref{hyper}.

\subt{An intersection count}
For $r<1$ set $b=r^2$, $a=1+b+\epsilon$. At $\epsilon=0$ equation \eqref{circleeq} becomes $(s+1)[s+b+z(1+bs)]=0$. The first factor gives $S$ simple zeros. Choose $-e^{\mathrm i\psi}$ a regular value of the circle map
\[
 F(\phi)=e^{-\mathrm iD\phi}(s+b)/(1+bs)
\]
avoiding the images of those zeros. The map has degree $S-D>0$ by winding the factors, so the second factor gives at least $S-D$ additional simple roots. All persist for small $\epsilon>0$ by the real implicit function theorem. Indeed dividing the equation by $s e^{\mathrm i(D\phi+\psi)/2}$ makes it real.

Thus $2S-D=(3u+v)/g\ge7$ suffices. For $g=1$ the reverse inequality leaves only $(1,2)$ after the exclusions in Section 8. For $g=2$, both frequencies are odd and $3u+v\le12$, leaving $(1,5),(1,7),(1,9)$.

If $r^2>u/v$, the phase derivative of $F$ at zero is $S(1-b)/(1+b)-D<0$. Choose the regular value in the image of this decreasing arc. One negative crossing forces at least $S-D+2$ preimages by the signed count. Hence seven suffice at $(1,2),(1,7),(1,9)$ above the corresponding cutoffs.

\sect{09.9\quad CONTINUED}{Three exceptional frequency ratios}
\subt{The ratio one to five}
Take $\psi=\epsilon=0$ initially. With $x=\cos\phi$, the real equation is
\[
 \cos(2\phi)+(1+b)\cos\phi+b\cos(4\phi)
 =(x+1)(2x-1)(4b x^2-2b x-b+1)=0.
\]
For $4/5<b<1$ the quadratic has two distinct roots in $(0,1/2)$. The second factor $s+b+z(1+bs)$ of the original equation thus gives five simple zeros, four from the quadratic and one at $\pi$ shared with $s+1$. The double zero in $\phi$ there is simple in each factor. Vary $\psi$ slightly to separate the shared zero while retaining the others. The usual perturbation in $\epsilon$ now gives eight intersections.

\subt{The ratios one to seven and one to nine}
Here $S=4,5$ respectively, $D=S-1$. We give one fixed curve for each of the intervals $1/(3S+3)\le r\le1/\sqrt{2S-1}$. Set
\[
 b=\frac{S+1}{(3S-1)(2S-1)}+\frac{1}{2000},\qquad
 a=\frac{2S(1-b)}{D}-1-b+\frac1{200000}.
\]
Then $a^2-(1+r^2)(1+b^2/r^2)>1/60$ by evaluating the endpoints and using convexity of $(1+T)(1+b^2/T)$ in $T=r^2$. Put $\psi=\pi$. The real equation is $h(\phi)=0$, where
\[
 h(\phi)=\sin((2S-D)\phi/2)-b\sin((2S+D)\phi/2)-a\sin(D\phi/2).
\]
We have $h'(0)<0$, whereas $h(\phi_0)>0$ for $\phi_0=2\arccos(1999/2000)$. For the latter, with $c=1999/2000$ let $U_0=1$, $U_1=2c$, $U_{j+1}=2cU_j-U_{j-1}$. In both cases the exact inequality is
\[
 h(\phi_0)/\sin(\phi_0/2)=U_{2S-D-1}-bU_{2S+D-1}-aU_{D-1}>1/50000 .
\]
For $S=4$ one has $h(\pi/2)=-(1+a+b)/\sqrt2<0$ and $h(\pi)=1+a+b>0$. For $S=5$ one has $h(\pi/2)=b-1<0$ and $h(\pi-x)=(3-7b+2a)x+O(x^3)>0$ for small $x>0$. This gives three distinct zeros in $(0,\pi)$, their three negatives and zero. The calculation is reproduced in \texttt{check\_dual.py}.

\sect{09.9\quad CONTINUED}{All equal-amplitude orbits admit seven times}
At $r=1$ put the higher frequency first. If $S-2D\ge7$, use spacing $2\pi/|3u-v|$. Since $\gcd(2u,3u-v)=g$, this gives $S-2D$ distinct doubled phases and Section 9.2 applies. The only remaining unordered ratios are $1:2$ and $3:5$. Indeed $3u-v<7g$ and $u>v$ imply $u<7$ when $g=2$ and $u<7/2$ when $g=1$. Enumerate the coprime pairs subject to Section 8.

\subt{Two rational certificates}
For these two cases put the lower frequency first, so $D=1$ and $S=3,4$, respectively. Take $\phi=2\arctan t$ modulo $2\pi$ at
\[
 \begin{array}{c|l}
 S& t\\\hline
 3&0,\ \pm4/3,\ \pm7/5,\ 1/3,\ 2/7\\
 4&0,\ \pm5/4,\ \pm6/5,\ \pm1/4 .
 \end{array}
\]
Form the matrix $R$ with seven rows containing $1$ followed by cosine and sine pairs at harmonics $1,S,S-1,S+1$. Partition it as $[R_0\ R_1]$ with $R_0$ square. The entries are rational since $e^{\mathrm i\phi}=(1+\mathrm i t)/(1-\mathrm i t)$. In both cases $R_0$ is invertible. Setting
\[
 V=\begin{pmatrix}-R_0^{-1}R_1\\I_2\end{pmatrix},\qquad
 G=V\T\diag(1,1,1,-1,-1,-2,-2,-2,-2)V ,
\]
rational elimination gives the following componentwise lower bounds.
\[
 (G_{11},\det G)>
 \begin{cases}(1/2,1/250),& S=3,\\(3/10,1/20),& S=4.\end{cases}
\]
The quadratic form $G$ is the minimum of $2q(L)$ over lifts of an invisible trace, expressed in the two highest harmonic coefficients. Indeed $A+B=c$ gives $2(A^2+B^2)\ge c^2$ with equality attainable. The remaining terms follow from the reading in Section 9.9 and $q(L)=\tr(H^2-Z\bar Z)$. For the zero trace the only freedom is $A=-B$, with $q>0$ off zero. Thus Section 4 proves injectivity. This completes Proposition \ref{circle}. \hfill$\square$

A grid whose kernel avoids the closed cone \eqref{hyper} has a globally Lipschitz inverse on its image by compactness on the unit sphere. The constant can depend on the grid. The equal-weight construction that uses the resonance in Section 9.2 does not require strict cone exclusion.

\sect{09.10\quad CLUSTERED TIMES}{Seven observations in a short window}
At the two ratios where weak amplitudes force eight times, the same interpolation polynomial that produces a collision also supplies seven-time designs. Put $T=r^2$ and let $\alpha,\beta$ be the smaller positive roots of
\[
 188T-196T^2-1=0,\qquad 3515T-4900T^2-1=0,
\]
respectively. Thus $\sqrt\alpha\simeq0.07314$, $\sqrt\beta\simeq0.01687$.
\begin{prop}[Clustered schedules]\label{cluster}
For $(1,2)$ and $\alpha<T\le1/2$, or $(1,5)$ and $\beta<T\le1/10$, seven distinct fixed times suffice in any open time interval. For $(1,5)$ the same count holds without the interval restriction for $1/10\le T<4/5$.
\end{prop}
These are sufficient conditions for exact data. Section 9.12 quantifies the cost in stability.

\subt{The limiting kernel}
Use the notation of Section 9.5 with $m=4,5$. Start with the reciprocal polynomial
\[
 B(z)=(z+1)\prod_{j=1}^3(z^2+2u_jz+1),\qquad a=[z^6]B(z).
\]
For distinct $u_j\in(-1,1)$ its roots give seven distinct phases. For $\lambda=x+\mathrm ih$ the vanishing traces satisfy
\[
 2z^m f=B(z)
 \begin{cases}
 \lambda z+\bar\lambda,& m=4,\\
 \lambda(z^3-az^2)+\bar\lambda(1-az),&m=5.
 \end{cases}
\]
The leading and trailing coefficients and the missing fourth harmonic for $m=5$ force these quotients. Write $c$ for half the middle coefficient and $f_j$ for the coefficient at $m+j$, $j>0$. Use $R$ and $C$ from Section 9.5.
All lifts have blocks $A,C/r,C\T/r,G/r^2$ with
\[
 A=(c-y)I+R(f_{6-m}),\qquad G=yI+R(\lambda),\qquad y\in\R.
\]
First take $u_j\to u$ for a common $u\in[-1,1]$. These kernel formulas extend continuously and remain injective in $(x,h,y)$ by the block $G$. Strict exclusion of the closed cone \eqref{hyper} on the parameter unit sphere thus persists for nearby distinct nodes. For $u=1$ all limiting phases coincide at $\pi$. A common shift of the times is a passive rotation, so they may be placed in any open interval.

\subt{A seven-time example without a limiting argument}
At $(1,5)$ and $r=1/2$, take $2t=\phi$ equal to $\pi$ and $\pm\arccos(j/8)$ for $j=5,6,7$ modulo $2\pi$. Substitution of $(u_1,u_2,u_3)=(-5/8,-6/8,-7/8)$ into the quotient and completion of squares give
\[
 2^{16}\cdot17\,T^2q(L)=(1088y+249x)^2+80255x^2+35200183h^2.
\]
This is strictly positive off zero, which certifies the grid by Section 4.

\sect{09.10\quad EXACT CERTIFICATE}{A finite test on the limiting kernel}
In the limit write $v=(x,y)$. The invariants have the form
\[
\begin{aligned}
 T^2 q(L)&=T^2\det A+2T\det C+\det G=Q_T(v)+H_T h^2,\\
 T^2\det L&=\det\begin{pmatrix}A&C\\C\T&G\end{pmatrix}
 =d_4(v)+h^2 d_2(v)+h^4 d_0 .
\end{aligned}
\]
Here $d_j$ is homogeneous of degree $j$ and $d_0>0$ for the rows below. We use the following rational intervals. Restrict the first row to $T>\alpha$ and the second to $T>\beta$ when applying the result.
\begin{center}\small
\begin{tabular}{@{}cccl@{}}\toprule
$m$ & $u$ & $[a_0,b_0]$ & Forms tested\\\midrule
4 & $1$ & $[1/187,1/2]$ & All three\\
5 & $1$ & $[1/3515,1/1800]$ & All three\\
5 & $1$ & $[1/1800,1/10]$ & $Q_T$ only, $H_T>0$\\
5 & $-1$ & $[1/10,15/32]$ & All three\\\bottomrule
\end{tabular}
\end{center}
Omit the subscript $T$. The table specifies which of the following forms are positive definite on each interval.
\[
 Q,\qquad 2d_0Q-Hd_2,\qquad d_0 Q^2-HQd_2+H^2 d_4 .
\]
Also $H+2T\sqrt{d_0}>0$ on the claimed ranges. For $u=1$ this is exactly the corresponding quadratic above. For $u=-1$ check the endpoints by concavity.

If $H\ge0$ the first form suffices by $d_0>0$. Otherwise $q(L)\le0$ for a nonzero lift requires $h\ne0$. Normalize $h=1$ and write $v=\sqrt{\sigma}\,w_0$ with $Q(w_0)=-H$, $0\le\sigma\le1$. Then $T^2(\det L-q(L)^2/4)$ has coefficients in the basis $(1-\sigma)^2,2\sigma(1-\sigma),\sigma^2$ equal to
\[
 d_0-H^2/(4T^2),\qquad d_0+d_2(w_0)/2,\qquad d_0+d_2(w_0)+d_4(w_0).
\]
All are positive by the stated tests. This excludes \eqref{hyper}.

\subt{Reproducing the rational inequalities}
For each listed form $F$ with respective degree bound $k=2,2,4$ in $T$, every coefficient in $z$ of $(1+z)^k F((a_0+b_0z)/(1+z))$ is positive definite in $(x,y)$. This covers $z\ge0$ including the limiting endpoint. For the 36 coefficients, check positive leading principal minors of their Gram matrices. For a quadratic use the usual symmetric matrix. For a quartic $\sum c_j x^{4-j}y^j$ on $(x^2,xy,y^2)$ use diagonal $(c_0,4c_2/5,c_4)$ and upper entries $(c_1/2,c_2/10,c_3/2)$ in row order. The exact calculation is in \texttt{check\_clusters.py}.

\sect{09.10\quad MOVING NODES}{Extending the interval to four fifths}
It remains to cover $15/32\le T<4/5$ for $(1,5)$. Parametrize the interval by
\[
 \sqrt{3/2}<\rho\le8/5,\qquad
 \sigma=5(2\rho^2-3)/32,\qquad T=4/5-\sigma .
\]
In the same kernel formulas take the limiting polynomial
\[
 B(z)=(z+1)(z^2-\rho z+1)^2(z^2-(1+\sigma/5)z+1).
\]
Its quadratic factors have nonreal unit roots. Split the repeated factor by replacing $\rho$ by $\rho\pm\epsilon$ in the two copies. As before it suffices to test strict exclusion in the limit.

\subt{An algebraic certificate}
Use $m_0=-H$ with $Q,d_j$ as on the preceding page. The tests are
\[
 \begin{gathered}
 m_0>0,\qquad F_0=4T^2d_0-m_0^2>0,\\
 F_2=m_0 d_2+2d_0Q\succ0,\qquad
 F_4=m_0^2d_4+m_0d_2Q+d_0Q^2\succ0 .
 \end{gathered}
\]
Positive definiteness refers to the two variables $x,y$. Here $Q$ may be indefinite. If $q(L)\le0$ put $w=m_0 h^2-Q\ge0$. Then
\[
 m_0^2\big(4T^4\det L-w^2\big)=F_0w^2+4T^2(F_2w+F_4)>0
\]
on every nonzero parameter triple. This excludes \eqref{hyper}.

To verify the tests use the following six polynomials in $\rho$, with $F_2$ represented by its symmetric matrix and the discriminant taken in $y$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
 & $m_0$ & $F_0$ & $F_2(1,0)$ & $4\det F_2$ & $F_4(0,1)$ & $27\,\mathrm{disc}\,F_4(1,y)$\\\midrule
Degree & 16 & 32 & 36 & 64 & 30 & 249\\
Power removed & 0 & 1 & 0 & 2 & 0 & 8\\\bottomrule
\end{tabular}
\end{center}
Divide each polynomial by the indicated power of $2\rho^2-3$. For each resulting polynomial $P$ of degree $k$, the coefficients of
\[
 (50+50z)^k P\big((61+80z)/(50+50z)\big)
\]
are all strictly positive by expansion, as checked in \texttt{check\_clusters.py}. This covers $61/50\le\rho\le8/5$ for the quotients. At $\rho=13/10$ the quartic $F_4(1,y)$ has no real roots by Sturm's test. Its leading coefficient remains positive and the discriminant never vanishes on the required interval. Hence its real root count stays zero, proving the claim. The factors removed above vanish at $T=4/5$, so this argument gives no conclusion at that endpoint. This completes Proposition \ref{cluster} and Theorem \ref{gap}. \hfill$\square$

\sect{09.11\quad SHORT WINDOWS}{When one adaptive choice saves two settings}
Restrict all times to an open interval. For nonresonant frequencies $(1,v)$ and amplitudes $(1,r)$ write $T=r^2$. The short-window count is the optimal number of fixed times on every sufficiently short interval of positive length. The length bound may depend on $v,T$. A common shift does not affect identifiability.

\begin{theorem}[Two changes in the fixed count]\label{windows}
Every nonresonant pair has short-window count nine for all sufficiently small $T>0$. For $v=2,5,7,9$ and $0<T\le T_{\max}$ in the table the count is
\[
 \begin{cases}
 9,&0<T\le T_8,\\
 8,&T_8<T\le T_7,\\
 7,&T_7<T\le T_{\max}.
 \end{cases}
\]
The table gives approximate \emph{amplitudes} at the transitions. Exact definitions follow below.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}\toprule
$v$ & $\sqrt{T_8}$ & $\sqrt{T_7}$ & $T_{\max}$ & Adaptive count\\\midrule
2 & 0.01815819 & 0.07313671 & $1/2$ &7\\
5 & 0.00633277 & 0.01687033 & $1/10$ &7\\
7 & 0.00686138 & 0.01774396 & $1/225$ &7\\
9 & 0.00660193 & 0.01687184 & $1/324$ &7\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
Theorem \ref{last} gives seven adaptive times in any interval, by reserving a later subinterval for the last choice. Nine fixed times always suffice since the nine trace functions are independent on every interval and the full trace separates the states. We now give the matching obstructions.

\subt{The first loss of information}
Use the harmonics $\ell=2/g$, $D=(v-1)/g$, $S=(v+1)/g$, $m=2v/g$ in $\phi=gt$, with $g$ from Section 9.4 in the four integer cases and $g=1$ otherwise. Allow signed $D$. The lift from Section 9.10 uses $R(f_\ell)$ in the first block and $f_D,f_S$ in the cross block.

As eight distinct phases coalesce at zero, the limiting equations set the derivatives of orders zero through seven to zero. Fix the real part of $f_m$ to one. The limiting trace is even, with constant $C$ and coefficients $a_{\rm e},d_{\rm e},w_{\rm e}$ at $\ell,D,S$, respectively. Solving gives
\[
 C=9v^2-1,\qquad a_{\rm e}=-\frac{v^2(9v^2-1)}{v^2-9},\qquad
 d_{\rm e}=\frac{4v(3v+1)}{v-3},\qquad w_{\rm e}=-\frac{4v(3v-1)}{v+3}.
\]

\sect{09.11\quad CONTINUED}{Passing from nearby times to derivatives}
Translate $k=7$ or $8$ distinct phases to $\theta_j$ with arithmetic mean zero on a short arc. Set $s=\frac12\sum_j\theta_j^2$. For either size let $P(z)=\prod_j(z-\theta_j)$. Then
\[
 P(z)=z^k-sz^{k-2}+O(s^{3/2})
\]
coefficientwise. For each $i=0,\ldots,k-1$ impose
\[
 0=\frac1{2\pi\mathrm i}\int_{|z|=1}\frac{f(z)z^{k-1-i}}{P(z)}\,dz
 =[z^i]f+s[z^{i+2}]f+O(s^{3/2})\norm{f}_{\rm coeff}.
\]
Here $f$ is the entire extension of the real trigonometric trace, $[z^i]$ takes a Taylor coefficient at zero, and the norm is Euclidean on the nine real coefficients. The first equations are equivalent to the sample zeros by residues and the Vandermonde matrix. The expansion follows by expanding $1/P$ on the contour and is uniform even for unequal gaps.

For seven samples prescribe $f_m=x+\mathrm ih$. The limiting system on the other coefficients splits into the even orders $0,2,4,6$ and odd orders $1,3,5$. These are Vandermonde systems on squared frequencies, with zero included for the even system and an extra frequency factor for the odd one. For eight samples include the odd order seven and solve also for $h$. Nonresonance gives invertibility in each case. Thus nearby kernels converge in these coordinates. The preceding even formulas follow by substitution or interpolation.

\subt{A universal nine-setting regime}
On the limiting eight-sample lift take $x=1$ and $G=yI+R(1)$. Remove the amplitudes as in Section 9.10. The position and momentum determinants are respectively
\[
 -[y+1+(d_{\rm e}+w_{\rm e})/2]^2,\qquad
 (C-y-a_{\rm e})(y-1)-(d_{\rm e}-w_{\rm e})^2/4 .
\]
The first identity uses $f(0)=0$. The second determinant is strictly negative at $y=1$ since $d_{\rm e}-w_{\rm e}=24v(v^2+1)/(v^2-9)\ne0$. Fix $y<1$ close enough to one that both are negative. Their product $T^2\det L$ is positive and independent of $T$, while $T^2q(L)\to y^2-1<0$ as $T\downarrow0$. Thus $q(L)<-2\sqrt{\det L}$ for small $T$. This strict collision criterion persists for all sufficiently close distinct phases by the convergence just proved. Shorter lists can be extended to eight, proving the first assertion of Theorem \ref{windows}.

\sect{09.11\quad CONTINUED}{The transition from eight to seven}
For the four listed frequencies define $T_7$ as the smaller root of $aT-bT^2=1$, using the next table. For seven phases put $f_m=\mathrm i$ and $y=0$. The limiting lower coefficients are $\mathrm i b_j$. The first correction replaces $b_j$ by $b_j+s b'_j$, where $b_m=1$ and
\[
 \sum_{j\in\{\ell,D,S,m\}} j^p b_j=0\quad(p=1,3,5),\qquad
 b'_j=-(m^2-j^2)b_j/42.
\]
Indeed the fifth moment of $b'$ must be the seventh moment of $b$ divided by $42$ by the Taylor formula above. Its first and third moments vanish. The even correction is zero to this order.
\begin{center}\small
\begin{tabular}{@{}crrr|rrrr@{}}\toprule
$v$ & $b_\ell$ & $b_D$ & $b_S$ & $a$ & $b$ & $c$ & $d$\\\midrule
2 &14&$-14$&$-6$&188&196&136&112\\
5 &$-70$&64&$-21$&3515&4900&3680&5600\\
7 &$-77$&66&$-32$&3178&5929&6512&13552\\
9 &$-91$&$224/3$&$-130/3$&$10546/3$&8281&$107120/9$&$94640/3$\\\bottomrule
\end{tabular}
\end{center}
For this lift $L_0$ the limiting Schur complement is $R(\mathrm i[b_\ell+(b_D^2-b_S^2)/4])$ with positive bracket. Thus $\det L_0>0$ persists. Substituting the corrected coefficients into Section 9.5 gives
\begin{equation}\label{barrier}
 T^2(q(L_0)+2\sqrt{\det L_0})=-1+aT-bT^2-T(c-dT)s+O(Ts^{3/2}).
\end{equation}
Here $a=b_D^2-b_S^2+2b_\ell$, $b=b_\ell^2$, and $-c,-d$ are their first variations. The error is uniform up to $T_{\max}$ since $\det G=-1$ is fixed. Thus every sufficiently short list of seven fails at $0<T\le T_7$, including equality.

\subt{The reverse implication}
For $v=2,5$ Section 9.10 proves sufficiency above $T_7$ through $T_{\max}$. Translating the limiting center from $\pi$ to zero merely changes coordinates. For $v=7,9$ the limiting trace has constant $Cx$ and lower coefficients $(a_{\rm e},d_{\rm e},w_{\rm e})x+\mathrm i(b_\ell,b_D,b_S)h$. In Section 9.10 notation,
\[
 Q=T^2(Cx-y)^2+y^2+x^2[T((d_{\rm e})^2-w_{\rm e}^2)/2-1-T^2a_{\rm e}^2].
\]
The bracket exceeds one on $[1/a,T_{\max}]$ by concavity and checking the endpoints. The remaining determinant tests are given on the next page.

\sect{09.11\quad CONTINUED}{Testing both thresholds}
For $v=7,9$ use the expansion of Section 9.10 with $d_4=(y+px)^2R_4$. We obtain
\[
\begin{array}{c|rr}
 &v=7&v=9\\\hline
 d_0 &571536&6250000/9\\
 d_2&10951200x^2+57024xy-3240y^2&(120244000x^2+728000xy-41000y^2)/9\\
 R_4 &12004x^2-980xy+y^2&16676x^2-1548xy+y^2
\end{array}
\]
where $p=50,46$, respectively. Thus $d_2\ge-5000y^2$ by completing squares and $d_4\ge-6000y^4$ since negativity requires $|x|<|y|/10$. Also $H=-1+T(b_D^2-b_S^2)/2-T^2b_\ell^2\ge-1$ on the indicated intervals. When $H<0$ the last two forms of Section 9.10 are at least $(2d_0-5000)Q$ and $(d_0-11000)Q^2$. Since $H+2T\sqrt{d_0}=aT-bT^2-1$, strict exclusion follows for $T_7<T\le T_{\max}$ by the same proof. The forms stay positive definite at $T_7$.

\subt{The transition from nine to eight}
Use the eight-sample limit with $x=1$. Put $B=((d_{\rm e})^2-w_{\rm e}^2)/2$ and
\[
 \begin{aligned}
 Q_T(y)&=y^2-1+BT+T^2((C-y)^2-a_{\rm e}^2),\\
 D(y)&=\big[y+1+(d_{\rm e}+w_{\rm e})/2\big]^2
 \big[(d_{\rm e}-w_{\rm e})^2/4-(C-y-a_{\rm e})(y-1)\big].
 \end{aligned}
\]
These are $T^2 q$ and $T^2\det L$. On $|y|\le1$ we have $D(y)>0$ from the displayed factors. Define
\[
 \Psi(T,y)=Q_T(y)+2T\sqrt{D(y)},\qquad
 \min_{|y|\le1}\Psi(T_8,y)=0.
\]
On $0\le T\le T_7$, $\partial_T\Psi\ge B-2T_7a_{\rm e}^2>0$ in each row. The minimum starts at $-1$ and is positive at $T_7$ by the positive definite $Q$ tests. This defines $T_8$ uniquely. For $|y|\ge1$ already $Q_T(y)>0$ when $0<T\le T_7$. The omitted case $x=0$ has positive $q$ off zero.

Consequently the limiting kernel avoids \eqref{hyper} for $T_8<T\le T_7$, with strict exclusion persisting for eight nearby distinct phases by compactness. For $T<T_8$, a minimizing $y$ gives a strict collision. To settle equality we must keep the first correction.

\sect{09.11\quad CONTINUED}{Why equality costs a ninth setting}
For the eight-sample lift the first variation of each even coefficient $E_j$ with $j=0,\ell,D,S$ is $E'_j=-(m^2-j^2)E_j/56$, including $E_0=C$. This follows from the order-six Taylor equation, just as for the odd correction with divisor $42$. The odd terms vanish to first order and $f(0)=0$ to that order. Denote the resulting variations of $Q_T,D$ by dots. Direct substitution gives
\[
\begin{array}{c|l}
 v & \dot Q_T/T\\\hline
 2&4(5Ty-91T-208)\\
 5&50(4Ty+1204T-185)\\
 7&154(5Ty+1034T-98)\\
 9&702(3Ty+546T-38)
\end{array}
\qquad
\begin{array}{c|l}
 v&\dot D\\\hline
 2&4(y-31)(5y^2-148y+4967)\\
 5&25(2y+127)(8y^2+1502y-38131)/2\\
 7&154(y+50)(5y^2+662y-11152)\\
 9&234(y+46)(9y^2+1058y-15376).
\end{array}
\]
Both variations are strictly negative throughout $|y|\le1$, $0<T\le T_7$. Thus at $T_8$, choosing a minimizing $y$ gives a strictly negative value of $T^2(q+2\sqrt{\det L})$ for every sufficiently short distinct grid since $s>0$ and the remainder is $O(s^{3/2})$. This proves Theorem \ref{windows}. \hfill$\square$

\subt{A concrete consequence}
At $1:2$ with $r=0.01$, seven adaptive measurements work in every positive-length interval. A fixed list can achieve eight with sufficient time, yet every fixed eight-time list in a sufficiently short interval misses some pair of pure states. At $r=0.04$ the short-window count is eight. At $r=0.10$ it is seven.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small\sffamily]
\foreach \yy/\lab in {1.4/Short window,0.7/Free timing,0/Adaptive}{
 \node[anchor=east,text=ink] at (-0.08,\yy+0.3) {\lab};
 \fill[teal!12] (0,\yy) rectangle (11,\yy+0.60);
}
\fill[rust!20] (0,1.4) rectangle (1.81582,2);
\fill[ink!14] (1.81582,1.4) rectangle (7.31367,2);
\fill[ink!14] (0,0.7) rectangle (7.31367,1.3);
\foreach \xx/\yy/\countval in {0.90791/1.7/9,4.56475/1.7/8,9.15684/1.7/7,3.65684/1/8,9.15684/1/7,5.5/0.3/7}
 \node[font=\small\sffamily\bfseries] at (\xx,\yy) {\countval};
\foreach \xx/\rr in {1.81582/0.01816,7.31367/0.07314}{
 \draw[densely dashed,soft] (\xx,2.06) -- (\xx,-0.18);
 \node[anchor=north,text=soft] at (\xx,-0.18) {\rr};
}
\draw[->,soft] (0,-0.10) -- (11.3,-0.10) node[right] {$r$};
\node[anchor=north] at (0,-0.18) {$0$};
\node[anchor=north] at (11,-0.18) {0.11};
\end{tikzpicture}

{\small\color{soft}Optimal counts at $1:2$ for $r>0$. Each threshold belongs to the band on its left.}
\end{center}
\subt{Checking the numbers}
The rounded values of $\sqrt{T_8}$ are reproducible by testing rational endpoints. At a lower trial $T$, exhibit a rational $y$ with $Q_T<0$ and $Q_T^2>4T^2D$. At the upper trial, check $Q_T>0$ for $|y|\ge3/4$, then use a Sturm count and the value at zero to certify $4T^2D-Q_T^2>0$ on $[-3/4,3/4]$. The program \texttt{check\_window.py} also verifies the derivative tables and the lower-frequency moment equations by exact arithmetic.

\sect{09.12\quad CONDITIONING}{The price of crossing a threshold}
Take one of the four ratios in Theorem \ref{windows} and $k=7$ or $8$. Let $\Delta=T-T_k\downarrow0$. For $k$ phases $\Phi$ define
\[
 s(\Phi)=\frac12\min_c\sum_j\operatorname{dist}(\phi_j,c)^2,\qquad
 \gamma_T(\Phi)=\inf_{P\ne P'}\frac{\max_j|f_{P-P'}(\phi_j)|}{\F{P-P'}} .
\]
Here distance is the shorter angular distance and $P,P'$ range over all centered pure covariances. The trace $f$ is unnormalized. Unit normalization divides the gain $\gamma_T$ by $1+T$. Its reciprocal measures the worst error amplification on the image.

\begin{theorem}[Sharp concentration and sensitivity]\label{concentration}
On any sufficiently short \emph{fixed} arc of positive length,
\[
 \sup_{\Phi\ {\rm injective}}s(\Phi)\sim K_k\Delta,\qquad
 \sup_\Phi\gamma_T(\Phi)\asymp\Delta^{k/2}.
\]
For $k=7$ at $1:2$ and $1:5$ both statements also hold with unrestricted times. The constants are
\[
 K_7=\frac{a-2bT_7}{T_7(c-dT_7)},\qquad
 K_8=\min_{y\in Z}\frac{\partial_T\Psi(T_8,y)}{-\dot\Psi(T_8,y)},
\]
where $Z=\{y\in[-1,1]:\Psi(T_8,y)=0\}$ and $\dot\Psi=\dot Q_T+T\dot D/\sqrt D$. Use the grid $\phi_j=j\lambda\sqrt\Delta$ up to translation, with $j=-3,\ldots,3$ for seven and $j=\pm1,\ldots,\pm4$ for eight. Put $p_7=14$, $p_8=30$. Each fixed $0<\lambda<\sqrt{K_k/p_k}$ attains the gain order. Each fixed $\lambda>\sqrt{K_k/p_k}$ gives a collision for small $\Delta$.
\end{theorem}

\subt{Why a successful grid must shrink}
For seven the right side of \eqref{barrier} equals
\[
 (a-2bT_7)\Delta-T_7(c-dT_7)s+o(\Delta+s).
\]
For eight take a minimizing $y$ in the formula for $K_8$. The corresponding expansion is $\partial_T\Psi\,\Delta+\dot\Psi\,s+o(\Delta+s)$ at $(T_8,y)$. As the leading coefficients have opposite signs, injectivity first forces $s=O(\Delta)$ on a sufficiently short arc. Substitution then gives $s\le(K_k+o(1))\Delta$. Repetitions cannot help by the lower counts in Section 9.11.

\sect{09.12\quad CONTINUED}{A limit even on the best choice of times}
For seven at $1:2$ and $1:5$ we must still justify the restriction to a short arc when times are free. In Section 9.5 the boundary estimates and the estimates away from small $\eta=7-|e_1|$ have uniform strict slack at $T_7$. For small $\eta$ the bound at the minimizing direction in \eqref{boundA} is at most
\[
 a-bT-1/T-c_0\eta,\qquad c_0=5\ \text{or}\ 160.
\]
The bounds still apply just above $T_7$ since $T_7<1/186$ or $1/3500$, respectively, and $a-bT_7-1/T_7=0$. Thus injectivity forces $\eta=O(\Delta)$ by the boundary argument. Rotating the sum of the $z_i$ onto the positive real axis gives $\sum|z_i-1|^2=2\eta$. All phases must lie in an arc of length $O(\sqrt\Delta)$.

\subt{An upper bound on gain}
About the same center as an injective schedule choose an auxiliary grid with $\lambda>\sqrt{K_k/p_k}$. As $s=p_k\lambda^2\Delta$ this grid has a collision. Normalize the difference $L$ to unit Frobenius norm for computing the ratio. The trace $f_L$ has $k$ zeros on the auxiliary grid and uniformly bounded derivative of order $k$. By the polynomial interpolation remainder, its magnitude at each actual sample is at most a constant times the product of the distances to those zeros. Each distance is $O(\sqrt\Delta)$. Hence $\gamma_T(\Phi)=O(\Delta^{k/2})$. For noninjective lists the gain is zero.

\subt{Numerical checks on pairs of pure states}
In the two unrestricted cases take the grid multiplier $\lambda=\frac12\sqrt{K_7/14}$ and the auxiliary multiplier $4\lambda$. The program \texttt{check\_transition.py} solves the sine equations, constructs two pure covariances and computes their largest reading difference on the narrower grid divided by their Frobenius distance. It uses 85 decimal digits internally.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Frequency ratio & $\Delta/T_7=10^{-3}$ & $10^{-5}$ & $10^{-7}$\\\midrule
$1:2$ & $4.37\cdot10^{-14}$ & $4.36\cdot10^{-21}$ & $4.36\cdot10^{-28}$\\
$1:5$ & $5.18\cdot10^{-15}$ & $5.18\cdot10^{-22}$ & $5.18\cdot10^{-29}$\\\bottomrule
\end{tabular}
\end{center}
These are individual witnesses. The factor of about $10^7$ for each hundredfold reduction agrees with the predicted exponent. The lower bound on gain requires control of \emph{all} pairs.

For eight times, \texttt{check\_window.py} uses cosine interpolation to construct pairs for all four ratios. Between $\Delta/T_8=10^{-7}$ and $10^{-9}$ the observed log--log slopes are within $10^{-6}$ of four.

\sect{09.12\quad CONTINUED}{Matching the gain by a symmetric grid}
Take the stated symmetric grid with $0<\lambda<\sqrt{K_k/p_k}$. Suppose along a sequence $\Delta\downarrow0$ unit matrices $L$ in the closed cone \eqref{hyper} have all readings $o(\Delta^{k/2})$. Write $\tau=\lambda\sqrt\Delta$. Reflect both momenta by $R_0=\diag(1,-1,1,-1)$. Even and odd parts under $L\mapsto R_0LR_0$ give the cosine and sine parts of the trace. The grid determines each part separately at the nonnegative nodes.

\subt{Interpolation with different scales}
Interpolate the even residuals by the constant and three lower cosines. Use the three lower sines for seven nodes and all four sines for eight. The respective inverse norms are $O(\tau^{-6})$ for the even system and $O(\tau^{-5}), O(\tau^{-7})$ for the odd systems. Indeed Taylor expansion gives a factorization
\[
 (V+O(\tau^2))\,\diag(\tau^p)\,W
\]
with $V_{jp}=j^p$ and $W_{p\nu}=\pm\nu^p/p!$, using the consecutive even or odd powers from zero or one, respectively. The first omitted power exceeds the largest retained power by two. The two square factors at zero are invertible by the same Vandermonde argument as before.

Lift the corrections linearly by the block formulas, with bounded norm since $T_k>0$. We have $L=K+E+O_1$ with $K$ in the exact kernel. For seven, the even correction $E$ is $o(\sqrt\Delta)$ and the odd correction $O_1$ is $o(\Delta)$ in Frobenius norm. For eight these orders interchange. Pass to a convergent subsequence. The limiting kernel element has norm one and belongs to \eqref{hyper}.

\subt{Eight samples}
The kernel is even by symmetry and invertibility of the sine system. In the limit $x\ne0$ by Section 9.11. Divide by $x$, bounded away from zero, so $y$ tends to a point of $Z$. On $Z$ the expression $\partial_T\Psi+p_8\lambda^2\dot\Psi$ is strictly positive by choice of $\lambda$. It stays so on a neighborhood. Since $\Psi(T_8,y)\ge0$, the expansion of $T^2(q+2\sqrt{\det})$ on the exact kernel is thus bounded below by a positive constant times $\Delta$. The determinant stays positive. This smooth expression is invariant under reflection, so its derivative in odd directions vanishes on even matrices. The change from the corrections is $O(\F E+\F{O_1}^2)=o(\Delta)$, contradicting \eqref{hyper}.

\sect{09.12\quad CONTINUED}{The last half power}
\subt{Seven samples}
Now the limiting obstruction is odd. Let $v_0=(x,y)$ be the two even parameters in Section 9.10 and $h$ the odd parameter of $K$. These parameters stay bounded by the second diagonal block. Define
\[
 \mathcal D(L)=T^4(4\det L-q(L)^2).
\]
At the limiting grid, $H<0$, $F_0=0$ and $F_2,F_4$ are positive definite by Sections 9.10 and 9.11. The identity
\[
 m_0^2\mathcal D(K)=F_0 w^2+4T^2(F_2w+F_4),\qquad
 m_0=-H,\quad w=-T^2q(K),
\]
is algebraic and applies to every symmetric grid with the same even and odd parametrization. Here $F_2,F_4$ are evaluated at $v_0$. Indeed the parity of the kernel and reflection invariance make $q$ and the determinant even in $h$, giving the expansions of Section 9.10. The coefficients depend continuously on the grid in the limiting coordinates of Section 9.11.

In the limit, $w\ge0$ and $\mathcal D(K)\le0$ by \eqref{hyper}, so $F_4$ forces $v_0=0$. Thus $|h|$ stays bounded below and $w$ stays positive. On the approaching grids $F_0=\mathcal D(L_0)$ has order $\Delta$ with positive sign by \eqref{barrier}, because $s=p_7\lambda^2\Delta$ and $q(L_0)$ has a strictly negative limit. Positivity of $F_2,F_4$ persists. It follows that
\[
 \mathcal D(K)\gtrsim\Delta+\norm{v_0}^2 .
\]

This time $\mathcal D(-R_0LR_0)=\mathcal D(L)$ since $R_0JR_0=-J$. This changes the sign of the even component alone, so the derivative in even directions vanishes at a purely odd matrix. Bounded second derivatives and $\F{K_{\rm even}}=O(\norm{v_0})$ give
\[
 |\mathcal D(L)-\mathcal D(K)|\lesssim(\norm{v_0}+\F E)\F E+\F{O_1}
 =o(\Delta+\norm{v_0}^2).
\]
This contradicts $\mathcal D(L)\le0$. This proves the gain bound and injectivity. Letting $\lambda$ approach its cutoff from below gives the sharp spread constant. \hfill$\square$

\boxnote{\textbf{Interpretation.} Near either transition there are enough exact variances to identify the state. Yet every successful list in the theorem must fit in a shrinking arc. The best worst-case inverse amplification grows as $\Delta^{-7/2}$ or $\Delta^{-4}$, respectively. These are deterministic bounds on the unbounded pure class. They do not by themselves give a sampling rate on a fixed norm ball.}

\sect{09.13\quad BOUNDED STATES}{How a norm bound changes the transition}
The divergence in Section 9.12 comes from increasingly large covariances. We can quantify the effect of excluding them. Keep the four frequency pairs and the phases of Section 9.11. Restrict the infimum defining $\gamma_T$ to $\mathcal P_2(M)$ and let $\Gamma_{k,M}(T,b)$ be the supremum of this gain over all lists of $k$ phases in an arc of length $b$. Here $b$ denotes an angular width. Put
\[
 \Delta=T-T_k,\quad \Delta_\pm=\max\{\pm\Delta,0\},\quad
 \rho=\sqrt{\Delta_++M^{-2}},\qquad w=\min\{b,\rho\}.
\]

\begin{theorem}[Two scales for the best gain]\label{capgain}
For each $k=7,8$ there are constants $c,C,\delta,b_0>0$ such that for all sufficiently large $M$ and $0<b\le b_0$ the following hold within any arc of length $b$.
\begin{enumerate}
 \item If $0<T\le T_k-C/M^2$, every fixed list of $k$ phases fails on $\mathcal P_2(M)$.
 \item If $-c/M^2\le\Delta\le\delta$, the minimum fixed count is $k$ and
 \[
   \boxed{\displaystyle \Gamma_{k,M}(T,b)\asymp\rho\,w^{k-1}.}
 \]
 The constants are independent of $M,T,b$. The symmetric grids of Section 9.12 with spacing $\lambda w$ attain this order for a sufficiently small fixed $\lambda>0$.
\end{enumerate}
For $k=7$ at $1:2$ and $1:5$ both assertions also hold for free timing, with $w=\rho$. The gain formula extends to $M=\infty$ for $0<\Delta\le\delta$.
\end{theorem}

\subt{At the exact transition}
For a fixed short window and $T=T_k$, the best inverse amplification grows as $M^k$. Once the window is narrower than $1/M$ the order becomes $M/b^{k-1}$. For each large finite $M$, $k$ fixed settings still suffice slightly below $T_k$. The theorem locates the change to within order $M^{-2}$, without giving its exact position or assuming monotonicity.

\subt{A necessary separation from a repeated root}
Let $L$ be a unit Frobenius secant direction on the capped class, $A$ the arithmetic midpoint of the two covariances and $H=JL$. Subtracting the two purity identities gives $AH=H\T A$. Thus $A^{1/2}HA^{-1/2}$ is symmetric. Since $M^{-1}I\preceq A\preceq MI$ and the eigenvalues of $H^2$ solve $u^2+q(L)u+\det L=0$,
\begin{equation}\label{midgap}
 \op{H^2+q(L)I/2}\le M\sqrt{q(L)^2/4-\det L}.
\end{equation}

\sect{09.13\quad CONTINUED}{The cost of a collision}
The left side of \eqref{midgap} stays bounded below near the limiting unit obstructions of Section 9.12. For seven, in grouped coordinates the odd obstruction has only the cross block $D$ and its transpose. Its entries on the diagonal of $D$ are proportional to $-b_\ell,-1/T_7$, with the same proportionality factor. The trace is nonzero and an off-diagonal entry is nonzero. Thus $D^2$ is nonscalar by Cayley--Hamilton. It occurs as a block of $H^2$.

For eight write the even obstruction as $\diag(U,V)$ in grouped coordinates. Both determinants are negative, and the product of the two off-diagonal entries $U_{12}V_{12}$ is positive by $B>0$ in Section 9.11. Scalarity would imply $V=(q/2)U^{-1}$ with $q<0$, forcing opposite signs. Compactness now gives
\[
 \mathcal D(L)=T^4(4\det L-q(L)^2)\le-c_1/M^2
\]
for every capped unit secant near these obstructions, with $T$ near $T_k$ and $c_1>0$. For $M=\infty$ use $\mathcal D\le0$ directly from \eqref{hyper}.

\subt{Realizing a difference with bounded norm}
Conversely let $L$ be symmetric and bounded with $H=JL$ having distinct real eigenvalues $\pm a,\pm d$, $0<a<d$. Suppose each spectral projector has operator norm at most $R$. For unit eigenvectors $u,v$ at opposite eigenvalues the projector onto $u$ is $uv\T J/(v\T Ju)$ and has norm $1/|v\T Ju|$. Normalize the symplectic pairing to one, adjusting signs and multiplying both lengths by its inverse square root. The symplectic eigenbasis $W$ of Section 9.4 then satisfies
\[
 \op W=\op{W^{-1}}\le 2\sqrt R,\qquad
 \op{W\T L W}=d.
\]
The construction there realizes $L$ as a difference of pure covariances of norm $O(R)$. This remains true for a semisimple double zero with bounded projector. Indeed an orthonormal basis $u,v$ of the zero plane gives a symplectic projector of norm $1/|v\T Ju|$ by the same pairing formula on that plane.

\subt{A useful normalization}
Center the phases at their arithmetic mean before prescribing $f_m$ as in Section 9.11. For the resulting witnesses use $L_*=TL$. It has the form
\[
 L_*=\diag(\sqrt T I_2,I_2)\,L_{\rm geom}\,\diag(\sqrt T I_2,I_2)
\]
in mode order, where $L_{\rm geom}$ is the lift with the amplitudes removed. On sufficiently short arcs $L_{\rm geom}$ is uniformly bounded with determinant bounded below by a positive constant. For eight take any fixed $y\in Z$. For seven use $L_0$ of \eqref{barrier}.

\sect{09.13\quad CONTINUED}{Which grids are too wide?}
For these witnesses write $H_*=JL_*$ and use $a,d$ for the two positive eigenvalues when the collision inequality is strict. For $0<T\le T_k+\delta$, on short arcs, whenever $\Delta_-+s$ exceeds a sufficiently large multiple of $\Delta_+$ and is positive, we have
\[
 q(L_*)+2\sqrt{\det L_*}\le -c_2(\Delta_-+s),\qquad
 d\asymp1,\quad a\asymp T,\quad d^2-a^2\gtrsim\sqrt{\Delta_-+s}.
\]
Indeed near $T_k$ the first inequality follows from the expansions of Section 9.12. Below and away from $T_k$ the limiting expressions are strictly negative all the way to $T=0$, by \eqref{barrier} and monotonicity of $\Psi$ at the chosen $y$. The remaining estimates follow from $a^2d^2=\det L_*\asymp T^2$ and $a^2+d^2=-q(L_*)$, bounded below throughout the strict region by the first inequality near zero and by $2ad$ elsewhere.

The projector onto the small pair is $(d^2I-H_*^2)/(d^2-a^2)$. Split it with $(I\pm a H_*^{-1})/2$, and split its complement with $(I\pm H_*/d)/2$. Since $\op{H_*^{-1}}=O(1/T)$ by the preceding normalization, every single projector is $O((\Delta_-+s)^{-1/2})$. Hence we have a collision within the cap whenever
\begin{equation}\label{wide}
 \Delta_-+s\ge C_1(\Delta_++M^{-2})
\end{equation}
for a sufficiently large $C_1$ and $\rho>0$. This proves the first assertion locally and forces $s=O(\rho^2)$ for successful grids. A list of at most $k-1$ distinct phases also fails near the transition. Extend it to $k$ distinct phases, putting one an adequate multiple of $\rho$ away from one existing phase. Extra phases may lie outside the requested window, within the larger arc where the estimates hold. Decrease $b_0,\delta$ if necessary.

\subt{An upper bound even when the interval shrinks}
If $b\ge\rho$, the previous interpolation argument with a wider auxiliary grid of scale $\rho$ gives gain $O(\rho^k)$. For $b<\rho$ use $k-1$ distinct auxiliary phases inside the given window and one a large fixed multiple of $\rho$ from its center. Then $s$ satisfies \eqref{wide}, since $2ks$ is the sum of squared pairwise distances. The collision trace on this grid, divided by the norm of its difference, has bounded $k$th derivative. For every actual phase the first $k-1$ factors in the interpolation remainder are bounded by $b$ and the last by $O(\rho)$. This gives the bound $O(\rho b^{k-1})$.

\sect{09.13\quad CONTINUED}{Why the two scales suffice}
On the symmetric grid of spacing $\tau=\lambda w$, take $\lambda<1/8$. Suppose along a sequence with $\rho\to0$ and $\Delta_-\le c/M^2$ that unit capped secants $L$ have readings $o(\rho w^{k-1})$. As in Section 9.12 write $L=K+E+O_1$. The interpolation losses are $O(\tau^{1-k})$ for the parity of $k-1$ and $O(\tau^{2-k})$ for the other. Thus the first correction is $o(\rho)$ and the second $o(\rho w)=o(\rho^2)$. The same limit argument puts $L$ near one of the obstructions of Section 9.12.

For seven set $z=\norm{v_0}^2$ and for eight set $z=0$. For each sufficiently small fixed $\lambda$ we obtain the following bounds. The constants $c_3,C_2$ are independent of $\lambda$, while the little-oh terms may depend on it.
\[
 \mathcal D(K)\ge c_3(\Delta_++z)-C_2(\Delta_-+\lambda^2\rho^2)+o(\rho^2),
 \qquad
 |\mathcal D(L)-\mathcal D(K)|=o(\rho^2+z).
\]
For seven use the identity with $F_0,F_2,F_4$ on the odd limit line and its neighborhood. The multiplier of $F_0$ is bounded above and away from zero. Factor $F_0=\mathcal D(L_0)$ as below and use \eqref{barrier} with $s=p_7\tau^2$. For eight divide by the bounded nonvanishing $x$ as before. Factor $\mathcal D$ as $T^2(2\sqrt{\det}-q)$ times $T^2(q+2\sqrt{\det})$. The first factor stays positive and the second has nonnegative base value at $T_8$, positive $T$ derivative near $Z$ and change $O(\tau^2)$ from the grid. The correction estimate follows in both cases from reflection as in Section 9.12.

Together with \eqref{midgap} these bounds give
\[
 \min(c_1,c_3)(\rho^2+z)\le C_2(c+\lambda^2)\rho^2+o(\rho^2+z),
\]
impossible for sufficiently small fixed $c,\lambda$. This proves the matching gain.

\subt{Unrestricted timing for seven at 1 to 2 and 1 to 5}
It remains to exclude lists that fit in no arc of a fixed sufficiently small width. If uniform exclusion failed, we could take successful lists with $M_j\ge j$, $0<T_j\le T_7+1/j$ and pass to a limit $T'\in[0,T_7]$. Pass to limiting nodes. The quotient in Section 9.5 still gives a trace vanishing with multiplicities and $\eta$ stays away from zero. If $\det U<0$ somewhere at the limit, choose a fixed top phase giving strict collision by the boundary argument there. At $T'=0$ any such phase works since $T^2 q\to-1$. The same projector bounds as above give uniformly bounded pure witnesses on the approaching lists, a contradiction.

\sect{09.13\quad CONTINUED}{When one eigenvalue pair tends to zero}
In the remaining case $\det U\ge0$ at every top phase of the limiting list. For each approaching list choose a unit top coefficient with $\tr U=0$ by oddness, and pass to a convergent subsequence. At its limit $U=0$. Along this sequence $U$ has eigenvalues $\pm\sigma$ with $\sigma\to0$. Hence
\[
 \det L_*=T^2\sigma^2,\qquad q(L_*)\le-c_4<0
\]
eventually, by \eqref{boundB} at the limit or by $q(L_*)\to-1$ if $T'=0$.

The large eigenvalues $\pm d$ of $H_*$ stay separated and the small ones are $\pm a$ with $a\asymp T\sigma$ when $\sigma>0$. The projector $\Pi$ onto the small pair stays bounded. Its individual projectors are also bounded. Indeed $H_*$ is within $O(T\sigma)$ of a rank-two matrix, by subtracting $T U$ from the first diagonal block of $L_*$ before multiplying by $J$. Consequently every third-order minor is $O(T\sigma)$. Cayley--Hamilton gives
\[
 H_*\Pi=\frac{\operatorname{adj}H_*-a^2H_*}{d^2-a^2}=O(T\sigma),
\]
so $(\Pi\pm H_*\Pi/a)/2$ are bounded. At $\sigma=0$ the zero eigenvalue is semisimple by rank two. The bounded realization again contradicts success. This proves Theorem \ref{capgain}. \hfill$\square$

\subt{A check with unequal gaps}
The program \texttt{check\_cap.py} constructs actual pairs at $T=T_k$ by solving the trigonometric equations directly. It takes $k-1$ auxiliary phases in an interval of width $h^2$ and one at distance $h$ from the center. The resulting maximum covariance norm is of order $1/h$ in the proof above, by \eqref{midgap} and the projector estimates. On a second grid inside the narrow interval the predicted upper order for the normalized reading difference is $h^{2k-1}$.

The computation uses 145 decimal digits and mean-centered phases. The table shows the $1:2$ example at $h=10^{-5}$. The last column gives the slope of the logarithm of the ratio against $\log h$ from $10^{-4}$ to $10^{-5}$.
\begin{center}\small
\begin{tabular}{@{}crrr@{}}\toprule
$k$ & Maximum norm & Reading difference / distance & Slope\\\midrule
7 & $1.85\cdot10^7$ & $3.20\cdot10^{-71}$ & 13.00002\\
8 & $3.54\cdot10^8$ & $3.18\cdot10^{-83}$ & 15.00002\\\bottomrule
\end{tabular}
\end{center}
All 24 pairs across four frequencies and three scales passed the positivity and purity checks. The auxiliary normalized differences were below $10^{-106}$. These are mathematical examples at high precision, far outside ordinary measurement accuracy.

\boxnote{\textbf{Scope.} This bound concerns deterministic sensitivity on the image of an exact measurement map. The states, their norms and the grid can all vary together. The gain controls normalized differences. It alone does not determine the risk from a finite number of independent preparations.}

\sect{10\quad SHARPNESS AND NUMERICAL CHECKS}{How much error can the design amplify?}
\begin{prop}[Matching dependence on dimension and norm]
For $n\ge2$ and $M>1$ the worst inverse Lipschitz ratio of \eqref{design} on $\mathcal P_n(M)$ is of order $nM^2$ with absolute constants.
\end{prop}
\begin{proof}
Use \eqref{inverse} for the upper bound. Let $h_i$ denote the standard basis of $\R^n$. Set $t=(M+1)/2$, $\delta=(M-1)/4$ and
\[
 S=u h_n\T+h_nu\T,\qquad D_\pm=tI\pm\delta S,\qquad
 P_\pm=F D_\pm F\T+E D_\pm^{-1}E\T .
\]
For $n\ge3$ take $u=(h_1-h_2)/\sqrt2$ and $F=[f_1,\ldots,f_n]$. For $n=2$ take $u=h_1$ and $F=[f_1,e_2]$. In both cases $E=JF$ and $[E,F]$ is orthogonal symplectic. The states satisfy the cap. Since $S^3=S$, the difference in this basis is $\diag(-2\delta S/(t^2-\delta^2),2\delta S)$.

The large $F$ cross term is invisible. For $n\ge3$ only the two $j=n,r=1$ unit rows see the $E$ correction, each by $4\delta/[n(t^2-\delta^2)]$ in magnitude. For $n=2$ all four $j=2$ rows see it, each by $2\sqrt2\delta/[n(t^2-\delta^2)]$. In either case
\[
 \frac{\F{P_+-P_-}}{\norm{L(P_+)-L(P_-)}_2}
 =\frac n2\sqrt{1+(t^2-\delta^2)^2},\qquad
 t^2-\delta^2\ge 3M^2/16 .\qedhere
\]
\end{proof}

\subt{Reproduction protocol}
The companion script verifies the null certificate exactly through six modes by computing a symbolic kernel basis and every pairing $\ip{K_i}{\Theta K_j}_F$. Independently it draws 100 states per row from \eqref{chart}. The eigenvalues of $A$ are $\exp U$, $U$ uniform on $[-0.45,0.45]$, with a random orthogonal eigenbasis from Gaussian QR. For an independent standard normal matrix $G$, set $B=0.20(G+G\T)/\sqrt n$. All sampled states passed the $M=4$ check. The decoder starts at zero and stops when the change is below $10^{-13}(1+\F{X^{(k)}})$.
\begin{center}\small
\begin{tabular}{@{}rrcrrr@{}}\toprule
$n$ & Settings & $\sigma$ & Max.\ relative error & Max.\ steps & Max.\ noisy error\\\midrule
1&3&0.54120&$1.07\times10^{-15}$&2&$1.87\times10^{-5}$\\
2&7&0.26305&$4.87\times10^{-14}$&38&$3.71\times10^{-5}$\\
3&13&0.17538&$8.58\times10^{-14}$&52&$4.31\times10^{-5}$\\
4&21&0.13142&$5.37\times10^{-14}$&39&$5.75\times10^{-5}$\\
6&43&0.08749&$6.58\times10^{-14}$&42&$8.20\times10^{-5}$\\
8&73&0.06555&$5.39\times10^{-14}$&39&$9.47\times10^{-5}$\\\bottomrule
\end{tabular}
\end{center}
{\small\color{soft}Errors are rounded upward. The first error is relative Frobenius error on exact data in double precision. The last is absolute Frobenius error after adding a random isotropic data perturbation of Euclidean length $10^{-5}$. This is a numerical sensitivity check. A finite-shot homodyne noise model would depend on the state.}

For 100 further draws per schedule in Section 9, including the coupled pair, the largest relative error was below $2.1\times10^{-14}$. For 100 draws with the shortened three-mode design, $M=4$ and $\lambda=2\sqrt3 M$, the largest relative error was below $9.1\times10^{-14}$. These tests use simulated covariances. The proofs rely on exact identities and sign tests. The floating-point results illustrate the bounds.

\sect{10.1\quad COMPUTATION}{How long does the decoder take?}
For the full list \eqref{design} let $G$ be the clipped update in \eqref{iterate} and put $r(X)=G(X)-X$. The error due to stopping at a feasible minus component $X$ satisfies
\[
 \F{X+f(X)-\widehat P}
 \le\frac{\sqrt{1+\rho^2}}{1-\rho}\F{r(X)}
 =\sqrt{(M^4+1)/2}\,\F{r(X)} .
\]
Here $\widehat P$ is the limiting estimate on the same data. Sum the geometric tail of the contraction and apply the graph bound from Section 6. This is an exact-arithmetic bound. Measurement error enters separately through Theorem \ref{decode}.

\subt{A sharp iteration order for the plain method}
For exact data and $X^{(0)}=0$, $\lVert\widehat P^{(k)}-P\rVert_F/\F P\le\rho^k\le e^{-2k/M^2}$ since $\F P^2=2\F{X_P}^2+2n$. Thus $O(M^2)$ steps suffice for relative error $1/20$ uniformly in $n$. This order is necessary already for two modes.

Take $P_+$ from Section 10 with $n=2$, $M\ge4$, $D=D_+$ and $w=t^2-\delta^2$. For symmetric $2\times2$ matrices write
\[
 X(B)=FBF\T-EBE\T,\qquad Y(B)=FBF\T+EBE\T.
\]
The kernel in Section 4 gives
$T(Y(B))=X\left(\begin{smallmatrix}B_{22}&B_{12}\\ B_{12}&0\end{smallmatrix}\right)$.
To see this, set $D_i=h_i h_i\T$. In the notation of \eqref{quad}, the kernel parameters are $A_{11},B_{21},C_{12}$. Setting the first to $-1$ and the others to zero gives $Y(D_2)+X(D_1)$. Setting only the second to $2$ gives $Y(S)+X(S)$. The third generator has even part orthogonal to every $Y(B)$.

Here $X_P=X(B_*)$ with $B_*=(D-D^{-1})/2$. Before clipping, the update is $X_P+T(f(X^{(k)})-f(X_P))$. Since $f(X(B))=Y(f(B))$, the iterates have form $X(B_k)$ and the next off-diagonal entry before clipping is $\delta/w+f(B_k)_{12}$. Applying a scalar $1$-Lipschitz function to a symmetric two-by-two matrix cannot increase the absolute off-diagonal entry, by the divided difference at the eigenvalues. Apply this to $f$ and clipping. Then
\[
 |(B_k)_{12}|\le k\delta/w,\qquad (B_*)_{12}=\delta(1+1/w)/2.
\]
For $k\le w/5$ the error in the minus component alone is at least $3\delta/5$. Since $\F P\le2M$, relative error is at least $9/160>1/20$, and $w\ge3M^2/16$.

\subt{A safeguard for extrapolation}
The code \texttt{bounded\_decoder.py} tries Anderson mixing \cite{walker} of up to six recent images, choosing affine coefficients by least squares on the residuals. It clips the proposal and keeps it only if its residual norm beats that of the ordinary step. Thus $\F{r(X^{(k+1)})}\le\F{r(G(X^{(k)}))}\le\rho\F{r(X^{(k)})}$. At absolute iteration tolerance $10^{-8}$, on the above states for $M=32,64,128$, the plain method used $1606,6110,24141$ evaluations of $G$. The safeguarded version used $34,36,50$, counting trial evaluations. These measurements concern those inputs. They give no general acceleration factor.

\sect{11\quad DISCRETE DYNAMICS}{A replacement for the consecutive-time claim}
Under a known time-homogeneous Gaussian channel with covariance action $P\mapsto X\T P X+Y$, the contribution of $Y$ to any reading is known. After subtraction, a detector $b\ne0$ gives the form $\ell_{X^k b}$ at step $k$. The next result uses the matrix convention just stated. Genericity refers to Lebesgue measure on the real entries of $X$.

\begin{theorem}[Fixed initial indices]\label{discrete}
For each $b\ne0$ there exist $d$ fixed nonnegative indices $k_1<\cdots<k_d$ such that for almost every $X$ every pure covariance can be identified with these readings and one further reading. The last index may depend on the initial answers and $X$. We make no assertion that the indices are consecutive.
\end{theorem}
\begin{proof}
Put $N=n(2n+1)$. First we show that for almost every $X$, every $N$ distinct indices give independent forms on $\Sym_{2n}$. Fix the indices. The determinant condition is polynomial in $X$. As a common witness, choose a real symmetric positive matrix $X_*$ whose eigenvectors all have nonzero inner products with $b$ and whose eigenvalues $\lambda_i$ have distinct unordered products $\lambda_i\lambda_j$, $i\le j$. For instance take $\lambda_i=\exp(-3^i)$ and rotate the basis.

In that eigenbasis the row matrix is, up to nonzero column factors, the generalized Vandermonde matrix with rows $((\lambda_i\lambda_j)^k)_{i\le j}$. A nonzero linear combination of the $N$ monomials would have at most $N-1$ distinct positive zeros by Descartes' rule of signs. Thus the determinant is nonzero. Take the countable union of the exceptional null sets over index tuples.

For the witness $X_*$ use the complex projective set at infinity of Section 8. Each of its points annihilates at most $N-1$ indices. Choose one witness point on each component. Avoiding the finitely many forbidden indices at each stage leaves an increasing $d$-tuple cutting infinity to the empty set. For this same tuple, the bad matrices $X$ form a proper algebraic subset by closedness of projection from projective space. Outside that subset every fiber is finite. For each distinct pair of candidates at most $N-1$ indices yield a tie by the independence property. Some later index therefore separates every pair.
\end{proof}

\subt{Scope of the result}
Theorem \ref{discrete} deals with the full matrix parameter space. A structured physical family may lie entirely in the exceptional set. Section 8 treats passive evolutions separately. For $n>1$ the passive detector there is blind to an $(n-1)$-dimensional family of shifts of the modal thermal variances. Sufficiently small such shifts around a strictly mixed thermal state give different physical covariances with identical full time traces. Purity is doing essential work.

\subt{A finite menu for the last time}
One can even preselect finitely many possible last indices. If the projective closure $\mathcal X$ of Section 8 has degree $D$, the finite projection bounds the number of candidates by $D$ by successive linear sections. Every surviving pair already agrees at $d$ indices, leaving at most $N-1-d$ further ties. Thus any menu of $1+\binom D2(N-1-d)$ distinct later indices contains a working choice. This loose bound makes no efficiency claim.

\sect{12\quad FINITE COPIES}{Optimal setting count versus statistical accuracy}
Now count independent preparations. On copy $i$ choose a real unit vector $v_i$ using earlier outcomes and an independent random seed, and observe a single homodyne outcome
\[
 Z_i\mid Z_{<i},\text{seed}\ \sim\ \mathcal N(0,v_i\T P v_i).
\]
Write $\mathcal V_{\rm all}$ for the unit sphere and $\mathcal V_{\rm pre}$ for the normalized prefix list \eqref{design}. For $N$ copies let
\[
 \mathfrak R(\mathcal V)=
 \inf_{\pi,\widehat P}\ \sup_{P\in\mathcal P_n(M)}
 \big(\mathbb E_P\F{\widehat P-P}^2\big)^{1/2},
\]
where the policy $\pi$ selects from $\mathcal V$ and all choices and estimates are measurable. The cap $M$ is known. The lower bounds allow arbitrary matrix estimates. The upper bounds return pure covariances.

\begin{theorem}[Adaptive sampling rates]\label{rates}
For $n\ge2$, $M>1$, $N\ge1$, with absolute comparison constants,
\begin{align*}
 \mathfrak R(\mathcal V_{\rm all})&\asymp
  \min\{\sqrt n(M-1),\,n^2 M/\sqrt N\},\\
 \mathfrak R(\mathcal V_{\rm pre})&\asymp
  \min\{\sqrt n(M-1),\,n^3 M^3/\sqrt N\}.
\end{align*}
Both upper bounds use fixed lists with uniform replication up to rounding. For $n=1$ both risks are of order $\min\{M-1,M/\sqrt N\}$.
\end{theorem}

\boxnote{\textbf{Consequence.} In the high-precision regime this particular minimal list costs a factor of order $n^2 M^4$ in copies at fixed root error compared with free choice of a scalar direction. Even adaptive redistribution of shots within the list cannot remove it. This is a statement about \eqref{design}. An equally short, statistically better list is not ruled out.}

\subt{Relation to compressive covariance estimation}
With one quadrature per copy the same data law arises by projecting independent classical $\mathcal N(0,P)$ vectors. Cai and Zhang \cite[\S4]{cai} study covariance recovery from random scalar projections. Azizyan, Krishnamurthy and Singh \cite{aks} analyze random compressions with entrywise and spectral guarantees. The lower bounds here hold already on the pure class and permit history-dependent directions.

The loss and observation model matter. A joint homodyne setting produces a vector of outcomes \cite{roh}. Heterodyne measurements and more general Gaussian protocols have their own state-learning guarantees \cite{mele,chen,pan}. Theorem \ref{rates} concerns covariance Frobenius error with one real outcome per copy. The supplement \emph{Joint quadratures for Gaussian tomography} classifies pairs of joint settings under a cap and shows that three joint phases attain the minimax order even against collective measurements.

\sect{12.1\quad ACHIEVABILITY}{Three phases per real direction}
The constant estimate $I$ costs at most $\sqrt{2n}(M-1)$ since all eigenvalues lie in $[1/M,M]$. For a list of $p$ settings with $N\ge p$ take $m=\lfloor N/p\rfloor\ge N/(2p)$ copies at each. Estimate every variance by the mean of squared outcomes. Its variance is at most $2M^2/m$ by the normal fourth moment.

\subt{The prefix list}
Take $p=d+1$. Theorem \ref{decode} and Proposition \ref{conditioning} give root error at most
\[
 6n\sqrt{M^4+1}\sqrt{2p}\, M/\sqrt m=O(n^3 M^3/\sqrt N).
\]
This upper bound also holds when $N<p$ by using the vacuum estimate. For $n=1$ use $I$ if $N<3$. Otherwise the three directions span the symmetric $2\times2$ matrices, so linear inversion has error $O(M/\sqrt N)$. Extract its minus component and use \eqref{graph}, increasing this bound by at most $\sqrt2$.

\subt{A list attaining the unrestricted rate}
Let $h_i$ be the standard basis of $\R^n$. For each $u=h_i$ or $u=(h_i+h_j)/\sqrt2$ with $i<j$, use $(u\cos\theta,u\sin\theta)$ at the three angles $0,\pi/3,2\pi/3$. This needs $p=3d/2$ settings. Writing the minus part in grouped order as
\[
 X=\begin{pmatrix}A&B\\ B&-A\end{pmatrix},\qquad A=A\T,\quad B=B\T,
\]
the observed variance has form $c_u+(u\T A u)\cos(2\theta)+(u\T B u)\sin(2\theta)$. The plus part is invariant under the common rotation. The mean of the three variances estimates $c_u$. Multiplying by $(2/3)\cos(2\theta)$ or $(2/3)\sin(2\theta)$ and summing estimates the corresponding quadratic coefficient without bias, with variance at most $4M^2/(3m)$.

Polarization recovers each off-diagonal entry by subtracting half the sum of the two diagonal estimates from the coefficient at $(h_i+h_j)/\sqrt2$. Independent data for different $u$ give variance at most $2M^2/m$ per entry. Thus $\mathbb E\F{\widehat X-X}^2\le 8n^2 M^2/m$. Applying \eqref{graph} at most doubles squared error. This proves the free-direction upper bound, using $I$ when $N<p$.

\boxnote{\textbf{Simulation.} On one seeded three-mode state with the prefix list, 100 repetitions at $10^3$, $10^4$ and $10^5$ copies per setting gave root mean squared errors $0.493$, $0.149$ and $0.0487$. This uses the exact chi-squared law of the estimated variances. These are single-state results.}

\sect{12.2\quad A FAMILY OF HARD INPUTS}{Hiding a rotation in the covariance}
For the lower bounds first take $n\ge8$ and let
\[
 k=\lfloor n/4\rfloor,\qquad t=(M+1)/2,\qquad \delta=\min\{t/2,t-1\}.
\]
Form $F\in\R^{2n\times n}$ with column $f_i$ for $i\le 2k$ and $e_i$ otherwise. Set $E=JF$. Then $[E,F]$ is orthogonal symplectic. Define $n\times k$ matrices $U,V$ by their columns
\[
 U_a=(h_{2a-1}-h_{2a})/\sqrt2,\qquad V_b=h_{n-k+b},\qquad 1\le a,b\le k.
\]
For $R\in O(k)$ put
\[
 S_R=URV\T+VR\T U\T,\quad D_R=tI+\delta S_R,\quad
 P_R=F D_R F\T+E D_R^{-1} E\T .
\]
The columns of $[U,V]$ are orthonormal. Consequently $S_R^2=UU\T+VV\T$ is constant and $S_R^3=S_R$. The eigenvalues of $D_R$ lie in $[t-\delta,t+\delta]\subset[1,M]$, giving $P_R\in\mathcal P_n(M)$. The variable part of $D_R^{-1}$ is $-\delta S_R/(t^2-\delta^2)$ by evaluating the inverse on eigenvalues $0,\pm1$ of $S_R$.

\subt{Sensitivity of one observation}
Let $K_{ij}$ be the elementary skew matrix with entries $+1,-1$ at $ij,ji$ for $i<j$. Write $\nabla$ for the vector of derivatives along $R\mapsto\exp(sK_{ij})R$ at $s=0$. For vectors $a,b$ we have
\[
 \norm{\nabla(a\T Rb)}_2^2
 =\norm a_2^2\norm b_2^2-(a\T Rb)^2.
\]
Thus $\norm{\nabla(x\T S_R x)}_2\le2\norm{U\T x}_2\norm{V\T x}_2\le\norm x_2^2$.
For any unit probe $v$, put $x=E\T v$, $y=F\T v$, and $B_v=\norm y_2^2+\norm x_2^2/(t^2-\delta^2)$. Its variance $\mu$ obeys $\mu\ge(t-\delta)B_v$, $\norm{\nabla\mu}_2\le\delta B_v$.

For a prefix row the $F$ part cannot mix an early momentum with a late position. The base row has no $F$-block variation either. In the $E$ part, both factors can be nonzero only at $j=n-k+b$ and prefix length $2a-1$. The sole nonzero entries of $U\T x$ and $V\T x$ then have magnitudes $\sqrt{2/j}$ and $1/\sqrt{2j}$. Hence
\[
 \norm{\nabla\mu}_2\le\frac{2\delta}{j(t^2-\delta^2)},\qquad
 \mu\ge t\frac{2j-4k-1}{2j}\ge t/3
\]
on these rows because $j\ge 3k+1$. All other rows have zero derivative.

\sect{12.3\quad ADAPTIVE LOWER BOUNDS}{Information in an entire measurement record}
Let $\mathcal L$ be the joint conditional density of the outcomes given the independent policy seed. Write $s=\nabla\log\mathcal L$ for its score. At a fixed history the selected row is fixed, even if the policy is discontinuous. The conditional score of a normal outcome $Z$ with variance $\mu$ is
\[
 \tfrac12(Z^2/\mu-1)\nabla\log\mu .
\]
It has conditional mean zero and conditional squared norm in expectation $\norm{\nabla\log\mu}_2^2/2$. These scores add with vanishing cross terms. By Section 12.2, using $j\ge 3n/4$ and $\delta\le t/2$,
\[
 \mathbb E\norm s_2^2\le 64N\delta^2/\Lambda^2,\qquad
 \Lambda=\begin{cases}
 t & \mathcal V_{\rm all},\\
 nt^3 & \mathcal V_{\rm pre}.
 \end{cases}
\]

\subt{Integration over rotations}
We give the argument for this experiment explicitly. It is a group version of the Bayesian Cramér--Rao method \cite{gill,tsang,wahl}. Give $R$ the uniform (Haar) probability on $O(k)$. Since $U\T F\T P_R F V=\delta R$, extract $T=U\T F\T\widehat P F V/\delta$ and clip its entries to $[-1,1]$. Then $\delta\F{T-R}\le\F{\widehat P-P_R}$.

For each $K=K_{ij}$ differentiate $\ip{T-R}{KR}_F\mathcal L$ along the corresponding rotation, holding the seed and outcomes fixed. Its integrated derivative vanishes by invariance. Differentiation under the integral is valid since $T$ is bounded, all conditional variances lie in $[1/M,M]$, and the likelihood and its first derivatives admit an integrable Gaussian envelope times a quadratic polynomial for each finite $N$. Summing and using $\sum_{i<j}K_{ij}^2=-(k-1)I$ yields
\[
 k(k-1)=\mathbb E\left\langle T-R,\,
 \sum_{i<j}s_{ij} K_{ij}R-(k-1)R\right\rangle_F .
\]
The matrices $K_{ij}R$ are pairwise orthogonal, each of squared norm two, and all orthogonal to $R$. By Cauchy--Schwarz,
\[
 \mathbb E\F{\widehat P-P_R}^2\ \ge\
 \frac{\delta^2 k^2(k-1)^2}{128N\delta^2/\Lambda^2+k(k-1)^2}.
\]
The left side is prior risk and cannot exceed worst-case risk. Taking square roots gives a lower bound of order $\min\{\sqrt k\,\delta,k^2\Lambda/\sqrt N\}$. Here $k\ge n/8$, $k\ge2$, $t\ge M/2$ and $\delta\ge (M-1)/4$. This proves both lower bounds for $n\ge8$.

\sect{12.4\quad SMALL DIMENSIONS}{Two-point tests and the cost of a restricted list}
For clarity we give bounds that cover $M$ arbitrarily close to one. Write $t=(M+1)/2$ as before. For two centered normal distributions with variances $a,b>0$, either direction of relative entropy is at most the sum of the two divergences, $(a-b)^2/(2ab)$. Conditional relative entropies add in expectation along a transcript by factoring the likelihood. Thus an upper bound valid for each available row applies even under adaptation.

If the transcript divergence is at most $1/4$, then total variation is at most $1/2$. Indeed for densities $p,q$ the affinity $A=\int\sqrt{pq}$ satisfies $A\ge e^{-D(p\Vert q)/2}$ by Jensen, and total variation is at most $\sqrt{1-A^2}$ by Cauchy--Schwarz. Consequently every test with equal prior weights has error at least $1/4$. Classifying an estimate by the nearer of the two possible states gives a root risk lower bound of one quarter their Frobenius separation.

\subt{All directions in dimensions one through seven}
Take diagonal pure states with first position variance $t$ or $t(1+h)$, the reciprocal momentum variance, and all other diagonal entries one, where
\[
 h=\min\{(M-1)/(M+1),\,1/(4\sqrt N)\}.
\]
These are in the promised class. Every variance ratio lies in $[(1+h)^{-1},1+h]$, so the transcript divergence is at most $Nh^2/2$. The separation is at least $th$, proving the free-direction lower bound up to absolute constants in these finitely many dimensions. It also proves the one-mode prefix bound.

\subt{Prefix directions in dimensions two through seven}
Let $F$ have columns $f_1,\ldots,f_{n-1},e_n$ and $E=JF$. Put
\[
 S=h_1h_n\T+h_nh_1\T,\qquad
 \delta=\min\{t/2,t-1,t^3/(64\sqrt N)\},\qquad D_\pm=tI\pm\delta S.
\]
Use $P_\pm=F D_\pm F\T+E D_\pm^{-1}E\T$. Both lie in the class, at distance at least $2\sqrt2\delta$. No prefix row sees the $f_1,e_n$ cross term. Only the $j=n$ rows see the $e_1,f_n$ inverse correction. There the two variances differ by $2\sqrt2\delta/[n(t^2-\delta^2)]$ and are each at least $t/(2n)$ from the $e_n$ term. The transcript divergence is thus at most $32N\delta^2/t^6\le1/4$. This supplies the prefix lower bound for $2\le n<8$, completing Theorem \ref{rates}.

For equal allocation $N=(d+1)m$, the prefix rate for $n\ge2$ becomes $\min\{\sqrt n(M-1),n^2M^3/\sqrt m\}$ up to absolute constants.

\sect{12.5\quad SEVEN NOISY SETTINGS}{A change of rate at equal detector weights}
Return to the $1:3$ orbit of Section 9.2 and use phases $ut_j=j\pi/7$ for $0\le j\le6$. Let $L_r$ give the seven \emph{unit-row} variances, $0<r\le1$. Measure the ambiguity at tolerance $s>0$ by
\[
 \Omega(s)=\sup\{\F{P_+-P_-}:P_\pm\in\mathcal P_2(M),\
 \norm{L_r(P_+)-L_r(P_-)}_\infty\le s\}.
\]
This is a modulus of continuity in the variance data. For the statistical use of moduli see Donoho and Liu \cite{dl}. We prove both directions directly for this experiment.

\begin{theorem}[Resonant stability and sampling]\label{modulus}
Put $\lambda=1-r$, $\gamma=\lambda^2+\sqrt{\lambda}/M+M^{-2}$. With absolute constants for $M>1$,
\[
 \Omega(s)\asymp \min\left\{M-1,\ \frac{s}{r^2\gamma},\
       \left(\frac{M^2s}{r^2}\right)^{1/3}\right\}.
\]
With $N\ge1$ fresh copies and adaptive allocation within these seven phases the minimax root Frobenius error of Section 12 is of order $\Omega(M/\sqrt N)$.
\end{theorem}

\boxnote{At $r=1$ the inverse Lipschitz constant grows as $M^2$. For large $M$ the root error has order $M N^{-1/6}$ up to $N=M^6$, then $M^3 N^{-1/2}$. For each fixed $r<1$ the inverse is Lipschitz even without a norm cap. Its constant grows as $(1-r)^{-2}$ as $r$ increases to one.}

\subt{Three bounds on a secant}
Use the notation $c,h,w,g$ of Section 9.3. Suppress midpoint subscripts on $A,B,T,z,w,g,y$ in the next two sections. Put $d_y=|\Delta y|$, $d_B=|\Delta B|$ and
\[
 \epsilon=|\Delta c|+|\Delta h|+2|\Delta w|+|\Delta g|.
\]
The seven-point Fourier transform gives $\epsilon\lesssim s/r^2$ since unit-row normalization divides by $1+r^2$. On any other seven distinct circle points one must include the operator norm of the interpolation inverse. By Section 6, $\F{\Delta H}\le\F{\Delta Z}$ in complex coordinates, hence $\F{\Delta P}\le 2\F{\Delta Z}\lesssim d_y+\epsilon$.

Taking differences in $Ty=z\bar w+w\bar g$ and using $|z|\le A$, $|g|\le B$, $|w|,|y|\le T/2$ gives
\[
 (1-r)d_y\le (1-r^2)d_B/2+\epsilon,\qquad
 \sqrt{(1+r^4)d_B^2+2d_y^2}\le 2r d_y+\epsilon .
\]
The second inequality uses $\Delta A=\Delta c-r^2\Delta B$ and the Frobenius bound. At $d_B=d_y$ its left side is at least $2r d_y$ and its right derivative in $d_B$ is at least $1/2$. Thus $d_B\le d_y+2\epsilon$, giving $\lambda^2 d_y\le4\epsilon$.

\sect{12.6\quad THE UPPER BOUNDS}{How positivity controls the missing coefficient}
Set $D_y=AB-|y|^2$, $D_w=AB-|w|^2$ and
\[
 \beta=T-(1-r^2)|y|^2/B-2r|w|
   =r^2 A+B-2r|w|+(1-r^2)D_y/B .
\]
Subtract the same off-diagonal equation as before, now using
$B\Delta B=\Re(\bar w\Delta w+\bar g\Delta g-\bar y\Delta y)$.
Since $|yw|\le AB$ and $|g|\le B$, this gives
$\beta d_y\le 2T\epsilon$.

\subt{A product inequality}
Write $G$ for the midpoint of the two doubled matrices of Section 9.2 and $S=\diag(I,-I)$. Each endpoint satisfies $G_\pm^{-1}=SG_\pm S$ by purity. Averaging the positive semidefinite block matrices with rows $(G_\pm,I)$ and $(I,G_\pm^{-1})$ and taking a Schur complement gives $G^{-1}\preceq SGS$. The top block of the inverse therefore yields
\[
 H-Z\bar H^{-1} Z^*\succeq H^{-1}.
\]
The first diagonal entry of $Z\bar H^{-1} Z^*$ is at least $|w|^2/B$ by Cauchy--Schwarz. Thus $A-|w|^2/B\ge B/D_y$. Interchanging coordinates gives
\[
 D_w D_y\ge\max(A,B)^2 .
\]
For $r\ge1/2$ we have $\beta\ge r D_w/\sqrt{AB}+\lambda D_y/B$. The first term is at least $rT/(2D_y)$, and the product of the terms is at least $r\lambda$. Since $D_y\le M^2$ and $T\le2M$, this gives $\beta/T\gtrsim M^{-2}+\sqrt{\lambda}/M$. Together with Section 12.5 it follows that $\gamma d_y\lesssim\epsilon$. For $r<1/2$ the $\lambda^2$ bound alone suffices.

\subt{The cubic bound}
Suppose $r\ge1/2$. Write $w=|w|\omega$ with $|\omega|=1$. For the coordinate vectors $e_i$ in $\C^4$, let $u=r e_1-\bar\omega e_4$, $v=r e_3-\omega e_2$. Both quadratic forms in $G$ are at most $\beta$, so each is at most $2\beta$ at either endpoint. Expanding $u^*G_\pm(r e_3)+\omega e_4^*G_\pm v$ and applying Cauchy--Schwarz gives
\[
 |r^2 z_\pm-\omega^2\bar g_\pm|\lesssim\sqrt{T\beta}.
\]
Consequently $d_y\lesssim \epsilon+\sqrt{T\beta}$ by the equation for $h$. Using $\beta d_y\le2T\epsilon$ and $\epsilon\lesssim M$ gives $d_y^3\lesssim M^2\epsilon$. For $r<1/2$ this follows already from $d_y\lesssim\epsilon$. These bounds and the diameter prove the upper estimate for $\Omega$.

For $N\ge7$ distribute copies evenly and fit the seven empirical variances in maximum norm over the capped class. Take the first member of a countable dense set within $M/\sqrt N$ of the infimum for measurability. The resulting data error has root mean square $O(M/\sqrt N)$ by Section 12.1 and the triangle inequality. Apply the three bounds separately, using Jensen for the cubic one. For $N<7$ use $I$.

\sect{12.7\quad MATCHING PAIRS}{A finite perturbation at high squeezing}
We construct pairs separated on the scale of the asserted modulus, with variance differences at most $s$ at \emph{every} phase. For $r\le15/16$ or $M\le16$, $\gamma$ is bounded below. Take independent pure modes with position variances $t=(M+1)/2$ and $t\pm a$, reciprocal momentum variances and
$a=c_0\min\{M-1,s/r^2\}$ for a small absolute $c_0$. The separation is at least $2a$ and the data differ by at most $2r^2a$. This suffices in this range.

For $L=M/4>4$, $\lambda<1/16$, set $b=1-r^2$ and choose
\[
 0<\eta=c_0\min\{s/(L\gamma),(s/L)^{1/3},1\}\le1/16,\quad
 p=\max\{4\eta,\min(1,1/(L\sqrt\lambda))\},\qquad m=1-p .
\]
Use $p=1$ for $\lambda=0$. For $|a|\le1/2$, $|x|\le\eta$ let
\[
 Z(x)=L\begin{pmatrix}(m+a)/2+x&-\sqrt{1-a^2}/2\\
 -\sqrt{1-a^2}/2&(m-a)/2\end{pmatrix},
 \qquad H(x)=(I+Z(x)^2)^{1/2}.
\]
The eigenvalues of $Z(x)/L$ are $\nu_\pm=(m+x\pm d(x))/2$, $d(x)=\sqrt{1+2ax+x^2}$. They have opposite signs with magnitudes at least $p/4$ by perturbing the eigenvalues at zero. Also $\op{Z(x)}\le L(1+\eta)$, so the graph lies inside the cap.

\subt{Choosing the orientation}
Put $T(x)=\tr H(x)/L$ and write $Df=(f(\eta)-f(-\eta))/(2\eta)$, $f_m=(f(\eta)+f(-\eta))/2$. Then
\[
 |T-d|\lesssim 1/(L^2 p),\qquad
 |T'-d'|\le 1-(1+16/(Lp)^2)^{-1/2}\le 8/(Lp)^2 .
\]
Indeed $T=\sum_\pm\sqrt{\nu_\pm^2+L^{-2}}$, while $d=\sum_\pm|\nu_\pm|$. The two eigenvalue derivatives are nonnegative and sum to one. As $Lp\ge4$, the middle bound is at most $1-1/\sqrt2$. At $a=\pm1/2$, $Dd=a/d_m$ has magnitude at least $8/17$ with the corresponding sign. By continuity choose $a$ so that $DT=-b/2$.

Since $d_m=1+O(\eta^2)$ by Taylor's theorem uniformly on this rectangle, the chosen orientation satisfies
\[
 |a|\lesssim\lambda+\eta^2+L^{-2},\qquad
 T_m=1+O(\eta^2+1/(L^2p)).
\]
Here $(Lp)^{-2}\le\lambda+L^{-2}$. The two endpoints have Frobenius distance at least $2L\eta$ from the change in $Z$ alone.

\sect{12.8\quad MATCHING PAIRS, CONTINUED}{Why the extra power of the noise appears}
Use dimensionless entries $\widetilde B=B/L$, $\widetilde y=y/L$, $\widetilde c=c/L$, $\widetilde h=h/L$ along this path. The two-by-two square root gives
\[
 \widetilde B=\frac12\left(T-\frac{(m+x)(a+x)}T\right),\qquad
 \widetilde y=-\frac{\sqrt{1-a^2}}{2}\frac{m+x}T .
\]
Write $\Pi=T(\eta)T(-\eta)=T_m^2-\eta^2 b^2/4$. Taking exact secants with $DT=-b/2$ yields
\begin{align*}
 D\widetilde B&=-\frac b4-\frac{(m+a)T_m+(ma+\eta^2)b/2}{2\Pi},\\
 D\widetilde c&=-b/2-bD\widetilde B,\\
 D\widetilde h&=1-r\sqrt{1-a^2}\frac{T_m+mb/2}{\Pi}.
\end{align*}
The first line is $-1/2+O(p+\lambda+\eta^2+L^{-2})$, using $T\ge d\ge 1-\eta$ and $1/(L^2p)\le L^{-2}+\sqrt\lambda/L$. For the last line use $1-r(1+b/2)=O(\lambda^2)$ and $\sqrt{1-a^2}=1+O(a^2)$. Since
$\lambda p\le4\lambda\eta+\sqrt\lambda/L$, we obtain
\[
 |D\widetilde c|+|D\widetilde h|\lesssim
 \lambda^2+\sqrt\lambda/L+L^{-2}+\eta^2\lesssim\gamma+\eta^2 .
\]
The coefficients $w,g$ do not change. Thus the entire unit-row trace differs by at most $C L\eta(\gamma+\eta^2)\le s$ for small enough $c_0$. This proves the modulus lower bound.

\subt{Keeping all seven variances large}
Small absolute differences alone need not imply statistical indistinguishability. Shift both inputs by a common phase along the orbit, an orthogonal symplectic transformation. For both constructions each variance divided by $M$ is a nonnegative degree-three trigonometric polynomial in the doubled phase, bounded by one with mean bounded below by an absolute positive constant. For the diagonal construction use the first mode. For the other use $r\ge15/16$ and $\tr H\ge L(1-\eta)$.

There is a shift making all fourteen values bounded below by an absolute positive constant. Indeed these polynomial pairs form part of a compact class defined by the stated bounds. Each polynomial has finitely many zeros, so the maximum over shifts of the minimum of the fourteen values is positive. It is continuous in the coefficients and in the seven phases, hence uniformly positive by compactness.

Take $s=c_1 M/\sqrt N$ for a sufficiently small absolute $c_1>0$. After shifting, each conditional divergence is $O(s^2/M^2)$, even with adaptive allocation. Section 12.4 gives the root error lower bound since the displayed minimum shrinks by at most a factor $1/c_1$. This argument works on any seven preassigned phases of the orbit.

The lower bound also holds if the seven phases are randomized independently of the state before sampling. Give the common shift a uniform prior, independent of the policy seed. For each seed the good shifts have uniformly positive measure by the bounded derivatives of the normalized polynomials. Apply the same two-point bound conditionally at each such shift and integrate. This leaves open the use of new phases designed from earlier outcomes. \hfill$\square$

\sect{13\quad DISCUSSION}{What the extra variance buys}
A local detector can see six vacuum distributions from a state with entangled modes. The obstruction to global recovery is more general. At the parameter count, every fully regular set of answers has signed count zero when the frozen probes control all directions. A common blind direction introduces an invisible continuous motion. One additional variance changes the problem because the remaining invisible linear subspace can be placed entirely away from the differences of pure states.

Exact identifiability and sampling accuracy lead to different design choices. Take $n=8$. The explicit list of $73$ settings determines the full state. A second list with $108$ settings attains the minimax order for freely chosen scalar measurements. With many copies and a large norm bound, the second list has a provable statistical advantage. Whether a list of $73$ can also attain that rate remains open here.

At $1:2$ with $r=0.01$, the same detector needs seven times with an adaptive last choice, eight fixed times with free timing and nine fixed times in a sufficiently short window. At $1:3$ resonance, fixing $0<r<1$ gives a bounded inverse constant for seven settings. The following counts concern exact data.
\begin{center}\small
\begin{tabular}{@{}p{.50\linewidth}lp{.28\linewidth}@{}}\toprule
Available control & Settings & Guarantee\\\midrule
Arbitrary unit quadratures, all pure inputs & $d+1$ & Fixed, optimal\\
Known $\op P\le M$, $M>1$, designed probes & $d$ & Fixed, optimal\\
Nonresonant detector, Section 8 & $d+1$ & Last time adaptive\\
Nonresonant pair, free timing, worst case & $8$ & Fixed, optimal\\
Nonresonant pair, short window, worst case & $9$ & Fixed, optimal\\
Irrational ratio, two modes, free timing & $7$ & Fixed, optimal\\
Two modes, $1:3$ ratio, $r\le1$ & $7$ & Fixed, optimal\\
Two modes, $1:3$ ratio, $r>1$ & --- & Full trace fails\\
Three modes, Section 9 example & $13$ & Fixed, optimal\\\bottomrule
\end{tabular}
\end{center}
For the unrestricted nonresonant two-mode count, order unequal amplitudes as $(1,r)$ with $r<1$. Open cases here are $(1,5)$ at $r^2=4/5$, and $(1,7),(1,9)$ with $r^2\le T_7$ from Section 9.11. At three or more modes the optimal fixed count on an arbitrary prescribed nonresonant orbit remains open here. For the $1:3$ resonance $r$ denotes the higher-frequency amplitude divided by the lower-frequency amplitude. The adaptive finite-fiber proofs give no uniform error bound for choosing the last time.

\subt{Reproducibility and disclosure}
The release includes the supplement, code, recorded results and package versions. Run \texttt{verify.py} for the table in Section~10 or \texttt{run\_checks.py} for all mathematical checks. The offline examples \texttt{seventh-setting.html} and \texttt{timing.html} illustrate Sections 9.1 and 9.11, respectively.

\noindent\textbf{Version 1}\quad\url{https://github.com/Droptops/one-extra-variance/releases/tag/v1}

The project began with the author's question about reconstructing a coupled system from one subsystem's history. OpenAI Codex assisted with developing proofs, searching the literature, drafting and computational checks. The analysis is theoretical and uses simulated data.

\sect{14\quad LITERATURE}{References}
\begingroup
\renewcommand{\refname}{}
\renewcommand{\section}[2]{}

\endgroup

\clearpage
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{page}{1}
\renewcommand{\thepage}{S\arabic{page}}
\renewcommand{\theHequation}{supp.\arabic{equation}}
\renewcommand{\theHtheorem}{supp.\arabic{theorem}}
\renewcommand{\arraystretch}{1}
\fancyhead[L]{\small\sffamily\bfseries\color{teal}JOINT QUADRATURES}
\fancyhead[R]{\small\sffamily\color{soft}Manny Villegas}
\fancyfoot[L]{\footnotesize\sffamily\color{soft}One extra variance — Supplement}
\fancyfoot[R]{\small\sffamily\bfseries\color{teal}\thepage}
\raggedbottom\color{ink}
\thispagestyle{empty}\pdfbookmark[0]{Joint quadratures}{supp-title}
{\sffamily\bfseries\small\color{teal}ONE EXTRA VARIANCE\quad / \quad MATHEMATICAL SUPPLEMENT\hfill DECEMBER 2026\par}
\vspace{10pt}
{\sffamily\bfseries\fontsize{21}{26}\selectfont Joint quadratures for Gaussian tomography\par}
\vspace{6pt}
{\large Manny Villegas}\hspace{8pt}{\small\color{soft}Independent Researcher}
\vspace{7pt}

\boxnote{\textbf{Abstract.} A joint homodyne setting gives the full covariance of $n$ commuting quadratures. For pure Gaussian states with a known norm cap, we classify exactly which pairs of settings suffice. The inverse is Lipschitz under strict separation, and has optimal H\"older exponent $1/2$ at the boundary. The corresponding root estimation rates are $N^{-1/2}$ and $N^{-1/4}$ for fixed dimension, cap and settings. With three freely chosen joint settings on pure inputs, the root Frobenius risk has order $\min\{\sqrt n(M-1),nM/\sqrt N\}$ uniformly. Even collective quantum measurements cannot improve its order.}

\subt{1\quad The observation model}
Write $R=(q,p)$ in grouped order and use $[R_i,R_j]=2\mathrm i J_{ij}$, where
\[
 J=\begin{pmatrix}0&I\\-I&0\end{pmatrix}.
\]
The covariance $P$ of a centered Gaussian state is the matrix of symmetrized second moments. Vacuum has $P=I$. The physical condition is $P+\mathrm iJ\succeq0$ and purity is $PJP=J$ for $P\succ0$ \cite{supp-weed}. Throughout $M>1$ is known and $\op P\le M$. For pure states $P^{-1}=JPJ\T$, so also $P\succeq I/M$.

A joint setting is a real $n\times 2n$ matrix $F$ of full row rank with $FJF\T=0$. The outcome is a centered normal vector of covariance $FPF\T$. Invertible row operations are changes of data coordinates. We may orthonormalize the rows, which then form the position half of an orthogonal symplectic basis. Exact data in one setting are equivalent by polarization to $n(n+1)/2$ scalar variances. A single shot records the vector, including the information needed to estimate correlations.

\subt{Why two marginals need a condition}
Two canonical joint settings can miss the sign of a position--momentum correlation. For example, $\left(\begin{smallmatrix}a&\pm\sqrt{a^2-1}\\ \pm\sqrt{a^2-1}&a\end{smallmatrix}\right)$ for $a>1$ gives the same two marginals, and one may take $a$ arbitrarily close to one. This is the Gaussian Pauli ambiguity \cite{supp-silva}. It also gives a counterexample to the unrestricted uniqueness conclusion of \cite[Theorem 12, v2]{supp-polar} for transverse Lagrangian planes. The issue considered here is which planes are sufficient when the covariance norm is bounded.

\subt{A fixed pair with three different outcomes}
For one mode, measure $q$ and $(3q+4p)/5$. As the allowed covariance norm $M$ increases past two, the same two measurements pass through three regimes.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Prior information & Inverse on the allowed states & Root error with $N$ copies\\\midrule
$1<M<2$ & Lipschitz & Order $N^{-1/2}$\\
$M=2$ & Sharp exponent $1/2$ & Order $N^{-1/4}$\\
$M>2$ & Ambiguous & Bounded away from zero\\\bottomrule
\end{tabular}
\end{center}
Indeed the second variance is equivalent by rescaling to that of $p+(3/4)q$. The transition occurs at $(M-M^{-1})/2=3/4$ by Theorem \ref{criterion}. Sections 4 and 5 explain the change in accuracy.

\sect{02\quad EXACT DATA}{A test for any prescribed pair}
If the row spans intersect, the combined rows have a common blind vector $u\ne0$. The symplectic shear $I+tuu\T J$ leaves all probe rows fixed. Applying it to vacuum by congruence gives distinct alternatives inside the cap for sufficiently small nonzero $t$. Otherwise make the first setting $q$ by a passive change of coordinates. The second has an invertible momentum block. Multiplying by its inverse makes the second setting $p+Kq$, where commutation forces $K=K\T$. A common orthogonal rotation diagonalizes $K$.

Write $k_i=\sinh\tau_i$ for the eigenvalues of $K$, and put
\[
 \ell=\log M,\qquad m=\cosh\ell,\qquad r=\sinh\ell,\qquad
 I_i=[\sinh(\tau_i-\ell),\sinh(\tau_i+\ell)] .
\]
\begin{theorem}[Pair criterion]\label{criterion}
For transverse settings in the above coordinates, the pair determines every capped pure covariance if and only if
\[
 |\tau_i+\tau_j|\ge2\ell\qquad\text{for all }i,j,\ \text{including }i=j .
\]
In particular $q$ and $p+kq$ suffice exactly when $|k|\ge(M-M^{-1})/2$.
\end{theorem}
The criterion says that no open interval $I_i^\circ$ meets $-I_j^\circ$. Testing individual modes alone can miss an obstruction. For instance $k_1=-k_2$ fails regardless of their size.

\subt{A convex description of the cap}
Every pure covariance has the unique form
\[
 P(G,B)=\begin{pmatrix}G^{-1}&G^{-1}B\\BG^{-1}&G+BG^{-1}B\end{pmatrix},
 \qquad G=G\T\succ0,\quad B=B\T .
\]
Indeed the upper blocks give $G,B$, symmetry of $B$ and the lower block follow from $PJP=J$, and conversely a triangular factorization gives positivity and purity. The condition $P\preceq MI$ is equivalent to
\begin{equation}\label{lmi}
 \mathcal L(G,B)=rI+\begin{pmatrix}G-mI&B\\B&mI-G\end{pmatrix}\succeq0.
\end{equation}
Take Schur complements first of the last block or instead of the first block in
\[
 \begin{pmatrix}MI&0&I\\0&MI-G&B\\I&B&G\end{pmatrix}.
\]
The centered block matrix in \eqref{lmi} anticommutes with $J$, hence its operator norm is at most $r$. In particular for every real $v$,
\[
 \norm{(G-mI)v}^2+\norm{Bv}^2\le r^2\norm v^2 .
\]

\sect{03\quad INVERSION}{Recovering the signs of a matrix square root}
The first setting gives $G^{-1}$. Write $C=G^{-1/2}$, $X=C(K+B)C$. For the second covariance $D$,
\[
 D=G+(B+K)G^{-1}(B+K),\qquad X^2=C(D-G)C.
\]
If $Xe=\lambda e$ with $\norm e=1$, then $v=Ce$ satisfies
\[
 (K-m\lambda I)v=\lambda(G-mI)v-Bv,\qquad
 \norm{D_\lambda v}\le r\norm v,\quad
 D_\lambda=\frac{K-m\lambda I}{\sqrt{1+\lambda^2}} .
\]
Thus $|k_i-m\lambda|\le r\sqrt{1+\lambda^2}$ for some $i$. By the hyperbolic addition formula this means $\lambda\in I_i$.

\subt{Decoder at and away from equality}
Assume the criterion. Diagonalize the observed $X^2$. On its null space set $X=0$. For an eigenvalue $s^2>0$ test both $s,-s$ against the union of the closed intervals. If only one sign is possible, take it on the entire eigenspace.

If both signs occur in the union, all intervals containing $s$ must meet $s$ at an endpoint, since none of their interiors can intersect the reflected interiors for $-s$. They all have that endpoint on the same side, and the intervals containing $-s$ have $-s$ on that same side. Otherwise two open interiors would overlap after reflection. No single interval contains both $s$ and $-s$. For $\lambda=\pm s$, let $V_\lambda$ be the span of $K$ eigenvectors whose intervals contain $\lambda$. The inequality for $D_\lambda$ forces $Ce\in V_\lambda$, since all other diagonal magnitudes strictly exceed $r$. Intersect the observed eigenspace with $C^{-1}V_s$ and $C^{-1}V_{-s}$. Their direct sum is the observed eigenspace, since a feasible root exists. Assign the indicated signs, then recover $B=C^{-1}XC^{-1}-K$.

\subt{When the test fails}
Choose $\lambda\in I_i^\circ\cap(-I_j^\circ)$, taking $\lambda=0$ for $i=j$. For diagonal $G,B$ each coordinate constraint is the disk $(g-m)^2+b^2\le r^2$. The line $\lambda g-b=k_i$ meets its interior. Use such a point at $i$ and one for $-\lambda$ at $j$ if distinct. Fill the other modes with vacuum. The resulting diagonal $X$ anticommutes with
\[
 H=e_i e_j\T+e_j e_i\T\quad(i\ne j),\qquad H=e_i e_i\T\quad(i=j).
\]
Thus $X\pm hH$ have equal squares. Both are feasible with the same $G$ for small $h$ by strict interiority. This proves Theorem \ref{criterion}. \hfill$\square$

\subt{Reading the interval test}
On the $\operatorname{arsinh}$ scale, compare the interval centered at $\tau_i$ with the reflected one centered at $-\tau_j$. Both have length $2\ell$. Each row below depicts one comparison.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \y/\a/\desc in {1.4/4.6/Separated,.7/3.7/Contact,0/2.8/Overlap}{
  \node[anchor=east] at (-.24,\y) {\desc};
  \draw[soft!30] (0,\y)--(8.3,\y);
  \draw[teal,line width=2pt] (.3,\y+.055)--(3.7,\y+.055);
  \draw[rust,dashed,line width=2pt] (\a,\y-.055)--(\a+3.4,\y-.055);
  \foreach \x in {.3,3.7}{\fill[teal] (\x,\y+.055) circle(2pt);}
  \foreach \x in {0,3.4}{\fill[rust] (\a+\x,\y-.055) circle(2pt);}
}
\node[teal] at (2,1.78) {$\tau_i$};
\node[rust] at (6.3,1.78) {$-\tau_j$};
\end{tikzpicture}
\end{center}

\sect{04\quad STABILITY}{The cost of touching an endpoint}
Use Frobenius distance on covariances and the sum of the two Frobenius distances on data. Here constants may depend on $n,M$ and the two settings.
\begin{theorem}[Sharp exponents]\label{holder}
Under strict separation the inverse is Lipschitz. If the criterion holds with equality for any pair, the inverse is $1/2$-H\"older and no larger exponent is possible.
\end{theorem}
\textit{Proof of the upper bounds.}
For data distance $\epsilon$ use subscripts $+,-$ on the parameters of two feasible states. Write $G,B$ for their averages, $E=(B_+-B_-)/2$ and $C=G^{-1/2}$. The midpoint satisfies \eqref{lmi}. Since $\F{G_+-G_-}=O(\epsilon)$, replacing $G_\pm$ by $G$ in the second data formula costs $O(\epsilon)$ on this compact set. With $W=C(K+B)C$ and $S=CEC$ it follows that $\F{WS+SW}=O(\epsilon)$ by subtracting $(W\pm S)^2$.

Use an orthonormal eigenbasis of $W$. For eigenvalues $\lambda,\mu$ at vectors $e,f$, Section 3 puts them in some $I_i,I_j$. We have
$|(\lambda+\mu)e\T Sf|\lesssim\epsilon$. If $|\tau_i+\tau_j|>2\ell$, the sums over these two intervals stay away from zero. At equality we may assume $\tau_i+\tau_j=2\ell$ by negating $B_\pm,K$ together. Let $s,-s$ be the lower endpoints. Thus $\lambda\ge s,\ \mu\ge-s$.

For $v=Ce$, the diagonal entries of $D_s$ are either $r$ or have magnitude strictly above $r$, by the endpoint argument in Section 3. This also holds at $s=0$, as opposite endpoints there would violate the criterion. In particular $rI-D_s\preceq c(D_s^2-r^2I)$ for some fixed $c>0$. Using the bound on $D_\lambda v$,
\[
 v\T(rI-D_s)v\le c\,v\T(D_s^2-D_\lambda^2)v\lesssim\lambda-s.
\]
Choose $a,b$ with $a^2+b^2=1$, $a^2-b^2=-s/\sqrt{1+s^2}$, $2ab=1/\sqrt{1+s^2}$. For $x=(av,bv)$ and $y=(bCf,aCf)$, Section 3 gives
\[
 x\T\mathcal L(G,B)x=v\T(rI-D_s)v+\frac{\lambda-s}{\sqrt{1+s^2}}
 \lesssim\lambda-s,\qquad
 y\T\mathcal L(G,B)y\lesssim \mu+s .
\]
For example the first identity follows by substituting $Bv=\lambda Gv-Kv$ and $v\T Gv=1$. The second uses the same calculation at $-s$ with $a,b$ exchanged.

The matrices $\mathcal L_\pm=\mathcal L(G_\pm,B_\pm)$ are positive semidefinite with this midpoint, so $\mathcal L_\pm\preceq2\mathcal L(G,B)$. On evaluating $x\T(\mathcal L_+-\mathcal L_-)y$, the two terms in $G_+-G_-$ have coefficients $ab,-ab$. The terms in $B_+-B_-$ have coefficients $a^2,b^2$. Cauchy--Schwarz therefore gives
\[
 |e\T Sf|=\tfrac12|x\T(\mathcal L_+-\mathcal L_-)y|
 \lesssim\sqrt{(\lambda-s)(\mu+s)}\le|\lambda+\mu|/2
\]
up to a constant. Combining the two bounds yields $|e\T Sf|\lesssim\sqrt\epsilon$ even at zero sum. Transforming back by the smooth chart gives the asserted upper bounds.

\sect{05\quad FINITE SAMPLES}{Two settings at a statistical boundary}
For a lower-end contact $s,-s$ take diagonal parameters on the two active modes. At endpoint $s$ choose
\[
 g=m+\frac{sr}{\sqrt{1+s^2}},\qquad b=-\frac{r}{\sqrt{1+s^2}}.
\]
Then $sg-b=k_i$. Use the corresponding point at $-s$ if the indices differ. Complete with vacuum. Increase the active diagonal entries of $X$ by $h>0$ at fixed $G$. This increases each active $b$ by $hg$, moving into the disk with slack at least $c h$ in \eqref{lmi} because $b<0$. Now perturb $X$ by $\pm\alpha h H$ with $H$ from Section 3. A fixed sufficiently small $\alpha>0$ preserves feasibility. The squares differ by $4\alpha h^2H$. The state separation has order $h$ since $G$ is fixed, while data separation has order $h^2$. Reverse signs for an upper contact. This proves sharpness in Theorem \ref{holder}. \hfill$\square$

\subt{Observation model and loss}
Use $N$ independent preparations. For a class of available measurements define risk by
\[
 \inf_{\text{measurement and }\widehat P}
 \sup_P\left(\mathbb E_P\F{\widehat P-P}^2\right)^{1/2}
\]
on the capped pure class. With one of the two fixed settings measured on each copy, selection may depend on earlier outcomes and independent randomness.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Two fixed joint settings & Minimax root risk as $N$ grows\\\midrule
Strict separation & $\asymp N^{-1/2}$\\
Separation with a contact & $\asymp N^{-1/4}$\\
Failed criterion or common blind direction & $\asymp 1$\\\bottomrule
\end{tabular}
\end{center}

For the upper bounds split the copies evenly. Each empirical covariance has root mean squared Frobenius error $O(N^{-1/2})$ by fourth moments. Fit a feasible state within $N^{-1/2}$ of the infimum data distance using the first such point of a countable dense sequence. Apply Theorem \ref{holder} and Jensen's inequality. A constant estimate suffices in the last row.

For either frame, centered normals with covariances $A_1,A_2$ have relative entropy at most the sum in both directions,
\[
 \tfrac12\F{A_1^{-1/2}(A_1-A_2)A_2^{-1/2}}^2 .
\]
All eigenvalues are uniformly bounded below. Conditional divergences add in expectation, even for adaptive selection. At contact take $h=c N^{-1/4}$ above. With strict separation take a smooth one-mode squeeze of size $c N^{-1/2}$ from vacuum. For small $c$ the total divergence is at most $1/4$. Thus the nearer-state test has constant error bounded away from zero by Pinsker's inequality, giving the matching lower bounds. In the last case a fixed pair agrees exactly.

\sect{06\quad OPTIMAL MEASUREMENTS}{Three joint settings attain the collective rate}
We now allow all joint settings. The strongest comparison permits any positive operator-valued measure (POVM) on $N$ copies together, including classical postprocessing.

\begin{theorem}[Uniform covariance risk]\label{collective}
For every $n,N\ge1$ and $M>1$, both the joint homodyne and the unrestricted collective minimax root Frobenius risks on the capped pure class have order
\[
 \min\{\sqrt n(M-1),\,nM/\sqrt N\}
\]
with absolute comparison constants. Three fixed joint phases suffice for the upper bound.
\end{theorem}

\subt{Upper bound from simultaneous outcomes}
Use the common phases $\theta=0,\pi/3,2\pi/3$ and observe $q\cos\theta+p\sin\theta$ on separate copies. Split copies evenly for $N\ge3$. The odd part $X=(P-JPJ\T)/2$ has blocks $(A,B)$ and $(B,-A)$ for real symmetric $A,B$. The joint covariance at phase $\theta$ has form
\[
 D_\theta=D_0'+A\cos(2\theta)+B\sin(2\theta)
\]
with a common offset. Estimate $A,B$ by multiplying the empirical covariances by $(2/3)\cos(2\theta)$ and $(2/3)\sin(2\theta)$ and summing. Each empirical entry has variance at most $2M^2/\lfloor N/3\rfloor$ by Gaussian fourth moments. Thus $\mathbb E\F{\widehat X-X}^2=O(n^2 M^2/N)$.

For purity $P^{-1}=JPJ\T$ gives $P=X+\sqrt{I+X^2}$ and $\op X\le r$. Project the estimate onto the odd operator-norm ball of radius $r$ in Frobenius norm. This cannot increase error. The displayed graph always gives a pure output in the cap since its two signs multiply to $I$ and $J$ interchanges them by conjugation. Its Lipschitz constant is at most $\sqrt2$. Indeed the two parts are orthogonal, and $x\mapsto\sqrt{1+x^2}$ is $1$-Lipschitz on the real line. For symmetric matrices apply the scalar bound to each pair of eigenvalues weighted by the squared inner products of their eigenvectors. For the other branch use $I$ with error at most $\sqrt{2n}(M-1)$, also sufficient when $N<3$.

\subt{Scope of the comparison}
The loss here is absolute covariance error. Bittel et al.\ \cite[Theorem S43]{supp-bittel} bound operator-norm covariance error using heterodyne data. Pan et al.\ \cite[Algorithm 4]{supp-pan} also use the odd projection and square-root reconstruction. Results on trace-distance learning of bosonic states \cite{supp-rubin,supp-pan} have a different loss. We give a direct collective lower bound below using integration over rotations as in group versions of the van Trees method \cite{supp-wahl}.

\sect{07\quad COLLECTIVE LOWER BOUND}{A family of real wavefunctions}
For $n\ge4$ let $k=\lfloor n/2\rfloor$, $t=(M+1)/2$ and $\delta=\min\{t/2,t-1\}$. Give $R$ Haar probability on $O(k)$, and set
\[
 S_R=\begin{pmatrix}0&R\\R\T&0\end{pmatrix}\oplus 0_{n-2k},\qquad
 D_R=tI+\delta S_R,\qquad P_R=\diag(D_R,D_R^{-1}).
\]
These are capped pure covariances since $t-\delta\ge1$ and $t+\delta\le M$. In position coordinates use the real unit vector
\[
 \psi_R(x)=(2\pi)^{-n/4}(\det D_R)^{-1/4}\exp(-x\T D_R^{-1}x/4).
\]
Its squared modulus is the $\mathcal N(0,D_R)$ density. The momentum operator $-2\mathrm i\partial_j$ gives momentum covariance $D_R^{-1}$ and zero symmetrized cross block.

\subt{Information per rotation}
Use the skew generators $K_{ij}=e_i e_j\T-e_j e_i\T$ for $i<j$ in dimension $k$. Write a prime for differentiation along $R\mapsto\exp(sK_{ij})R$ at zero. Since $S_R^2$ is constant, $D'_R$ anticommutes with $S_R$ and $\F{D'_R}^2=4\delta^2$. Therefore
\[
 \tr[(D_R^{-1}D'_R)^2]=4\delta^2/(t^2-\delta^2).
\]
Indeed the two inverse factors on the active subspace combine to $(tI+\delta S_R)^{-1}(tI-\delta S_R)^{-1}$. Logarithmic differentiation gives
\[
 \frac{\psi'_R(x)}{\psi_R(x)}
 =\tfrac14[x\T D_R^{-1}D'_R D_R^{-1}x-\tr(D_R^{-1}D'_R)] .
\]
This has mean zero and second moment $\delta^2/[2(t^2-\delta^2)]$ by the normal fourth moment. The uniform eigenvalue bounds justify differentiation in $L^2$ by Gaussian domination. The $N$ derivative terms for $\Psi_R=\psi_R^{\otimes N}$ are mutually orthogonal. Thus $\norm{\Psi'_R}^2=N\delta^2/[2(t^2-\delta^2)]$.

For a finite POVM with effects $E_z$ summing to the identity put $p_z=\ip{\Psi_R}{E_z\Psi_R}$. Cauchy--Schwarz gives $(p'_z)^2\le4p_z\ip{\Psi'_R}{E_z\Psi'_R}$. With zero score at $p_z=0$, the expected squared score is at most $2N\delta^2/(t^2-\delta^2)$ in each direction. This is the pure-state measurement information bound \cite{supp-bc} in the present normalization.

\sect{08\quad COMPLETING THE BOUND}{From the record to covariance error}
For an arbitrary measurement and estimate, extract the first $k$ by second $k$ off-diagonal block of the estimated position covariance, divide by $\delta$, and clip each entry to $[-1,1]$ to obtain $T$. Then $\delta\F{T-R}\le\F{\widehat P-P_R}$. Round $T$ to a finite mesh. This induces a finite POVM, so the previous calculation applies. Its risk for $T$ converges to the unrounded risk by uniform approximation.

For the rounded estimate let $s_{ij}$ be the directional score and let expectation include the Haar prior. Differentiate $\ip{T-R}{K_{ij}R}_F p_z$ at fixed outcome and integrate over rotations. The integral of the derivative vanishes by invariance. Summing over outcomes and generators and using $\sum_{i<j}K_{ij}^2=-(k-1)I$ gives
\[
 k(k-1)=\mathbb E\left\langle T-R,\sum_{i<j}s_{ij}K_{ij}R-(k-1)R\right\rangle_F .
\]
The matrices $K_{ij}R$ are orthogonal with squared norms two, and orthogonal to $R$. Cauchy--Schwarz and the score bound, followed by the mesh limit, give
\[
 \sup_P \mathbb E_P\F{\widehat P-P}^2
 \ \ge\ \frac{k\delta^2}{1+2N\delta^2/[(k-1)(t^2-\delta^2)]}.
\]
This yields the lower order in Theorem \ref{collective}, since $k\ge n/3$, $\delta\ge(M-1)/4$ and $t^2-\delta^2\ge3M^2/16$.

\subt{One to three modes}
Take first position variances $t$ and $t(1+h)$, where $h=\min\{(M-1)/(M+1),1/(4\sqrt N)\}$, with reciprocal momentum variances and vacuum elsewhere. The real wavefunctions have squared overlap on $N$ copies
\[
 \left(\frac{2\sqrt{1+h}}{2+h}\right)^N
 =\left(1-\frac{h^2}{(2+h)^2}\right)^{N/2}\ge1-Nh^2/4.
\]
The difference of the two rank-one projectors has eigenvalues $\pm\sqrt{1-\text{squared overlap}}$ on their span. Every measurement event is an effect between zero and the identity, so total variation is at most $\sqrt N h/2$. The nearer-state test yields a constant times $th$ as a lower bound on root error. This finishes the proof. \hfill$\square$

\subt{General centered Gaussian states}
The same order also holds for the larger capped class. The lower bound follows by containment. For the upper bound $P+\mathrm i J\succeq0$ gives $P\succ0$, since any real null vector of $P$ must also lie in the kernel of $P+\mathrm i J$ and hence of $J$. Realification and a Schur complement give $P\succeq JP^{-1}J\T$, preserving the diameter bound. Independently choose $q_i,p_i,(q_i+p_i)/\sqrt2$ uniformly at each mode on each copy. For $i\ne j$ and $a,b\in\{q,p\}$, multiply the product of outcomes by nine and the indicator of selecting $(a_i,b_j)$ to estimate the corresponding entry without bias. For each local variance use three times the square times the matching indicator, then polarize. Every entry has variance $O(M^2/N)$ after averaging. Project onto the closed convex physical cap if desired. This argument allows random settings.

\sect{09\quad NOTES}{Reproducibility and references}
The companion program \texttt{check\_frames.py} tests the spectral intervals, mixed-sign reconstruction, exact ambiguities, contact scaling, Gaussian overlaps and rotation information identities. Its finite examples support the algebra. The comparisons in Sections 5 and 6 have different quantifiers. In Section 5 the pair is fixed as $N$ increases, including its two angles in the common-phase case. The constants in Theorem \ref{collective} are independent of dimension, norm bound and sample size.

\subt{Relation to the main manuscript}
Section 2.1 of \emph{One extra variance} gives the optimal counts for freely chosen settings. Two joint settings are optimal under the cap. Their phases can depend on the cap. The present criterion describes the full set of admissible pairs. A given pair cannot work simultaneously for arbitrarily large $M$, since $\ell=\log M$ exceeds any fixed $|\tau_i|$ eventually. Three joint settings suffice for all pure inputs.

The collective lower bound concerns covariance Frobenius error on independent identical preparations. In the high-precision regime the root error scales as $nM/\sqrt N$ with joint data and as $n^2M/\sqrt N$ with one scalar outcome per copy for $n\ge2$ (main manuscript, Section 12). For one mode the models coincide. As in the main manuscript, the mathematics was developed with OpenAI Codex assistance in derivation, literature searches, drafting and computational checks.

\subt{References}
\begingroup
\renewcommand{\section}[2]{}

\endgroup
\end{document}